\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,needspace}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  pdfauthor={Zefu Feng and Yinghui Wang}]{hyperref}
\hypersetup{bookmarksdepth=3,
  pdftitle={Initial traces and the vanishing vertical viscosity limit for the Navier\textendash Stokes equations on the three-torus}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\Sym}{\mathrm{Sym}_3}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\mathcal T_\lambda}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\begin{document}
\title[Initial traces and the vanishing vertical viscosity limit]{Initial traces and the vanishing\\
vertical viscosity limit for the\\
Navier--Stokes equations on the three-torus}
\author[Z. Feng]{Zefu Feng}
\author[Y. Wang]{Yinghui Wang}
\thanks{\textit{Zefu Feng.} School of Mathematical Sciences,
  Chongqing Normal University,\newline
  Chongqing 401331, China
  (\href{mailto:zefufeng@mails.ccnu.edu.cn}{\texttt{zefufeng@mails.ccnu.edu.cn}})}
\thanks{\textit{Yinghui Wang.} MOE-LCSM, School of Mathematics and Statistics,\newline
  Hunan Normal University, Changsha 410081, China
  (\href{mailto:yhwangmath@hunnu.edu.cn}{\texttt{yhwangmath@hunnu.edu.cn}})}
\date{}
% Keep the MSC heading correct with older installations of amsart.
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\begin{abstract}
Consider the incompressible Navier--Stokes equations on $\T^3$
with fixed positive horizontal viscosity and vertical viscosity $\mu\ge0$.
For $1\le p<\infty$, the initial traces of weak solutions in
$L^2(0,T;L^{2p})$ are precisely the sums of a constant vector and
the Leray projection of the divergence of a symmetric $L^p$ tensor.
This space is independent of $\mu$ and, for $p>1$, coincides with
the solenoidal subspace of $W^{-1,p}$.
Each such initial velocity gives rise to infinitely many global
weak solutions smooth for every positive time.

For a fixed initial velocity we construct families of solutions
that converge strongly in $L^2(0,T;L^{2p})$ as $\mu\downarrow0$.
The difference quotients in $\mu$ can be made uniformly
$o(\sqrt t)$ in $L^\infty_x$ as $t\downarrow0$.
A shear concentrated on a horizontal plane shows that the exponent
$1/2$ is optimal. We also determine the sharp ranges of indices for
initial data in Besov and Triebel--Lizorkin spaces, including Besov
spaces of dominating mixed smoothness.
\end{abstract}
\maketitle

\section{Introduction}

On $\T^3=(\R/2\pi\Z)^3$ consider the incompressible
Navier--Stokes equations with horizontal viscosity
\begin{equation*}\tag{$\mathrm{NS}_h$}\label{eq:ns}
 \begin{cases}
  \partial_t u+\dv(u\otimes u)-\nu\Delta_h u+\nabla\pi=0,\\
  \dv u=0,\\
  u(0)=u_0,\quad\dv u_0=0,
 \end{cases}
\end{equation*}
where $\nu>0$ and $\Delta_h=\partial_1^2+\partial_2^2$.
We write $x_h=(x_1,x_2)$, $k_h=(k_1,k_2)$ and
$\nabla_h=(\partial_1,\partial_2)$. All tori carry normalized
Haar measure. Unless specified otherwise, $\|\cdot\|_q$ denotes
the spatial $L^q$ norm and $L^r_tL^q_x=L^r(0,T;L^q(\T^3))$.

The horizontal heat semigroup $E_t=e^{\nu t\Delta_h}$ leaves every
shear $e_1 f(x_3)$ invariant. In particular, if $\delta_0$ is the
unit point mass on $\T$, then
\[
 u_0=e_1\bigl(\delta_0(x_3)-1\bigr)\in H^{-1}(\T^3),
 \qquad E_tu_0=u_0\notin L^2(\T^3)\quad(t>0).
\]
For this datum and each $1\le q<\infty$, Corollary~\ref{cor:many}
gives infinitely many global weak solutions of \eqref{eq:ns} in
$L^2(0,T;L^q)$ for every finite $T>0$. Each solution is
smooth for $t>0$ and must leave the class of horizontal shears
(Example~\ref{ex:shear}).

Theorem~\ref{thm:trace} characterizes the initial velocities that
admit a weak solution in $L^2(0,T;L^{2p})$, $1\le p<\infty$.
The characterization is unchanged by adding vertical viscosity.
For a fixed initial velocity, Theorem~\ref{thm:family} constructs
solutions that converge strongly in this space as the vertical
viscosity tends to zero.

\subsection{Weak and very weak solutions}\label{sec:solutions}
The Leray projection $\PP$ has symbol
\[
 P(\xi)=I-\frac{\xi\otimes\xi}{|\xi|^2}\quad(\xi\ne0),\qquad P(0)=I .
\]
We write $\B=\PP\dv$, where $(\dv S)_i=\sum_j\partial_jS_{ij}$, and denote by
$\Sym$ the space of real symmetric $3\times3$ matrices.

Let $0<T<\infty$ and let $u_0\in\D'(\T^3)$ be divergence-free.
A \emph{very weak solution} with initial velocity $u_0$ is a
solenoidal field $u\in L^2_{\rm loc}((0,T)\times\T^3)$ satisfying
\[
 \partial_t u-\nu\Delta_h u+\B(u\otimes u)=0
 \quad\text{in }\D'((0,T)\times\T^3)
\]
and admitting a representative with $u(t)\to u_0$ in
$\D'(\T^3)$ as $t\downarrow0$. We call a solution global if it
satisfies the relevant definition for every finite $T>0$.
Since $\D'(\T^3)=\bigcup_{s\ge1}H^{-s}(\T^3)$, the next theorem
applies to every solenoidal distribution.

\begin{theorem}[Very weak solutions]\label{thm:very}
Let $s\ge1$. For any divergence-free $u_0\in H^{-s}(\T^3)$ there exists a global
very weak solution of \eqref{eq:ns} such that
\begin{equation}\label{eq:very}
 u\in C([0,\infty);H^{-s})\cap C^\infty((0,\infty)\times\T^3),
 \qquad u(0)=u_0 .
\end{equation}
The solution can be chosen to satisfy the vertical derivative estimates
\eqref{eq:vertical} and the time-weighted bounds \eqref{eq:strongB} for all
$0<T<\infty$.
\end{theorem}

When $s=1$ we can choose $u$ square integrable up to $t=0$
and test the equation across the initial time.

\begin{definition}[Weak solutions]\label{def:weak}
Let $0<T<\infty$ and let $u_0\in\D'(\T^3)$ be divergence-free. A divergence-free
vector field $u\in L^2((0,T)\times\T^3)$ is a weak solution of \eqref{eq:ns} with
initial datum $u_0$ if
\begin{equation}\label{eq:weak}
 \begin{aligned}
 \ip{u_0}{\varphi(0)}
 &+\int_0^T\!\!\int_{\T^3}u\cdot(\partial_t+\nu\Delta_h)\varphi\dd x\dd t\\
 &+\int_0^T\!\!\int_{\T^3}(u\otimes u):\nabla\varphi\dd x\dd t=0
 \end{aligned}
\end{equation}
for every divergence-free $\varphi\in C_c^\infty([0,T)\times\T^3)$.
\end{definition}

\subsection{Initial traces and global weak solutions}
For $1\le p<\infty$ let
\begin{equation}\label{eq:space}
 \begin{aligned}
 X_p&=\{c+\B S:\ c\in\R^3,\ S\in L^p(\T^3;\Sym)\},\\
 \|f\|_{X_p}&=|\widehat f(0)|+\inf_{\B S=f-\widehat f(0)}\|S\|_p .
 \end{aligned}
\end{equation}
Here $\widehat f(k)=\ip{f}{e^{-ik\cdot x}}$.
The kernel of $\B:L^p(\T^3;\Sym)\to\D'(\T^3)$ is closed,
so the quotient norm in \eqref{eq:space} makes $X_p$ a Banach space.
For $1<p<\infty$, Section~\ref{sec:necessity} identifies $X_p$
with the solenoidal subspace of $W^{-1,p}=(W^{1,p'})^*$,
$p'=p/(p-1)$, with equivalent norms.
At $p=1$ the representation \eqref{eq:space} still applies,
although $\PP$ is unbounded on $L^1$.

For the estimates near $t=0$ we use the time-weighted quantity
\begin{equation}\label{eq:weighted}
 D_v(t)=\sqrt t\,\|v(t)\|_\infty+t\|\nabla v(t)\|_\infty .
\end{equation}
We use the Lorentz norm
$\|v\|_{L^{2,r}(0,T;L^q)}
 =\|t^{1/2}(\|v(\cdot)\|_q)^*(t)\|_{L^r((0,T),\dd t/t)}$,
where the star denotes decreasing rearrangement in time.

\pdfbookmark[2]{Global weak solutions}{intro.global}
\begin{theorem}[Global weak solutions]\label{thm:main}
Let $1\le p<\infty$. For any $u_0\in X_p$ there exists a global weak solution of
\eqref{eq:ns} with $u(0)=u_0$ such that
\begin{equation}\label{eq:bounds}
 u\in C([0,\infty);X_p)\cap C^\infty((0,\infty)\times\T^3)
       \cap L^2(0,T;L^{2p})
\end{equation}
for every $0<T<\infty$. Moreover, for every integer $j\ge0$,
\begin{equation}\label{eq:vertical}
 \partial_3^j u\in L^r(0,T;L^\infty),\qquad 1\le r<2 .
\end{equation}
For each $u_0$ the solution may be chosen to satisfy either
of the following additional conclusions on every finite time
interval. The choice of solution may differ in \textup{(A)}
and \textup{(B)}.
\begin{enumerate}
\item[\rm(A)] \textup{Absolute continuity in $X_p$.} The solution satisfies
\begin{equation}\label{eq:strongA}
 \begin{aligned}
 u&\in W^{1,1}(0,T;X_p)\cap L^{2,1}(0,T;L^{2p}),\\
 \nabla u&\in L^1(0,T;L^{2p}).
 \end{aligned}
\end{equation}
\item[\rm(B)] \textup{Time-weighted estimates.} For every integer $j\ge0$ and every $2<r<\infty$,
\begin{equation}\label{eq:strongB}
 \lim_{t\downarrow0}D_{\partial_3^j u}(t)=0,\qquad
 \int_0^T D_{\partial_3^j u}(t)^r\,\frac{\dd t}{t}<\infty .
\end{equation}
In particular, $\partial_3^j u\in L^{2,r}(0,T;L^\infty)$.
\end{enumerate}
\end{theorem}

Since $X_2$ is the solenoidal subspace of $H^{-1}$,
Theorem~\ref{thm:main}\textup{(B)} gives Theorem~\ref{thm:very}
for $s=1$. The distinction between \textup{(A)} and \textup{(B)}
is necessary. Proposition~\ref{prop:incompatible} shows that
\eqref{eq:strongA} and \eqref{eq:strongB} together force
$u_0\in X_{2p}$. By Corollary~\ref{cor:both}, the horizontal
average of $u_0$ must then be smooth in $x_3$. A bounded shear
with a jump therefore precludes simultaneous attainment of
\eqref{eq:strongA} and \eqref{eq:strongB}.

\begin{example}[Comparison with the horizontal heat flow]\label{ex:shear}
Let $g$ be the $2\pi$-periodic extension of $\pi-z$ on $(0,2\pi)$. Then
$u_0=e_1(\delta_0(x_3)-1)=e_1g'(x_3)$. With our normalization,
\[
 \ip{g'}{\phi}=\phi(0)-\int_\T\phi(z)\dd z .
\]
Taking $S_{13}=S_{31}=g(x_3)$ and the other entries zero gives $u_0=\B S\in X_p$
for all $1\le p<\infty$. For the linear evolution, Parseval's identity gives
\begin{equation}\label{eq:linear}
 \int_0^T\|E_t f\|_2^2\dd t
 \simeq_{\nu,T}\sum_{k\in\Z^3}\frac{|\widehat f(k)|^2}{1+|k_h|^2}.
\end{equation}
Indeed, the weight of the $k$th mode on the left is
$\int_0^T e^{-2\nu t|k_h|^2}\dd t$. For $f=u_0$ the series in \eqref{eq:linear}
diverges, since $\widehat u_0(0,0,n)=e_1$ for all $n\ne0$. A solution of the form
$(v_1(t,x_3),v_2(t,x_3),0)$ would satisfy $\partial_t u=0$. A stationary shear
with trace $u_0$ fails the square integrability
in Definition~\ref{def:weak}. Thus every weak solution with this
trace must develop horizontal dependence.
\end{example}

\subsection{Initial traces in the presence of vertical viscosity}
For $\mu\ge0$ put $L_\mu=\nu\Delta_h+\mu\partial_3^2$ and consider
\begin{equation*}\tag{$\mathrm{NS}_\mu$}\label{eq:family}
 \begin{cases}
 \partial_t u^\mu+\dv(u^\mu\otimes u^\mu)-L_\mu u^\mu+\nabla\pi^\mu=0,\\
 \dv u^\mu=0,\\
 u^\mu(0)=u_0,\quad\dv u_0=0.
 \end{cases}
\end{equation*}
At $\mu=0$ the system reduces to \eqref{eq:ns} and at $\mu=\nu$
the viscous operator is $\nu\Delta$. In the two definitions in
Section~\ref{sec:solutions} we replace $\nu\Delta_h$ by $L_\mu$.

\needspace{9\baselineskip}
\pdfbookmark[2]{Characterization of initial traces}{intro.traces}
\begin{theorem}[Characterization of initial traces]\label{thm:trace}
Let $\mu\ge0$ and $1\le p<\infty$. A divergence-free distribution $u_0$ on $\T^3$
admits a weak solution of \eqref{eq:family} in $L^2(0,T;L^{2p})$ for some $T>0$ if
and only if $u_0\in X_p$. Every such solution has a representative in
$C([0,T];X_p)$ of finite $2$-variation.

For every $u_0\in X_p$ the solution can be taken global, with the properties of
Theorem~\ref{thm:main}.
\end{theorem}

The bound on the $2$-variation follows from the increment
estimate \eqref{eq:increment} in Proposition~\ref{prop:trace}.
Example~\ref{ex:variation} shows that the exponent $2$ is optimal
even for shear flows. Corollary~\ref{cor:sharp} rules out a larger
spatial exponent than $2p$ in \eqref{eq:bounds} for general
$u_0\in X_p$. Proposition~\ref{prop:obstructions} rules out the
time endpoint $r=2$ in \eqref{eq:vertical} for the shear in
Example~\ref{ex:shear}.

\begin{cor}[Nonuniqueness]\label{cor:many}
Consider \eqref{eq:ns} and let $1\le p<\infty$. For each $u_0\in X_p$ there are
infinitely many global weak solutions satisfying
Theorem~\ref{thm:main}\textup{(A)}, and infinitely many satisfying
Theorem~\ref{thm:main}\textup{(B)}. For each divergence-free $u_0\in H^{-s}$,
$s\ge1$, there are infinitely many global very weak solutions as in
Theorem~\ref{thm:very}. In all three cases the solutions may be chosen so that
\begin{equation}\label{eq:infinite}
 \lim_{t\downarrow0}\|u(t)\|_2=+\infty .
\end{equation}
\end{cor}

Even for smooth initial data, the solutions in Corollary~\ref{cor:many} satisfying
\eqref{eq:infinite} fail the energy inequality at $t=0$. They satisfy the energy
equality on every compact subinterval of $(0,\infty)$. Global regularity of
classical solutions for arbitrary smooth initial data remains open.

\subsection{The vanishing vertical viscosity limit}
For the shear of Example~\ref{ex:shear}, the linear evolution satisfies
\[
 \int_0^T\|e^{tL_\mu}u_0\|_2^2\dd t
 =\sum_{n\ne0}\frac{1-e^{-2\mu Tn^2}}{2\mu n^2}
 \simeq_T\mu^{-1/2}\quad\text{as }\mu\downarrow0 .
\]
The two-sided estimate follows by splitting the sum at $|n|=(\mu T)^{-1/2}$.

For each $u_0\in X_p$, both choices in
Theorem~\ref{thm:main} allow us to construct families with
$u^\mu\to u^0$ strongly in $L^2(0,T;L^{2p})$ as $\mu\downarrow0$.
The difference estimate \eqref{eq:rate} holds for both choices
when $\alpha<1/2$. At $\alpha=1/2$ the estimate depends on the
choice of family.

\needspace{12\baselineskip}
\pdfbookmark[2]{Vanishing vertical viscosity}{intro.viscosity}
\begin{theorem}[Vanishing vertical viscosity]\label{thm:family}
Let $\nu,M>0$. For the initial data specified in \textup{(i)} and
\textup{(ii)}, there exist families $(u^\mu)_{0\le\mu\le M}$
of global solutions of \eqref{eq:family} with $u^\mu(0)=u_0$
for every $\mu$. The following statements hold for all
$0<d<T<\infty$ and all integers $j\ge0$.

\smallskip
\noindent\textup{(i) Weak solutions.}
For $1\le p<\infty$ and $u_0\in X_p$, one may choose weak solutions with the
properties of Theorem~\ref{thm:main}, one family for each of \textup{(A)} and
\textup{(B)}.
In both cases $\mu\mapsto u^\mu$ is continuous into
\[
 C([0,T];X_p)\cap L^2(0,T;L^{2p}).
\]
In \textup{(A)} this map is also continuous into
$W^{1,1}(0,T;X_p)\cap L^{2,1}(0,T;L^{2p})$, and $\mu\mapsto\nabla u^\mu$ is
continuous into $L^1(0,T;L^{2p})$.

\smallskip
\noindent\textup{(ii) Very weak solutions.}
For $s\ge1$ and divergence-free $u_0\in H^{-s}$, one may choose very weak
solutions with the properties of Theorem~\ref{thm:very} such that
$\mu\mapsto u^\mu$ is continuous into $C([0,T];H^{-s})$.

\smallskip
\noindent\textup{(iii) Estimates for all three families.}
The map $\mu\mapsto u^\mu$ is continuous into $C^\infty([d,T]\times\T^3)$. Each
$\partial_3^j u^\mu$ depends continuously on $\mu$ in $L^q(0,T;L^\infty)$ for
$1\le q<2$. For $0\le\alpha<1/2$ and $\mu,\rho\in[0,M]$,
\begin{equation}\label{eq:rate}
 \sup_{0<t\le T} t^{-\alpha}\|\partial_3^j(u^\mu-u^\rho)(t)\|_\infty
 \le C_{j,\alpha,T}|\mu-\rho|,
\end{equation}
where the constant may depend on the family.

\smallskip
\noindent\textup{(iv) Endpoint estimates for (i)(B) and (ii).}
As $t\downarrow0$, $D_{\partial_3^j u^\mu}(t)\to0$ uniformly in $\mu$. For
$2<r<\infty$, as $\mu\to\rho$ in $[0,M]$,
\begin{equation}\label{eq:weightcont}
 \sup_{0<t\le T}D_{\partial_3^j(u^\mu-u^\rho)}(t)
 +\|D_{\partial_3^j(u^\mu-u^\rho)}\|_{L^r((0,T),\dd t/t)}
 \longrightarrow0 .
\end{equation}
For the endpoint $\alpha=1/2$, set
\[
 \omega_j(t)=\sup_{\substack{\mu,\rho\in[0,M]\\\mu\ne\rho}}
 \frac{\|\partial_3^j(u^\mu-u^\rho)(t)\|_\infty}
      {|\mu-\rho|\sqrt t}.
\]
Then for every $2<r<\infty$,
\begin{equation}\label{eq:half}
 \lim_{t\downarrow0}\omega_j(t)=0,\qquad
 \int_0^T\omega_j(t)^r\,\frac{\dd t}{t}<\infty .
\end{equation}
\smallskip
\noindent\textup{(v) Multiplicity.}
In each of the three cases there are infinitely many such families, pairwise
distinct at $t=1$ for each $\mu$, for which \eqref{eq:infinite} holds uniformly in
$\mu$.
\end{theorem}

For the shear in Example~\ref{ex:shear} and each fixed $\mu>0$,
Proposition~\ref{prop:rateobstruction} gives
\[
 \int_0^T\|u^\mu(t)-u^0(t)\|_\infty^2\,\frac{\dd t}{t^2}=\infty
\]
for either family in Theorem~\ref{thm:family}\textup{(i)}.
Thus even for $j=0$ one cannot take $r=2$ in \eqref{eq:half}
or replace $\sqrt t$ in the denominator of $\omega_j$ by
$t^{1/2+\delta}$ with $\delta>0$. For the family in
\textup{(i)(A)}, Proposition~\ref{prop:rateobstruction} also gives
$\limsup_{t\downarrow0}t^{-1/2}\|u^\mu(t)-u^0(t)\|_\infty=\infty$.

For both families of weak solutions in Theorem~\ref{thm:family}\textup{(i)},
strong convergence in $L^2(0,T;L^{2p})$ gives
\[
 u^\mu\otimes u^\mu\longrightarrow u^0\otimes u^0
 \quad\text{in }L^1(0,T;L^p)\quad\text{as }\mu\downarrow0 .
\]
Theorem~\ref{thm:family} concerns a choice of solutions for one
fixed datum. Uniqueness of the limit among weak solutions and
continuous dependence on $u_0$ do not follow.

\subsection{Initial data in Besov and Triebel--Lizorkin spaces}
By Theorem~\ref{thm:trace}, the existence problem for all
solenoidal data in a given function space reduces to the
inclusion of its solenoidal subspace in $X_p$.
In $B^{a,b}_{r,q,\mathrm{mix}}$ the indices $a$ and $b$ measure
horizontal and vertical regularity, respectively. We give the
definitions of the function spaces in Section~\ref{sec:necessity}.

Let $1\le p<\infty$, $1\le r,q\le\infty$, $\mu\ge0$ and $\sigma,a,b\in\R$. We write
\begin{equation}\label{eq:shift}
 \delta=(1/r-1/p)_+,\qquad
 q_*=\begin{cases}p,&r<p,\\ \min(r,2),&r\ge p.\end{cases}
\end{equation}

\begin{theorem}[Besov spaces]\label{thm:mixed}
Every divergence-free $u_0\in B^{a,b}_{r,q,\mathrm{mix}}$ admits a local weak
solution of \eqref{eq:family} in $L^2_tL^{2p}_x$ if and only if
\begin{equation}\label{eq:region}
 a\ge 2\delta-1,\qquad b\ge\delta-1,\qquad a+b\ge 3\delta-1,
\end{equation}
with the additional requirement that $q\le q_*$ whenever equality holds in at
least one of the three inequalities.

Every divergence-free $u_0\in B^\sigma_{r,q}$ admits a local weak solution of
\eqref{eq:family} in $L^2_tL^{2p}_x$ if and only if
\begin{equation}\label{eq:isoB}
 \sigma>-1+3\delta\quad\text{or}\quad
 \sigma=-1+3\delta\ \text{ and }\ q\le q_* .
\end{equation}
\end{theorem}

\begin{theorem}[Triebel--Lizorkin spaces]\label{thm:triebel}
Every divergence-free $u_0\in F^\sigma_{r,q}$ admits a local weak solution of
\eqref{eq:family} in $L^2_tL^{2p}_x$ if and only if
\begin{equation}\label{eq:isoF}
 \sigma>-1+3\delta\quad\text{or}\quad
 \sigma=-1+3\delta\ \text{ and }\ (r<p\ \text{or}\ q\le2).
\end{equation}
\end{theorem}

For $p=1$ the isotropic criteria \eqref{eq:isoB} and \eqref{eq:isoF} also follow
from Cheskidov and Hou \cite[Corollary 1.6]{CH}. Indeed, by \cite[Theorem 1.5]{CH}
and Theorem~\ref{thm:trace}, the set of initial data for weak solutions is $X_1$
both for the full Laplacian and for horizontal dissipation. We use the lifting
estimate from \cite[Section 6.4, (6.2)]{CH} for the endpoint $F^{-1}_{1,2}$ in
Section~\ref{sec:spaces}.

When $p=1$, \eqref{eq:shift} gives $\delta=0$, and \eqref{eq:region} reduces to
$a\ge-1$, $b\ge-1$ and $a+b\ge-1$. For instance, $a=b=-3/5$ satisfies the first
two inequalities but violates the third. If $a=-1$, the restriction
$q\le\min(r,2)$ persists for arbitrarily large $b>0$.

For very weak solutions, continuity at $t=0$ in a space of
smoothness index $-s<-1$ forces the trace to belong to the
closure of the smooth functions. The converse below extends
\cite[Proposition~1.8]{CH} to \eqref{eq:family}.

\needspace{10\baselineskip}
\begin{prop}[Continuity of very weak solutions]\label{prop:little}
Let $s>1$, $1\le r,q\le\infty$, $\mu\ge0$, and let $Y$ be either $B^{-s}_{r,q}$ or
$F^{-s}_{r,q}$. A divergence-free distribution $u_0$ admits a global very weak
solution of \eqref{eq:family} satisfying
\[
 u^\mu\in C([0,\infty);Y)\cap C^\infty((0,\infty)\times\T^3),
 \qquad u^\mu(0)=u_0,
\]
if and only if $u_0\in\overline{C^\infty}^{\,Y}$. For each such $u_0$ and each
$M>0$ there are infinitely many families of these solutions for which
\[
 [0,M]\ni\mu\longmapsto u^\mu\in C([0,T];Y)
\]
is continuous for every $T>0$. The families may be chosen to satisfy \eqref{eq:vertical},
\eqref{eq:strongB} and \eqref{eq:rate}--\eqref{eq:half}.
\end{prop}

\subsection{Related work}
For the Navier--Stokes equations with the full Laplacian, Cheskidov and Hou
\cite[Theorems 1.1, 1.3 and 1.5]{CH} constructed global very weak solutions smooth
at positive times for arbitrary solenoidal distributions on $\T^d$, $d\ge2$. They
characterized the initial traces of weak solutions by the representation
\eqref{eq:space} with $p=1$. For $u_0\in W^{-1,p}$, $1<p<\infty$, their solutions
belong to $L^2(0,T;L^q)$ for all $q<2p$. In dimension three,
Theorem~\ref{thm:trace} gives the endpoint $q=2p$ for every $\mu\ge0$, including
$\mu=\nu$. Theorems~\ref{thm:mixed} and~\ref{thm:triebel} give the corresponding
sharp conditions on the indices of the initial data spaces.

For horizontal viscosity, Paicu \cite{Paicu} studied well-posedness in a critical
anisotropic space on the torus. Gallagher and Yotopoulos \cite[Theorem 1]{GY}
obtained large global solutions for data varying slowly in the vertical variable.
Here the initial datum may be singular in $x_3$, as in Example~\ref{ex:shear}, and
our construction gives smoothness for every $t>0$.

Bourgain and Pavlovi\'c \cite[Section~3]{BP} used interactions of
high Fourier modes to produce norm inflation at low frequencies. Palasek
\cite[Theorem 1.1 and Remark 1.2]{Palasek} constructed solutions with arbitrarily
large norm growth starting from smooth data bounded in $\mathrm{BMO}^{-1}$.
Coiculescu and Palasek \cite{CP} proved nonuniqueness of global solutions smooth
for $t>0$ for certain initial data in $\mathrm{BMO}^{-1}$. Chen, Liu and Yin
\cite[Theorem 1.1 and (1.4)]{CLY} obtained pairs of solutions in
$L^{2,r}_tL^\infty_x$, $r>2$, for a common initial datum chosen near a smooth
background in a critical Besov space.

Nonuniqueness for \eqref{eq:ns} with zero initial datum on a short time interval
also follows from Cheskidov, Dai and Palasek \cite[Theorem 1.1]{CDP}. Indeed, take
$d=2$, $T_*=0$ and zero initial velocity in their theorem. If $v$ is the resulting
two-dimensional solution with unit viscosity, then $(\nu v(\nu t,x_h),0)$ solves
\eqref{eq:ns}. Corollary~\ref{cor:many} allows one to prescribe an arbitrary
initial trace in $X_p$, including traces depending on all three variables.

\subsection{The horizontal oscillations}
We adapt the forward energy cascade construction of Cheskidov
and Hou \cite[Sections~1.1 and~2]{CH}. Each iterate solves the
Navier--Stokes equations exactly, with a modified initial velocity.
The main difficulty is the loss of a vertical derivative in the
Duhamel integral. For instance, even at zero background velocity,
the analogue of \cite[Lemma~5.1, (5.3)]{CH} would require
\[
 \|E_t\B G\|_\infty\lesssim t^{-1/2}\|G\|_\infty .
\]
For $G=(e_1\otimes e_3+e_3\otimes e_1)\sin(Nx_3)$ we have
$E_t\B G=N e_1\cos(Nx_3)$. Removing the modes with $k_h=0$ does not restore the bound.
With $\sin(x_2+Nx_3)$ in place of $\sin(Nx_3)$ the left-hand
side is $N e^{-\nu t}$, still unbounded at fixed $t>0$.

Let $U$ solve \eqref{eq:ns} smoothly on $[0,1]$. To change its
initial velocity by $\B(a^2\theta\otimes\theta)$, we add a second
perturbation $\B W_\lambda$ with phase $\lambda\eta\cdot x$,
where $\eta_3=0$ and $\eta\cdot\theta=0$.
Writing $F_\tau=e^{\nu|\eta|^2\tau\partial_y^2}F$ for the heat
evolution of the profile on $\T$, the leading oscillatory velocity is
\[
 \lambda a(x)\theta F'_{\lambda^2t}(\lambda\eta\cdot x).
\]
We denote the average in $y$ by $\av{\cdot}$. By the normalization
\eqref{eq:impulse}, the phase average of the corresponding quadratic
stress satisfies
\[
 \int_0^\infty \lambda^2\av{|F'_{\lambda^2t}|^2}
           a^2\theta\otimes\theta\dd t=a^2\theta\otimes\theta .
\]
The sign of the Duhamel term in \eqref{eq:mild} accounts for the
cancellation of the prescribed change in the initial velocity.

Proposition~\ref{prop:step} proves this cancellation for the exact
solution with initial value \eqref{eq:newdata}. We treat the phase
as an independent periodic variable $y$ in \eqref{eq:lift}.
The physical velocity is obtained by restriction to
$y=\lambda\eta\cdot x$ as in \eqref{eq:physical}. Differentiation
in $x_3$ commutes with this restriction. We estimate the phase
average by \eqref{eq:meanexit} and the oscillatory part by
\eqref{eq:zdecay}. Together they give \eqref{eq:away}, an
$O(\lambda^{-1})$ error in $H^m$ after a time of order
$\lambda^{-2}\log\lambda$.

The six rank-one matrices in \eqref{eq:decomp} allow us to correct
an arbitrary symmetric stress modulo a scalar multiple of the
identity. At each stage we subtract the preceding oscillatory
stress from the next increment of the prescribed stress
\eqref{eq:rec}. To reach $L^2_tL^{2p}_x$ we measure the residual
with a weight that decays logarithmically at zero, as in
\cite[Lemma~3.4 and (4.9)]{CH}, and grows like the $p$th power at
infinity. The summability estimate \eqref{eq:summable} and the
bounds \eqref{eq:tail}--\eqref{eq:early} yield absolute convergence
of the velocity increments in $L^2(0,1;L^{2p})$
(Lemma~\ref{lem:spacetime}).

For \eqref{eq:strongA} we fix a single profile in each direction.
For \eqref{eq:strongB} we distribute the $L^2$ mass of each profile
over lacunary frequencies. Lemma~\ref{lem:profiles} makes the
time-weighted norms small while preserving \eqref{eq:impulse}.
In both constructions, Lemma~\ref{lem:smooth} gives convergence
in $C([d,1];H^m)$ for every $d>0$ and every $m$.

We choose the amplitudes, profiles and frequencies independently
of $\mu\in[0,M]$. The difference quotients in $\mu$ therefore have
zero initial value at every step. For $\alpha<1/2$, summing
\eqref{eq:qearly} and \eqref{eq:qlate} gives \eqref{eq:rate}.
At $\alpha=1/2$ the expansion \eqref{eq:qexpansion} isolates
$t\partial_3^2u^\rho_\lambda$ as the leading term. After division
by $\sqrt t$ the resulting weight is precisely the one in
\eqref{eq:weighted}. Summing \eqref{eq:qsum} over the iteration gives
\eqref{eq:half}.

\subsection{Notation and organization}
We write $[\,\cdot\,]_h$ for the horizontal average.
The inequalities $A\lesssim B$ and $A\simeq B$ mean
$A\le CB$ and $C^{-1}B\le A\le CB$, respectively.
Subscripts indicate the dependence of $C$ on parameters.

Section~\ref{sec:wave} proves Proposition~\ref{prop:step}.
Section~\ref{sec:gauge} states Proposition~\ref{prop:construction}
and decomposes the initial stress. We first carry out the iteration
at $\mu=0$ in Section~\ref{sec:iteration}, then prove the estimates
uniform in $\mu$ in Section~\ref{sec:uniform}.
Section~\ref{sec:proofs} gives the global continuation, the
necessity of the trace condition, the optimality results and the
applications to function spaces.

\section{Evolution of a horizontal oscillation}\label{sec:wave}

The basic step in the construction is Proposition~\ref{prop:step}.
We add a rapidly oscillating velocity to a smooth solution at time zero.
Its quadratic self-interaction cancels the contribution of a prescribed
rank-one stress on a time interval of length $O(\lambda^{-2}\log\lambda)$,
where $\lambda$ is the horizontal frequency.
The key estimate is \eqref{eq:gap}, which separates the frequencies damped
by horizontal viscosity from those controlled by higher Sobolev norms.

\subsection{Function spaces}\label{sec:necessity}
We first identify the trace space $X_p$ in \eqref{eq:space} for
$1<p<\infty$. For a mean-zero solenoidal distribution $f$, define
\begin{equation}\label{eq:inverse}
 \mathcal R f=\nabla\Delta^{-1}f+(\nabla\Delta^{-1}f)^T ,
\end{equation}
where $\Delta$ denotes the full Laplacian. Since $\dv f=0$,
$\dv\mathcal R f=f$. Plancherel's theorem gives
$\|\mathcal R f\|_{H^{1-s}}\lesssim_s\|f\|_{H^{-s}}$ by Plancherel's theorem. For $1<p<\infty$,
\[
 \|\mathcal R f\|_p\lesssim_p\|f\|_{W^{-1,p}},\qquad
 \|\B S\|_{W^{-1,p}}\lesssim_p\|S\|_p .
\]
To prove the first inequality, view each component $f^{(l)}$ as a
linear functional on the graph of $\psi\mapsto\nabla\psi$ in
$(L^{p'})^4$. The Hahn--Banach theorem and $L^p$ duality give
\[
 f^{(l)}=f_0+\sum_{i=1}^3\partial_i f_i,\qquad
 \sum_{i=0}^3\|f_i\|_p\lesssim_p\|f^{(l)}\|_{W^{-1,p}}.
\]
The kernel of $\nabla\Delta^{-1}$ is integrable, and
$\nabla\Delta^{-1}\partial_i$ has components given by products of Riesz
transforms. The $L^p$ bound on the torus follows from de Leeuw's
restriction theorem~\cite{deLeeuw} after multiplying the Euclidean
symbol by a smooth cutoff that vanishes near zero and equals one for
$|\xi|\ge1$. The estimate for $\B$ follows by duality from the
boundedness of $\PP$ on $W^{1,p'}$. Thus any solenoidal
$f\in W^{-1,p}$ satisfies
$f=\widehat f(0)+\B\mathcal R(f-\widehat f(0))$.
Together the two estimates identify $X_p$ with the solenoidal
subspace of $W^{-1,p}$, with equivalent norms.

For the embeddings in Section~\ref{sec:spaces} we use inhomogeneous
Littlewood--Paley projections $\Delta_j$, $\Delta_j^h$ and $\Delta_j^v$
on $\T^3$, $\T^2_{x_h}$ and $\T_{x_3}$, respectively. In each case
the multipliers form a smooth, real, even partition of unity. The
zeroth multiplier is supported in a ball and the others are dyadic
dilates of a single annular multiplier. Write
$\Delta_{jk}=\Delta_j^h\Delta_k^v$.

For $1\le r,q\le\infty$ and $\sigma,a,b\in\R$, the isotropic and product Besov
norms are given by
\begin{align*}
 \|f\|_{B^\sigma_{r,q}}
 &=\big\|(2^{\sigma j}\|\Delta_j f\|_r)_{j\ge0}\big\|_{\ell^q},\\
 \|f\|_{B^{a,b}_{r,q,\mathrm{mix}}}
 &=\big\|(2^{aj+bk}\|\Delta_{jk} f\|_r)_{j,k\ge0}\big\|_{\ell^q}.
\end{align*}
In the space of dominating mixed smoothness $B^{a,b}_{r,q,\mathrm{mix}}$ we take a
single $\ell^q$ norm over all pairs $(j,k)$.

For $r<\infty$ the Triebel--Lizorkin norm is
\[
 \|f\|_{F^\sigma_{r,q}}
 =\big\|(2^{\sigma j}\Delta_j f)_{j\ge0}\big\|_{L^r(\ell^q)}.
\]
For $r=\infty$ we set
\[
 \|f\|_{F^\sigma_{\infty,q}}
 =\sup_{\ell\ge0}\sup_Q
 \left(\frac1{|Q|}\int_Q\sum_{j\ge\ell}
 |2^{\sigma j}\Delta_j f|^q\dd x\right)^{1/q},
\]
where $Q$ ranges over all translates of the cube of side $2\pi\,2^{-\ell}$ in
$\T^3$. In particular, $Q=\T^3$ for $\ell=0$. We use the usual suprema when
$q=\infty$.

\begin{remark}\label{rem:mild}
Write $E_t^\mu=e^{tL_\mu}$, so that $E_t^0=E_t$. For a weak
solution of \eqref{eq:family}, Duhamel's formula reads
\begin{equation}\label{eq:mild}
 u(t)=E_t^\mu u_0-\B\int_0^t E_{t-s}^\mu(u\otimes u)(s)\dd s .
\end{equation}
Indeed, $H^3(\T^3)\hookrightarrow W^{1,\infty}(\T^3)$ and
the projected equation imply
\[
 \|\partial_tu\|_{H^{-3}}\lesssim_{\nu,\mu}\|u\|_2+\|u\|_2^2 .
\]
Since the right-hand side belongs to $L^1(0,T)$, $u$ has an
absolutely continuous representative in $H^{-3}$ on $[0,T]$.
Its trace at zero is $u_0$ by the weak formulation
\eqref{eq:weak} with $L_\mu$ in place of $\nu\Delta_h$. We use
this representative throughout. For a smooth solenoidal $\phi$,
test the weak formulation with $E_{t-s}^\mu\phi$ multiplied by a
time cutoff at $s=t$. Removing the cutoff gives \eqref{eq:mild}
in distributions.

For a very weak solution the argument gives the analogous identity
on every $[s,t]\subset(0,T)$, with initial term
$E_{t-s}^\mu u(s)$. Continuity of the pairings with smooth tests at
positive times ensures that the distributional limit at zero is
unchanged by the choice of representative.

The semigroup $E_t^\mu$ commutes with $\B$ and is a strongly continuous
contraction on $L^p$, $1\le p<\infty$. By \eqref{eq:space} it has the same
properties on $X_p$. In particular,
\[
 \|u(t)-E_t^\mu u_0\|_{X_p}
 \le\int_0^t\|u(s)\|_{2p}^2\dd s
\]
whenever the integral is finite.
\end{remark}

\subsection{Geometric decomposition}
Let $\theta_1,\ldots,\theta_6$ be the six vectors $e_i\pm e_l$,
$1\le i<l\le3$. Choose horizontal wave vectors $\eta_j\in\Z^3$
orthogonal to $\theta_j$ according to
\[
 \begin{array}{c|ccc}
 \theta_j & e_1\pm e_2 & e_1\pm e_3 & e_2\pm e_3\\
 \hline
 \eta_j & e_1\mp e_2 & e_2 & e_1 .
 \end{array}
\]
The six matrices $T_j=\theta_j\otimes\theta_j$ form a basis of
$\Sym$. For each $i<l$, the difference of the two corresponding
matrices is $2(e_i\otimes e_l+e_l\otimes e_i)$, and their sum is
$2(e_i\otimes e_i+e_l\otimes e_l)$. The three sums span the
diagonal matrices and add up to $4I$.

Let $\ell_j$ be the coordinate forms in this basis, so that
$R=\sum_j\ell_j(R)T_j$. Fix $C_*>\max_j\|\ell_j\|$ with respect to the Euclidean
matrix norm. For any smooth symmetric tensor field $R$ and $\delta>0$, set
\begin{equation}\label{eq:geom}
 a_j=\big(\ell_j(R)+C_*(|R|^2+\delta^2)^{1/2}\big)^{1/2}.
\end{equation}
The choice of $C_*$ ensures that $\ell_j(R)+C_*(|R|^2+\delta^2)^{1/2}>0$,
so the amplitudes are smooth. Since $\sum_j T_j=4I$ and
$\PP\nabla=0$, adding a scalar matrix to the stress leaves its
projected divergence unchanged. In particular,
\begin{equation}\label{eq:decomp}
 \begin{gathered}
 \sum_j a_j^2T_j=R+4C_*(|R|^2+\delta^2)^{1/2}I,\\
 \sum_j a_j^2\le C(|R|+\delta),\qquad
 \sum_j\B(a_j^2T_j)=\B R.
 \end{gathered}
\end{equation}

\subsection{Concentration profiles}\label{sec:profiles}
Let $\theta\in\R^3\setminus\{0\}$ and $\eta\in\Z^3$ satisfy
\begin{equation}\label{eq:perp}
 \eta_3=0,\qquad \eta\ne0,\qquad \eta\cdot\theta=0.
\end{equation}
For a real-valued profile $F\in C^\infty(\T)$ we impose the normalization
\begin{equation}\label{eq:normalize}
 \av F=0,\qquad \av{F^2}=2\nu|\eta|^2.
\end{equation}
Let $c=\nu|\eta|^2$ and $F_\tau=e^{c\tau\partial_y^2}F$. Primes denote derivatives
in $y$. As $\av F=0$, the energy identity for the heat equation gives
\begin{equation}\label{eq:impulse}
 \int_0^\infty\av{|F_\tau'|^2}\dd\tau=1.
\end{equation}

Identity \eqref{eq:impulse} fixes the time integral of the averaged
quadratic stress in Proposition~\ref{prop:step}. To sum the amplitudes
in Lemma~\ref{lem:gauge}, we need $F$ supported in a short interval.
For \eqref{eq:strongB} we also need
$\sup_{\tau>0}\tau^{d/2}\|\partial_y^d F_\tau\|_\infty$ small for
$d=1,2$. The dilation $F(y)\mapsto F(ky)$, $k\in\N$, preserves
\eqref{eq:normalize} and both suprema. We obtain the required smallness by distributing the
$L^2$ mass over a lacunary sequence of frequencies.

\begin{lemma}\label{lem:profiles}
Let $c=\nu|\eta|^2>0$ and $0<\rho<1$. There exist real-valued
$F_N\in C^\infty(\T)$, $N\ge1$, satisfying \eqref{eq:normalize} and supported in a
common interval of normalized length at most $\rho$, with
$\sup_N\|F_N\|_\infty<\infty$. Let $F_{N,\tau}=e^{c\tau\partial_y^2}F_N$ and set
\[
 B_N(\tau)=\sqrt\tau\|F_{N,\tau}'\|_\infty+
                       \tau\|F_{N,\tau}''\|_\infty.
\]
Then there exists a constant $C$ depending only on $c,\rho$ such that
\begin{equation}\label{eq:profilecost}
 \sup_{\tau>0}B_N(\tau)\le C N^{-1/2},\qquad
 \int_0^\infty B_N(\tau)^2\,\frac{\dd\tau}{\tau}\le C.
\end{equation}
In particular, $\int_0^\infty\|F_{N,\tau}'\|_\infty^2\dd\tau\le C$ and $B_N\to0$
in $L^r(\dd\tau/\tau)$ for every $r>2$.
\end{lemma}
\begin{proof}
Fix a nonzero even $\chi\in C^\infty(\T)$ with $0\le\chi\le1$,
supported in the interval of normalized length $\rho$ centered at
zero. Starting from $f_0=0$, define for $1\le j\le N$
\[
 b_j=\chi(1-f_{j-1}^2),\qquad
 g_j=b_j\sin(M_jy),\qquad f_j=f_{j-1}+\frac{g_j}{2\sqrt N}.
\]
The factor $1-f_{j-1}^2$ keeps $|f_j|\le1$, since
$z+(1-z^2)/2\le1$ for $0\le z\le1$. By induction $b_j$ is even,
$g_j$ and $f_j$ are odd, and all three functions are supported in
$\operatorname{supp}\chi$.

Once $M_1,\ldots,M_{j-1}$ have been chosen, $b_j$ and $f_{j-1}$
are fixed. The Riemann--Lebesgue lemma gives
\begin{align*}
 \av{f_j^2}
 &=\av{f_{j-1}^2}+\frac{\av{f_{j-1}g_j}}{\sqrt N}
                         +\frac{\av{g_j^2}}{4N}\\
 &\longrightarrow \av{f_{j-1}^2}+\frac{\av{b_j^2}}{8N}
 \qquad\text{as }M_j\to\infty.
\end{align*}
Choose $M_j\in\N$ sufficiently large that $M_j\ge2M_{j-1}$
for $j>1$ and
\begin{gather*}
 \|b_j'\|_\infty+\|b_j''\|_\infty\le M_j,\\
 \av{f_j^2}\ge\av{f_{j-1}^2}+\frac{\av{b_j^2}}{8N}
                        -\frac{\av{\chi^2}}{32N}.
\end{gather*}
Using $\av{b_j^2}\ge\av{\chi^2}-2\av{f_{j-1}^2}$ and iterating gives
\begin{align*}
 \av{f_j^2}&\ge\left(1-\frac1{4N}\right)\av{f_{j-1}^2}
                    +\frac3{32N}\av{\chi^2},\\
 \av{f_N^2}&\ge\tfrac38\av{\chi^2}
                   \left(1-\left(1-\tfrac1{4N}\right)^N\right)\\
            &\ge\tfrac38\av{\chi^2}(1-e^{-1/4}).
\end{align*}
Consequently $F_N=(2c/\av{f_N^2})^{1/2}f_N$ is uniformly bounded
and satisfies \eqref{eq:normalize} by oddness and the choice of scale.

We estimate each oscillation separately on either side of the time scale
$M_j^{-2}$. For $d=1,2$, the bounds on $b_j$ give
$\|\partial_y^d g_j\|_\infty\le C M_j^d$. By oddness,
$G_j(y)=\int_0^y g_j(z)\dd z$ is periodic. Integrating by parts twice on
$0\le y\le2\pi$ yields
\[
 \|G_j\|_\infty
 \le \frac{2\|b_j\|_\infty}{M_j}
 +\frac{2\|b_j'\|_\infty+2\pi\|b_j''\|_\infty}{M_j^2}
 \le\frac C{M_j}.
\]
For $\tau\le M_j^{-2}$ we use heat contraction on
$\partial_y^d g_j$. For $\tau\ge M_j^{-2}$ we convolve $G_j$ with
the $(d+1)$st derivative of the heat kernel. The two estimates yield
\[
 \tau^{d/2}\|\partial_y^d e^{c\tau\partial_y^2}g_j\|_\infty
 \le C_c \min\{(M_j\sqrt\tau)^d,(M_j\sqrt\tau)^{-1}\}.
\]
For the second bound we used that the $(d+1)$st derivative of the periodized
Gaussian has $L^1$ norm at most $C_c\tau^{-(d+1)/2}$, by the corresponding
estimate on $\R$.

Summing over $j$ in the formula for $F_N$ yields
\[
 B_N(\tau)\le \frac C{\sqrt N}
 \sum_{j=1}^N\min\{M_j\sqrt\tau,(M_j\sqrt\tau)^{-1}\}.
\]
Since $M_{j+1}\ge2M_j$, the terms on either side of $M_j\sqrt\tau=1$ sum to at
most $2$ each. Moreover, after the change of variables $s=M_j\sqrt\tau$, the
integral of each summand against $\dd\tau/\tau$ equals
\[
 2\int_0^1\dd s+2\int_1^\infty s^{-2}\dd s=4.
\]
The geometric sum gives $\|B_N\|_\infty\le C/\sqrt N$.
Integration of the sum gives
\[
 \int_0^\infty B_N^2\,\frac{\dd\tau}{\tau}
 \le\|B_N\|_\infty\int_0^\infty B_N\,\frac{\dd\tau}{\tau}
  \le \frac{C}{\sqrt N}\frac{4N}{\sqrt N}\le C'.
\]
This proves \eqref{eq:profilecost}. For $2<r<\infty$, integration
of $B_N^r\le\|B_N\|_\infty^{r-2} B_N^2$ gives the asserted convergence.
\end{proof}

\subsection{Energy estimates for smooth solutions}\label{sec:energy}

The local theory below applies both on $\T^3$ and on the product
torus $\T^3_x\times\T_y$ of Section~\ref{subsec:perturbation}.
For integers $j\ge0$ we use the full Sobolev norm
$\|v\|_{H^j}^2=\sum_{|\alpha|\le j}\|\partial^\alpha v\|_2^2$,
including derivatives in $y$ on the product torus.

\begin{lemma}\label{lem:local}
Let $d=3$ or $4$ and let $D=(D_1,D_2,D_3)$ consist of real
constant-coefficient first-order differential operators on $\T^d$
with coefficients bounded by $L$ and no zeroth-order terms. At each
frequency where $D$ has symbol $i\zeta$, let $\PP_D$ have symbol
$P(\zeta)$. For smooth data satisfying $D\cdot V(0)=0$, the system
\begin{equation}\label{eq:local}
 \partial_\tau V-\nu(D_1^2+D_2^2)V+\PP_D[(V\cdot D)V]=0
\end{equation}
has a unique smooth local solution. For each integer $j>d/2+1$,
the solution continues as long as its $H^j$ norm stays bounded.
Let $A$ be smooth with $D\cdot A=0$, and let $R_A$ denote the
left-hand side of \eqref{eq:local} evaluated at $A$. Then
$e=\|V-A\|_{H^j}$ satisfies
\begin{equation}\label{eq:comparison}
 e'\le C_{j,L}\big(\|A\|_{H^{j+1}}e+e^2\big)+\|R_A\|_{H^j}.
\end{equation}
No lower bound on $|\zeta|$ is required, even at high frequencies.
\end{lemma}
\begin{proof}
At each frequency $\PP_D$ is an orthogonal projection, equal to
$I$ when $\zeta=0$. It commutes with derivatives, and
$D\cdot\PP_D=0$. Applying $D\cdot$ to \eqref{eq:local} gives the
homogeneous heat equation for $D\cdot V$ with zero initial value.

For $D\cdot b=0$, integration by parts gives $\ip{(b\cdot D)z}{z}=0$. The Leibniz
rule and Gagliardo--Nirenberg interpolation \cite{Nirenberg} give, for integers
$\ell\ge1$,
\[
 \sum_{|\alpha|\le\ell}\|[\partial^\alpha,b\cdot D]z\|_2
 \lesssim_{\ell,L}\|\nabla b\|_\infty\|z\|_{H^\ell}
                 +\|b\|_{H^\ell}\|\nabla z\|_\infty .
\]
For $|\alpha|=n\ge2$, the term with $i$ derivatives on $b$ is
estimated by H\"older's inequality with exponents
$2(n-1)/(i-1)$ and $2(n-1)/(n-i)$, interpreted as $\infty$ when
the denominator vanishes. Interpolation between the first and
$n$th derivatives gives the stated bound.

With $z=V-A$, the difference of the two transport terms is
$(V\cdot D)z+(z\cdot D)A$. Since $D\cdot z=0$, the projection
drops out of the $H^j$ inner product with $z$. For the first term
we use the commutator estimate and $H^j\hookrightarrow W^{1,\infty}$,
and for the second the product estimate
$\|(z\cdot D)A\|_{H^j}\lesssim_{j,L} e\|A\|_{H^{j+1}}$.
Discarding the nonnegative dissipation gives \eqref{eq:comparison}
for almost every $\tau$, by regularizing $e$ as
$(e^2+\delta^2)^{1/2}$ and letting $\delta\downarrow0$.
Taking $A$ to be a second solution yields uniqueness by Gronwall's
inequality.

For the Fourier--Galerkin approximations $V_N$ on $|k|\le N$,
the spectral projection preserves the constraint and drops out of
the energy identity. The same commutator estimate gives, for
$\ell\ge j$,
\[
 \frac{\dd}{\dd\tau}\|V_N\|_{H^\ell}
 \le C_{\ell,L}\|\nabla V_N\|_\infty\|V_N\|_{H^\ell}.
\]
With $\ell=j$, Sobolev embedding yields a uniform $H^j$ bound on
$[0,T]$ for $T=c_{j,L}/(1+\|V(0)\|_{H^j})$. Gronwall's inequality
then bounds every higher Sobolev norm on the same interval.
For each $\ell\ge j$ the equation bounds $\partial_\tau V_N$ in
$H^\ell$ in terms of the $H^{\ell+2}$ bound. The compact embedding
$H^{\ell+2}\hookrightarrow H^\ell$ and the Arzel\`a--Ascoli theorem
give a subsequence converging in every $C([0,T];H^\ell)$ by
diagonal extraction. The limit solves \eqref{eq:local} with the
prescribed data. Differentiation in time yields smoothness. The
lifespan bound at level $j$ gives the continuation criterion.
\end{proof}

We shall use \eqref{eq:comparison} to continue solutions on $\T^3$
after the rapid decay of the oscillation.
Let $U$ be a smooth solution of \eqref{eq:ns} on $[0,1]$ and $m\ge4$ an integer.
There are constants $\delta_{U,m}>0$ and $C_{U,m}$ independent of $t_*\in[0,1)$
such that any smooth solenoidal datum $v_*$ with
$\|v_*-U(t_*)\|_{H^m}<\delta_{U,m}$ generates a smooth solution $v$ on $[t_*,1]$
satisfying
\begin{equation}\label{eq:stable}
 \|v-U\|_{C([t_*,1];H^m)}\le C_{U,m}\|v_*-U(t_*)\|_{H^m}.
\end{equation}
Indeed, apply \eqref{eq:comparison} with $D=\nabla$, $j=m$ and
$A=U$. Since $R_U=0$, as long as $\|v-U\|_{H^m}\le1$ we have
\[
 \frac{\dd}{\dd t}\|v-U\|_{H^m}
 \le C_m(1+\|U\|_{H^{m+1}})\|v-U\|_{H^m}.
\]
Take $C_{U,m}=\exp(C_m\int_0^1(1+\|U(t)\|_{H^{m+1}})\dd t)$ and
$\delta_{U,m}=(2C_{U,m})^{-1}$. Gronwall's inequality and the
continuation criterion of Lemma~\ref{lem:local} yield \eqref{eq:stable}.

\begin{lemma}\label{lem:small}
There is $\kappa_\nu>0$ such that smooth, solenoidal, mean-zero data of $H^4$ norm
at most $\kappa_\nu$ generate a global smooth solution of \eqref{eq:ns} with
$\|u(t)\|_{H^4}\le\|u(0)\|_{H^4}$ for every $t\ge0$.
\end{lemma}
\begin{proof}
Decompose $u=b+w$ into its horizontal average $b=[u]_h$ and
the fluctuation $w=u-b$. Integrating \eqref{eq:ns} preserves the
zero spatial mean. Averaging $\dv u=0$ gives $\partial_3 b_3=0$,
hence $b_3=0$. We show that every nonzero term in the nonlinear
energy estimate contains at least two factors of $w$.
After cancellation of the leading transport term, the nonlinear
terms in the $H^4$ energy identity have the form
\[
 \int (\partial^\beta u\cdot\nabla)\partial^{\alpha-\beta}u
                       \cdot\partial^\alpha u,\qquad
 0<\beta\le\alpha,\quad |\alpha|\le4 ,
\]
where $0<\beta$ means $|\beta|>0$. The term with three factors
of $b$ vanishes because $b$ is horizontal and depends only on
$x_3$. Terms with just one factor of $w$ vanish on horizontal
averaging. The first two factors have derivative orders at most
four with sum at most five, so one has order at most two. We
estimate that factor in $L^\infty$ by $H^2(\T^3)\hookrightarrow
L^\infty$ and the other two in $L^2$. Each integral is bounded
by $C\|u\|_{H^4}\|w\|_{H^4}^2$. The horizontal Poincar\'e
inequality $\|w\|_{H^4}\le\|\nabla_h u\|_{H^4}$ gives
\[
 \tfrac12\frac{\dd}{\dd t}\|u\|_{H^4}^2+
 \nu\|\nabla_hu\|_{H^4}^2
 \le C\|u\|_{H^4}\|\nabla_hu\|_{H^4}^2 .
\]
Choose $\kappa_\nu$ so that $2C\kappa_\nu<\nu$. The $H^4$ norm is nonincreasing as
long as it is below $2\kappa_\nu$. The continuation criterion in
Lemma~\ref{lem:local} gives global existence.
\end{proof}

\subsection{A single horizontal oscillation}\label{subsec:perturbation}
Fix $\theta,\eta,F$ as in \eqref{eq:perp}--\eqref{eq:normalize}.
The oscillation has phase $\lambda\eta\cdot x$ and leading velocity
parallel to $\theta$. For $a\in C^\infty(\T^3;\R)$ and
$\lambda\in\N$, define
\begin{equation}\label{eq:tensors}
 \begin{gathered}
 H=\frac{\theta\otimes\eta+\eta\otimes\theta}{|\eta|^2},
 \qquad M_a=a^2\theta\otimes\theta,\\
 W_\lambda(x)=a(x)F(\lambda\eta\cdot x)H.
 \end{gathered}
\end{equation}
Since $H\eta=\theta$, we have
\[
 \dv W_\lambda
 =\lambda a\theta F'(\lambda\eta\cdot x)
   +F(\lambda\eta\cdot x)H\nabla a.
\]
The leading term is orthogonal to $\eta$. Under horizontal heat
evolution of the phase alone, $F'$ becomes $F'_{\lambda^2t}$.
Averaging the tensor square over the phase and using
\eqref{eq:impulse} gives
\[
 \int_0^\infty\lambda^2\av{|F_{\lambda^2t}'|^2}
                    a^2\theta\otimes\theta\dd t=M_a,
\]
The quadratic term in \eqref{eq:mild} therefore contributes
$-\B M_a$ to leading order. We compensate for this contribution
by including $\B M_a$ in the initial velocity. Proposition~\ref{prop:step}
quantifies the cancellation for the exact solution.

\begin{prop}\label{prop:step}
Let $M_a,W_\lambda$ be given by \eqref{eq:tensors}, with
$\theta,\eta,F$ as in \eqref{eq:perp}--\eqref{eq:normalize}.
Let $U$ be a smooth solution of \eqref{eq:ns} on $[0,1]$.
For an integer $m\ge4$, fix $K>4(m+2)/c$, where $c=\nu|\eta|^2$,
and set $t_\lambda=K\lambda^{-2}\log\lambda$.
For all sufficiently large integers $\lambda$, \eqref{eq:ns} has a smooth solution
$u_\lambda$ on $[0,1]$ with initial value
\begin{equation}\label{eq:newdata}
 u_\lambda(0)=U(0)+\B M_a+\B W_\lambda.
\end{equation}
The solution satisfies
\begin{equation}\label{eq:away}
 \|u_\lambda-U\|_{C([t_\lambda,1];H^m)}
 \le C_{\rm fix}\lambda^{-1},
\end{equation}
and for $1\le q<\infty$,
\begin{equation}\label{eq:cost}
 \begin{aligned}
 &\|u_\lambda\|_{L^2(0,t_\lambda;L^q)}
       +\|\nabla u_\lambda\|_{L^1(0,t_\lambda;L^q)}\\
 &\qquad\le C_F\|a\|_q+C_{\rm fix}\frac{1+\log\lambda}{\lambda},
 \end{aligned}
\end{equation}
where $C_F$ depends only on $\nu,\theta,\eta,F$ and $C_{\rm fix}$
may also depend on $m,K,a,U$. The time integral of the squared
$L^2$ norm satisfies
\begin{equation}\label{eq:amount}
 \left|\int_0^{t_\lambda}\|u_\lambda(t)\|_2^2\dd t
          -|\theta|^2\|a\|_2^2\right|\le C_{\rm fix}\lambda^{-1},
\end{equation}
and for every fixed $\sigma\ge0$,
\begin{equation}\label{eq:snapshot}
 \lim_{\lambda\to\infty}\lambda^{-2}
        \|u_\lambda(\sigma/\lambda^2)\|_2^2
     =|\theta|^2\|a\|_2^2\av{|F_\sigma'|^2}.
\end{equation}
\end{prop}

\begin{proof}[Proof of Proposition~\ref{prop:step}]
We treat the phase $y$ as an independent periodic variable,
solve the equation on $\T^3_x\times\T_y$ and then restrict to
$y=\lambda\eta\cdot x$. Since $\eta_3=0$, vertical differentiation
commutes with the restriction.

For \eqref{eq:away} we estimate the $y$-average and the
oscillatory part separately. In the mean equation the time
integral of the nonlinear term cancels $\B M_a$ in
\eqref{eq:newdata} up to an $O(\lambda^{-1})$ error.
For the oscillatory part the decay must compensate for the
powers of $\lambda$ lost upon restriction. In the proof, $C$
has the same allowed dependence as $C_{\rm fix}$.

\smallskip\noindent\emph{The equation on the product torus.}
Let $\eps=\lambda^{-1}$, $\tau=\lambda^2t$ and set
\[
 D=\eps\nabla_x+\eta\partial_y,\qquad D_h=(D_1,D_2),\qquad
 \Delta_{D,h}=D_1^2+D_2^2.
\]
On the Fourier mode $(k,n)\in\Z^3\times\Z$, the symbol of
$\PP_D$ is $P(\eps k+n\eta)$. The restriction
$\tr f(x)=f(x,\lambda\eta\cdot x)$ satisfies
\begin{equation}\label{eq:restriction}
 \nabla_x\tr f=\lambda\tr(D f),\qquad
 \PP\tr f=\tr(\PP_D f).
\end{equation}
The first identity in \eqref{eq:restriction} is the chain rule.
For the second, expand the restriction in Fourier series to get
\[
 \widehat{\tr f}(\ell)
 =\sum_{n\in\Z}\widehat f(\ell-\lambda n\eta,n).
\]
For smooth $f$ the series converges absolutely. Each summand has
the same multiplier $P(\eps\ell)=P(\ell)$, including $\ell=0$.

On $\T^3_x\times\T_y$ consider the initial value problem
\begin{equation}\label{eq:lift}
 \begin{gathered}
 \partial_\tau V-\nu\Delta_{D,h}V+\PP_D[(V\cdot D)V]=0,\qquad D\cdot V=0,\\
 V(0)=\eps\big(U(0)+\B M_a\big)
        +\PP_D\big(a\theta F'+\eps F H\nabla_x a\big).
 \end{gathered}
\end{equation}
The initial value is $D$-solenoidal. Indeed, $U(0)+\B M_a$ is
solenoidal and independent of $y$, and $D\cdot\PP_D=0$.
Lemma~\ref{lem:local} gives a local solution since the coefficients
of $D$ are uniformly bounded in $\lambda$. We recover the velocity
on $\T^3$ by setting
\begin{equation}\label{eq:physical}
 u_\lambda(t)=\lambda\tr V(\lambda^2t).
\end{equation}
By \eqref{eq:restriction}, $\dv u_\lambda=0$ and each term in
the projected equation for $u_\lambda$ is $\lambda^3$ times the
restriction of the corresponding term in \eqref{eq:lift}.
The identity for $\dv W_\lambda$ following \eqref{eq:tensors}
gives $\lambda\tr V(0)=U(0)+\B M_a+\B W_\lambda$.
Thus \eqref{eq:physical} solves \eqref{eq:ns} with initial
value \eqref{eq:newdata}.

\smallskip\noindent\emph{Estimates up to time $K\log\lambda$.}
Let $S=K\log\lambda=\lambda^2 t_\lambda$. At $\eps=0$ the
diffusion operator in \eqref{eq:lift} reduces to $c\partial_y^2$.
The leading profile has zero transport term since $\eta\cdot\theta=0$.
To apply \eqref{eq:comparison} we project this profile onto
$D$-solenoidal fields. Write
\[
 A(\tau,x,y)=a(x)\theta F_\tau'(y),\qquad A_D=\PP_D A.
\]
For each integer $j\ge0$ we have
\begin{equation}\label{eq:A}
 \|A\|_{H^j}\le C_j e^{-c\tau},\qquad
 \|A_D-A\|_{H^j}\le C_j\eps e^{-c\tau}.
\end{equation}
The first bound follows from the factor $e^{-cn^2\tau}$ on
each nonzero mode of $F_\tau'$. If $\eps|k|\le |n\eta|/2$ and
$n\ne0$, orthogonality in \eqref{eq:perp} gives
\[
 |(I-P(\eps k+n\eta))\theta|
 \le 2\eps |k|\,|\theta|/|n\eta|.
\]
When $\eps|k|>|n\eta|/2$ the right-hand side dominates $|\theta|$.
Summing in $(k,n)$ and using one additional derivative of $a$
in $x$ proves the second bound in \eqref{eq:A}.

To estimate the residual of $A_D$ in \eqref{eq:lift}, use the
one-dimensional heat equation for $F_\tau$ to write
\[
 (\partial_\tau-\nu\Delta_{D,h})A
 =-\nu(2\eps\eta\cdot\nabla_x\partial_y+\eps^2\Delta_h)A.
\]
Moreover, $A\cdot\eta=0$, so
\begin{align*}
 (A_D\cdot D)A_D
 &=\eps(A\cdot\nabla_x)A+((A_D-A)\cdot D)A_D\\
 &\quad +(A\cdot D)(A_D-A).
\end{align*}
For $j>2$, $H^j(\T^4)$ is an algebra. The transport estimate
uses \eqref{eq:A} up to order $j+1$. Since $\PP_D$ commutes
with derivatives and is contractive on $H^j$, the linear residual
is bounded by $C\eps\|A\|_{H^{j+2}}$. Hence
\begin{align*}
 \|(A_D\cdot D)A_D\|_{H^j}&\le C_j\eps e^{-2c\tau},\\
 \|R_{A_D}\|_{H^j}&\le C_j\eps e^{-c\tau}.
\end{align*}
The initial error follows directly from \eqref{eq:lift},
\[
 V(0)-A_D(0)=\eps\big(U(0)+\B M_a\big)+\eps\PP_D(FH\nabla_x a).
\]

We estimate the oscillatory part in $H^r$ and use $H^J$ to
control the remainder in \eqref{eq:gap}. The choice
\begin{equation}\label{eq:orders}
 r=m+2,\qquad J=r+m+3=2m+5.
\end{equation}
gives $J-r=m+3$ extra derivatives before restriction to $\T^3$.
By \eqref{eq:comparison}, $e=\|V-A_D\|_{H^J(\T^4)}$ satisfies
\[
 e(0)\le C\eps,\qquad
 e'\le C(e^{-c\tau}e+e^2+\eps e^{-c\tau}).
\]
As long as $e\le L\eps$ and $\tau\le S$, Gronwall's inequality yields
\[
 e(\tau)\le C_0\eps\exp(C L\eps S),
\]
where $C_0$ is independent of $L,\lambda$ and dominates
$e(0)/\eps$. Fix $L>2C_0$ and take $\lambda$ sufficiently large
that $CL\eps S<\log 2$. Then $e<L\eps$. By continuity and the
continuation criterion in Lemma~\ref{lem:local}, $V$ exists on
$[0,S]$. In view of \eqref{eq:A}, for $0\le\tau\le S$ we have
\begin{equation}\label{eq:uniform}
 \|V(\tau)-A(\tau)\|_{H^J}\le C\eps,\qquad
 \|V(\tau)\|_{H^J}\le C(e^{-c\tau}+\eps).
\end{equation}

\smallskip\noindent\emph{Cancellation of the initial stress.}
Write $\bar V=\av V$ and $Z=V-\bar V$. Since $D\cdot V=0$,
averaging the transport term gives
\[
 \av{(V\cdot D)V}
  =\sum_{j=1}^3\av{D_j(V_j V)}
  =\eps\,\dv_x\av{V\otimes V}.
\]
On the mode $n=0$, $\PP_D$ has symbol $P(k)$. Thus
\eqref{eq:lift} and $\av F=0$ give
\[
 \partial_\tau\bar V-\nu\eps^2\Delta_h\bar V
  =-\eps\B\av{V\otimes V},\qquad
 \bar V(0)=\eps\big(U(0)+\B M_a\big).
\]
Duhamel's formula yields, for $0\le s\le S$,
\begin{equation}\label{eq:mean}
 \begin{aligned}
 \eps^{-1}\bar V(s)
 &=E_{\eps^2s}\big(U(0)+\B M_a\big)\\
 &\quad-\int_0^s E_{\eps^2(s-\tau)}
                  \B\av{V\otimes V}(\tau)\dd\tau.
 \end{aligned}
\end{equation}
The leading profile satisfies
$\av{A\otimes A}=\av{|F_\tau'|^2}M_a$.
By \eqref{eq:impulse}, the integral of this stress over all
$\tau>0$ is $M_a$. We prove that at time $s$ the uncancelled
part of $\B M_a$ is given, up to a small error, by the tail
of the heat dissipation. More precisely,
\begin{equation}\label{eq:meanpath}
 \left\|\eps^{-1}\bar V(s)-U(0)
 -\B M_a\int_s^\infty\av{|F_\tau'|^2}\dd\tau\right\|_{H^m}
 \le C(\eps+\eps^2s).
\end{equation}
By \eqref{eq:A}, \eqref{eq:uniform} and the Sobolev product estimate,
\begin{align*}
 &\|\av{V\otimes V}-\av{|F_\tau'|^2}M_a\|_{H^{m+1}_x}\\
 &\quad\le C\|V-A\|_{H^{m+1}}
       \big(\|V\|_{H^{m+1}}+\|A\|_{H^{m+1}}\big)\\
 &\quad\le C(\eps e^{-c\tau}+\eps^2).
\end{align*}
In \eqref{eq:mean} we use the contraction property of $E_t$
on this error and the estimate
$\|(E_t-I)f\|_{H^m}\le \nu t\|\Delta_h f\|_{H^m}$ on the
initial value and the leading stress. It follows that
\begin{align*}
 &\left\|\eps^{-1}\bar V(s)-U(0)-\B M_a
            \left(1-\int_0^s\av{|F_\tau'|^2}\dd\tau\right)\right\|_{H^m}\\
 &\quad\le C\int_0^s(\eps e^{-c\tau}+\eps^2)\dd\tau
       +\nu\eps^2 s\|\Delta_h(U(0)+\B M_a)\|_{H^m}\\
 &\qquad +\nu\eps^2\|\Delta_h\B M_a\|_{H^m}
                   \int_0^s(s-\tau)\av{|F_\tau'|^2}\dd\tau\\
 &\quad\le C(\eps+\eps^2s).
\end{align*}
By \eqref{eq:impulse} the parenthesis on the left equals
$\int_s^\infty\av{|F_\tau'|^2}\dd\tau$, which proves
\eqref{eq:meanpath}. Taking $s=S$ and using
$\av{|F_\tau'|^2}\le Ce^{-2c\tau}$, we obtain
\begin{equation}\label{eq:meanexit}
 \|\eps^{-1}\bar V(S)-U(0)\|_{H^m}
 \le C(\eps+\eps^2 S+e^{-2cS}).
\end{equation}

\smallskip\noindent\emph{Decay of the oscillatory part.}
Let $Q_y f=f-\av f$. Since $(\bar V\cdot D)\bar V$ is independent of $y$, applying
$Q_y$ to \eqref{eq:lift} gives
\begin{equation}\label{eq:osc}
 \partial_\tau Z-\nu\Delta_{D,h} Z
 +Q_y\PP_D\big[(V\cdot D)Z+(Z\cdot D)\bar V\big]=0.
\end{equation}
Both $Q_y$ and $\PP_D$ fix every derivative of $Z$, since
$\av Z=0$ and $D\cdot Z=0$. In the $H^r$ inner product of
\eqref{eq:osc} with $Z$, the contribution of $(V\cdot D)Z$
is bounded by $C\|V\|_{H^r}\|Z\|_{H^r}^2$ by the commutator
estimate in Lemma~\ref{lem:local} and $D\cdot V=0$.
For the second term,
\[
 \|(Z\cdot D)\bar V\|_{H^r}
 \le C\eps\|Z\|_{H^r}\|\bar V\|_{H^{r+1}},
\]
since $\partial_y\bar V=0$. Hence \eqref{eq:uniform} yields
\begin{equation}\label{eq:zenergy}
 \tfrac12\frac{\dd}{\dd\tau}\|Z\|_{H^r}^2+
 \nu\|D_h Z\|_{H^r}^2
 \le C(e^{-c\tau}+\eps)\|Z\|_{H^r}^2.
\end{equation}

The condition $\av Z=0$ alone gives no Poincar\'e inequality
for $D_h$. Its symbol vanishes at $n=1$, $k_h=-\lambda\eta_h$
for every $k_3$. Such a resonance requires a large horizontal
frequency in $x$. We split the Fourier sum accordingly. For
$n\ne0$ and $\eps|k_h|\le|\eta|/2$,
\[
 |\eps k_h+n\eta_h|\ge|\eta|/2.
\]
On the remaining modes, $1+|k|^2+n^2\ge|\eta|^2/(4\eps^2)$, so
\[
 \sum_{\eps|k_h|>|\eta|/2}
 (1+|k|^2+n^2)^r|\widehat Z(k,n)|^2
 \le C\eps^{2(J-r)}\|Z\|_{H^J}^2.
\]
Retaining the terms with $\eps|k_h|\le|\eta|/2$ in
$\|D_hZ\|_{H^r}^2$ and subtracting the high-frequency remainder
gives
\begin{equation}\label{eq:gap}
 \|D_h Z\|_{H^r}^2
 \ge \tfrac14|\eta|^2\|Z\|_{H^r}^2
     -C\eps^{2(J-r)}\|Z\|_{H^J}^2.
\end{equation}
Combining \eqref{eq:zenergy}, \eqref{eq:gap} and
\eqref{eq:uniform} gives, with $c_1=c/4$,
\begin{equation}\label{eq:zdecay}
 \|Z(\tau)\|_{H^r}\le C(e^{-c_1\tau}+\eps^{J-r}),
 \qquad 0\le\tau\le S.
\end{equation}
Indeed, \eqref{eq:uniform} gives $\|Z\|_{H^J}\le C$.
Moreover, $\int_0^S(e^{-c\tau}+\eps)\dd\tau\le C$ since
$\eps S\le1$ for large $\lambda$. Applying Gronwall's inequality
to \eqref{eq:zenergy} with the lower bound \eqref{eq:gap} yields
\begin{align*}
 \|Z(\tau)\|_{H^r}^2
 &\le Ce^{-2c_1\tau}
 +C\eps^{2(J-r)}\int_0^\tau e^{-2c_1(\tau-s)}\dd s\\
 &\le C'(e^{-2c_1\tau}+\eps^{2(J-r)}).
\end{align*}

\smallskip\noindent\emph{Restriction to the physical torus.}
Each horizontal derivative of the phase contributes a factor
of $\lambda$. For every smooth $f$,
\begin{equation}\label{eq:diagonal}
 \|\tr f\|_{H^m_x}\le C_{m,\eta}\lambda^m\|f\|_{H^{m+1}_{x,y}}.
\end{equation}
Indeed, $H^1(\T_y)\hookrightarrow L^\infty(\T_y)$ implies
$\|\tr g\|_{L^2_x}\le C\|g\|_{L^2_xH^1_y}$. Applying this to each term in
\[
 \partial_x^\alpha\tr f
 =\sum_{\beta\le\alpha}\binom{\alpha}{\beta}
 (\lambda\eta)^\beta\tr(\partial_x^{\alpha-\beta}\partial_y^{|\beta|} f)
\]
proves \eqref{eq:diagonal}. The choice \eqref{eq:orders}
gives $r\ge m+1$ and $J-r=m+3$. Since $c_1 K>m+2$, restriction
of the oscillatory part at $S=K\log\lambda$ gives, by
\eqref{eq:zdecay} and \eqref{eq:diagonal},
\begin{equation}\label{eq:restrictcost}
 \|\lambda\tr Z(S)\|_{H^m_x}
 \le C\lambda^{m+1}(\lambda^{-c_1 K}+\lambda^{-(J-r)})
 \le C\lambda^{-1}.
\end{equation}
The mean is unchanged by restriction. Substituting
$t=t_\lambda$ in \eqref{eq:physical} and combining
\eqref{eq:meanexit} with \eqref{eq:restrictcost}, we find
\begin{align*}
 \|u_\lambda(t_\lambda)-U(t_\lambda)\|_{H^m}
 &\le C(\eps+\eps^2 S+e^{-2cS})\\
 &\quad +t_\lambda\sup_{0\le t\le1}\|\partial_t U(t)\|_{H^m}
 \le C'\lambda^{-1}.
\end{align*}
For large $\lambda$ the error is below $\delta_{U,m}$ in
\eqref{eq:stable}. Hence $u_\lambda$ extends smoothly to
$[t_\lambda,1]$ and satisfies \eqref{eq:away}. For each fixed
$\lambda$, Lemma~\ref{lem:local} also extends the solution of
\eqref{eq:lift} past $S$. Uniqueness on $\T^3$ identifies the
continuation with \eqref{eq:physical} near $t_\lambda$.

\smallskip\noindent\emph{Estimates on $(0,t_\lambda)$.}
Changing variables in \eqref{eq:physical} and using \eqref{eq:restriction}, we obtain
\begin{align*}
 \|u_\lambda\|_{L^2(0,t_\lambda;L^q)}
     &=\|\tr V\|_{L^2(0,S;L^q)},\\
 \|\nabla_hu_\lambda\|_{L^1(0,t_\lambda;L^q)}
     &=\|\tr(D_h V)\|_{L^1(0,S;L^q)}.
\end{align*}
Using \eqref{eq:uniform} and $H^J(\T^4)\hookrightarrow C^1(\T^4)$, we have
\begin{align*}
 \|\tr V\|_{L^2(0,S;L^q)}
 &\le |\theta|\|a\|_q\|F_\tau'\|_{L^2_\tau L^\infty_y}
       +C\eps\sqrt S,\\
 \|\tr(D_h V)\|_{L^1(0,S;L^q)}
 &\le |\theta||\eta|\|a\|_q\|F_\tau''\|_{L^1_\tau L^\infty_y}\\
 &\quad+\eps|\theta|\|\nabla_h a\|_q\|F_\tau'\|_{L^1_\tau L^\infty_y}
       +C\eps S.
\end{align*}
The time norms of the profile are taken over $(0,\infty)$ and are finite by exponential decay.

For the vertical derivative we gain a factor $\eps$ after integration in time.
Indeed, $\eta_3=0$ gives $\partial_3\tr V=\tr(\partial_{x_3}V)$, whence
\[
 \|\partial_3u_\lambda\|_{L^1(0,t_\lambda;L^q)}
 =\eps\|\tr(\partial_{x_3}V)\|_{L^1(0,S;L^q)}
 \le C\eps(1+\eps S).
\]
As $\|\nabla_h a\|_q\le\|\nabla_h a\|_\infty$ and $S=K\log\lambda$, we obtain
\eqref{eq:cost} with
\[
 C_F=|\theta|\left(\|F_\tau'\|_{L^2_\tau L^\infty_y}
       +|\eta|\|F_\tau''\|_{L^1_\tau L^\infty_y}\right).
\]

In the proof of Theorem~\ref{thm:main}\,\textup{(B)}, the
profile from Lemma~\ref{lem:profiles} varies from step to step.
We make its contribution to the leading term explicit. For
$0<t<t_\lambda$, $\tau=\lambda^2t$, $1\le q\le\infty$ and
$0\le j\le m$,
\begin{equation}\label{eq:point}
 \|u_\lambda(t)\|_q
 \le |\theta|\|a\|_q\lambda\|F_\tau'\|_\infty+C_{\rm fix},
\end{equation}
\begin{equation}\label{eq:pointD}
 \begin{aligned}
 D_{u_\lambda}(t)
 &\le C_{\theta,\eta}\|a\|_\infty
      \big(\sqrt\tau\|F_\tau'\|_\infty+\tau\|F_\tau''\|_\infty\big)\\
 &\quad +C_{\rm fix}\eps(\sqrt\tau+\tau),
 \end{aligned}
\end{equation}
\begin{equation}\label{eq:pointvert}
 \|\partial_3^j u_\lambda(t)\|_\infty
 \le C_{\rm fix}\lambda(e^{-c\tau}+\eps).
\end{equation}
In \eqref{eq:pointD} we may also replace $u_\lambda$ and $a$ by
$\partial_3^j u_\lambda$ and $\partial_3^j a$, respectively. Indeed, by
\eqref{eq:restriction}, \eqref{eq:uniform} and
$H^J(\T^4)\hookrightarrow C^{m+1}(\T^4)$,
\begin{align*}
 \|\partial_3^j u_\lambda-\lambda\tr(\partial_3^j A)\|_\infty
 &\le C\lambda\eps,\\
 \|\nabla\partial_3^j u_\lambda-\lambda^2\tr(D\partial_3^j A)\|_\infty
 &\le C\lambda^2\eps.
\end{align*}
Taking $j=0$ in the first estimate gives \eqref{eq:point} since
$A=a\theta F_\tau'$. For general $j$, the identity
$\partial_3^j A=(\partial_3^j a)\theta F_\tau'$ and the decay
of $F_\tau'$ yield \eqref{eq:pointvert}. For \eqref{eq:pointD},
multiply the first estimate by $\sqrt t$ and the second by $t$.
The derivative falling on $\partial_3^j a$ in $D\partial_3^j A$
contributes at most $C\eps\tau$.

\smallskip\noindent\emph{Averaging and kinetic energy.}
For $b\in L^1(\T^3)$ and $g\in L^\infty(\T)$ we have
\begin{equation}\label{eq:average}
 \lim_{\lambda\to\infty}\int b(x)g(\lambda\eta\cdot x)\dd x
    =\av g\int b(x)\dd x.
\end{equation}
Indeed, let $G$ be the mean-zero periodic primitive of $g-\av g$. Then
$\|G\|_\infty\le C\|g\|_\infty$. For smooth $b$, integration by parts gives
\begin{align*}
 &\left|\int b(x)\big(g(\lambda\eta\cdot x)-\av g\big)\dd x\right|\\
 &\qquad=\frac{1}{\lambda|\eta|^2}
 \left|\int(\eta\cdot\nabla b)G(\lambda\eta\cdot x)\dd x\right|
 \le\frac{C\|\nabla b\|_1\|g\|_\infty}{\lambda|\eta|}.
\end{align*}
The integration by parts is justified by mollifying $G$.
Indeed, the map $x\mapsto\lambda\eta\cdot x$ preserves normalized
measure, as is seen by integrating in any coordinate with
$\eta_i\ne0$. Passing to the limit in the mollification and
using density of smooth functions in $L^1$ proves \eqref{eq:average}.

With $b=a^2$ and $g=|F_\tau'|^2$, the estimate in the proof of
\eqref{eq:average} and $\|F_\tau'\|_\infty\le Ce^{-c\tau}$ give
\[
 \left|\|\tr A(\tau)\|_2^2-|\theta|^2\|a\|_2^2\av{|F_\tau'|^2}\right|
 \le C\eps e^{-2c\tau}.
\]
By \eqref{eq:A} and \eqref{eq:uniform}, $\|\tr A\|_\infty\le Ce^{-c\tau}$ and
$\|\tr(V-A)\|_\infty\le C\eps$. Hence, for $0\le\tau\le S$,
\begin{equation}\label{eq:physicalenergy}
 \left|\|\tr V(\tau)\|_2^2-|\theta|^2\|a\|_2^2\av{|F_\tau'|^2}\right|
 \le C(\eps e^{-c\tau}+\eps^2).
\end{equation}
Taking $\tau=\sigma$ in \eqref{eq:physicalenergy} and using
\eqref{eq:physical} gives \eqref{eq:snapshot} as
$\lambda\to\infty$. Integration of \eqref{eq:physicalenergy}
over $[0,S]$ and the normalization \eqref{eq:impulse} give
\begin{align*}
 &\left|\int_0^{t_\lambda}\|u_\lambda(t)\|_2^2\dd t
      -|\theta|^2\|a\|_2^2\right|\\
 &\quad\le C\int_0^S(\eps e^{-c\tau}+\eps^2)\dd\tau
          +|\theta|^2\|a\|_2^2\int_S^\infty \av{|F_\tau'|^2}\dd\tau\\
 &\quad\le C'(\eps+\eps^2S+e^{-2cS})\le C''\lambda^{-1},
\end{align*}
where $\tau=\lambda^2 t$ and $S=K\log\lambda$. This proves
\eqref{eq:amount}.
\end{proof}

\begin{remark}
By the energy identity for smooth solutions, \eqref{eq:away} and
\eqref{eq:snapshot} at $\sigma=0$, we have
\[
 \lim_{\lambda\to\infty}
 \frac{2\nu}{\lambda^2}\int_0^{t_\lambda}\|\nabla_hu_\lambda\|_2^2\dd t
     =|\theta|^2\|a\|_2^2\av{|F'|^2}.
\]
Thus when $a\not\equiv0$, the time integral of $\|\nabla_h u_\lambda\|_2^2$ grows
like $\lambda^2$, whereas that of $\|u_\lambda\|_2^2$ converges by
\eqref{eq:amount}.
\end{remark}

\section{Decomposition of the initial stress}\label{sec:gauge}

The construction has two constraints. At $t=0$ the solution
must attain the prescribed distribution $u_0$. At $t=1$ it must
be close in $H^4$ to the solution issued from a small smooth
datum $g$. The second condition allows us to apply the small-data
estimate of Lemma~\ref{lem:small} from time one onwards.

\begin{prop}[Main construction]\label{prop:construction}
Let $M,\gamma>0$ and let $g$ be a smooth divergence-free vector field of mean zero
with $\|g\|_{H^4}<\kappa_\nu/4$. For $0\le\mu\le M$, let $U^{0,\mu}$ be the
solution of \eqref{eq:family} with initial datum $g$ given by
Lemma~\ref{lem:small}. Let $u_0$ be a solenoidal distribution of mean zero.
In the following two assertions the regularity statements
\eqref{eq:very} and \eqref{eq:bounds} are restricted to $[0,1]$.
\begin{enumerate}
\item[\rm(i)] For $u_0\in X_p$, $1\le p<\infty$, one can choose weak solutions $u^\mu$ of \eqref{eq:family} on $[0,1]$ satisfying \eqref{eq:bounds} and \eqref{eq:vertical}, with either \eqref{eq:strongA} or \eqref{eq:strongB}.
\item[\rm(ii)] For $u_0\in H^{-s}$, $s\ge1$, one can choose very weak solutions $u^\mu$ of \eqref{eq:family} on $[0,1]$ satisfying \eqref{eq:very}, \eqref{eq:vertical} and \eqref{eq:strongB}.
\end{enumerate}
In \textup{(i)} the choice of family may depend on $p$ and on
the alternative in Theorem~\ref{thm:main}. In \textup{(ii)} it
may depend on $s$. Each $u^\mu$ has mean zero and initial value
$u_0$. There is a sequence $s_k\downarrow0$, independent of $\mu$,
such that
\begin{equation}\label{eq:terminal}
 \begin{aligned}
 \sup_{0\le\mu\le M}\|u^\mu(1)-U^{0,\mu}(1)\|_{H^4}&<\gamma,\\
 \lim_{k\to\infty}\inf_{0\le\mu\le M}\|u^\mu(s_k)\|_2&=\infty .
 \end{aligned}
\end{equation}
The continuity assertions in Theorem~\ref{thm:family}\textup{(i)--(iii)} and
estimate \eqref{eq:rate} hold with $T=1$. For the weak solutions in case
\textup{(B)} and the very weak solutions,
Theorem~\ref{thm:family}\textup{(iv)} holds as well. Moreover, for each integer $j\ge0$,
\begin{equation}\label{eq:endLip}
 \sup_{\substack{0\le\mu,\rho\le M\\\mu\ne\rho}}
 \frac{\|u^\mu(1)-u^\rho(1)\|_{H^j}}{|\mu-\rho|}<\infty .
\end{equation}
\end{prop}

The threshold $\kappa_\nu$ in Lemma~\ref{lem:small} is uniform
in $\mu\ge0$, since vertical viscosity contributes the nonnegative
term $\mu\|\partial_3 u\|_{H^4}^2$ to the dissipation.
We prepare the initial data here. Section~\ref{sec:iteration}
constructs the solution at $\mu=0$, and
Section~\ref{sec:uniform} completes the proof of
Proposition~\ref{prop:construction} for $0\le\mu\le M$.

\subsection{Approximation of the initial stress}
To pass from the background datum $g$ to $u_0$, we first choose a symmetric tensor
distribution $S$ such that
\begin{equation}\label{eq:target}
 g+\B S=u_0.
\end{equation}
If $u_0\in X_p$, we can take $S\in L^p$. For $p>1$ set $S=\mathcal R(u_0-g)$, with
$\mathcal R$ as in \eqref{eq:inverse}. For $p=1$ subtract $\mathcal R g$ from any
$L^1$ tensor representing $u_0$ in \eqref{eq:space}. Choose smooth symmetric
tensors $S_n$ such that
\begin{equation}\label{eq:approx}
 \|S_n-S\|_p\le e^{-4^n},\qquad n\ge1.
\end{equation}
Then $\|S_n-S_{n-1}\|_p\le 2e^{-4^{n-1}}$ for $n\ge2$, as required in
Lemma~\ref{lem:gauge}\,\textup{(b)}.

For Proposition~\ref{prop:construction}\textup{(ii)} with $s=1$, we use
\eqref{eq:approx} with $p=2$ and choose \textup{(B)}, since $X_2$ is the
solenoidal subspace of $H^{-1}$. For $s>1$ the tensor
$S=\mathcal R(u_0-g)\in H^{1-s}$ need not belong to $L^2$.
Lemma~\ref{lem:gauge}\,\textup{(a)} with $p=2$ only requires the successive
increments to tend to zero in $L^2$. We therefore seek smooth symmetric tensors
$S_n$ satisfying
\begin{equation}\label{eq:slow}
 S_n\to S\quad\text{in }H^{1-s},\qquad \|S_n-S_{n-1}\|_2\to0.
\end{equation}
Take smooth symmetric tensors $B_\ell\to S$ in $H^{1-s}$ with $B_0=0$. Divide each
segment $[B_{\ell-1},B_\ell]$ into finitely many equal steps of $L^2$ length at
most $2^{-\ell}$, taking at least one step for each $\ell$. By convexity, the
$H^{1-s}$ distance from any subdivision point to $S$ is at most the larger of the
two endpoint distances. Enumerating the subdivision points in order gives
\eqref{eq:slow}. In both constructions we set $S_0=0$.

\subsection{Successive decompositions}

A single application of Proposition~\ref{prop:step} changes the
initial velocity by both a prescribed term and an oscillatory
term, as in \eqref{eq:newdata}. To account for the oscillatory
term we correct the stress in groups of six perturbations,
one for each direction in \eqref{eq:decomp}.

Fix $1\le p<\infty$ and let $(S_n)_{n\ge0}$ be any sequence of
smooth symmetric tensors with $S_0=0$. For each pair
$(\theta_j,\eta_j)$ let $H_j$ be the matrix in \eqref{eq:tensors}.
Use Lemma~\ref{lem:profiles} with $c=\nu|\eta_j|^2$ and a common
support bound $\rho$. Starting from $W_0=0$, set
\begin{equation}\label{eq:rec}
 \begin{gathered}
 R_n=S_n-S_{n-1}-W_{n-1},\qquad W_n=\sum_{j=1}^6 W_{n,j},\\
 W_{n,j}(x)=a_{n,j}(x) F_{n,j}(\lambda_{n,j}\eta_j\cdot x)H_j.
 \end{gathered}
\end{equation}
For a given $n\ge1$, \eqref{eq:geom} with $R=R_n$ and
$\delta=\delta_n>0$ determines all six amplitudes $a_{n,j}$.
For $j=1,\ldots,6$ in order we choose the profile $F_{n,j}$
and then the integer frequency $\lambda_{n,j}$. The profile may
depend on the amplitudes and on the solutions obtained at earlier
steps. In particular, $R_n$ is fixed before any frequency in the
$n$th group is chosen.

Since $\sum_{j=1}^6\B(a_{n,j}^2T_j)=\B R_n$ by \eqref{eq:decomp},
the initial value after the six perturbations is
\begin{equation}\label{eq:telescope}
 \begin{aligned}
 &g+\B(S_{n-1}+W_{n-1})
 +\sum_{j=1}^6\B(a_{n,j}^2T_j+W_{n,j})\\
 &\hspace{6em}=g+\B(S_n+W_n).
 \end{aligned}
\end{equation}
Thus only the most recent oscillatory stress remains at the
end of each group. The next lemma gives convergence under
\eqref{eq:slow} and absolute summability under \eqref{eq:approx}.

\begin{lemma}\label{lem:gauge}
Let $1\le p<\infty$. There exist $0<\rho<1$, families of profiles as in
Lemma~\ref{lem:profiles}, and a sequence $\delta_n>0$ tending to zero such that
the following assertions hold for \eqref{eq:rec}, provided each frequency is
sufficiently large in terms of the preceding choices.
\begin{enumerate}
\item[\rm(a)] If $\|S_n-S_{n-1}\|_p\to0$, then
\[
 \|R_n\|_p+\sum_j(\|a_{n,j}\|_{2p}+\|W_{n,j}\|_p)\to0.
\]
\item[\rm(b)] If $\|S_n-S_{n-1}\|_p\le 2\exp(-4^{n-1})$ for $n\ge2$, then
\begin{equation}\label{eq:summable}
 \begin{gathered}
 \sum_{n\ge1}\|R_n\|_p<\infty,\\
 \sum_{n\ge1}\sum_{j=1}^6
 \big(\|a_{n,j}\|_{2p}+\|a_{n,j}\|_{2p}^2+\|W_{n,j}\|_p\big)<\infty.
 \end{gathered}
\end{equation}
\end{enumerate}
The lower bound on each frequency may be increased after the
profile at that step has been fixed.
\end{lemma}

\begin{proof}
The square root in the bound
$|a_{n,j}|\le C\sqrt{|R_n|+\delta_n}$ from \eqref{eq:decomp}
prevents a contraction estimate based directly on the $p$th
power near zero. Following \cite[Lemma~3.4 and (4.9)]{CH}, we
use a logarithmic weight there and retain the $p$th power for
large arguments. Set
\[
 \Phi(t)=
 \begin{cases}
 0,& t=0,\\
 (1+\log(1/t))^{-1},&0<t\le1,\\
 t^p,&t>1.
 \end{cases}
\]
For $s,t\ge0$ we have
\begin{equation}\label{eq:phi}
 \begin{gathered}
 t^p\le\Phi(t),\qquad
 \Phi(\sqrt t)\le 2\Phi(t),\\
 \Phi(s+t)\le C_p(\Phi(s)+\Phi(t)).
 \end{gathered}
\end{equation}
For $0<t\le1$ the first two bounds follow from $e^{px}\ge1+x$ and
$(1+x)/(1+x/2)\le2$ with $x=\log(1/t)$. For $t>1$ they are immediate. As
$s+t\le2\max(s,t)$, the last bound holds with
$C_p=\sup_{t>0}\Phi(2t)/\Phi(t)<\infty$, since the ratio tends to $1$ at zero and
$2^p$ at infinity.

Choose $0<\rho<1$ so that $24C_p\rho\le1/2$. Fix the six families from
Lemma~\ref{lem:profiles} and set $\delta_n=\exp(-4^n)$. Denote by $\Omega_n$ the
union of the supports of $F_{n,j}(\lambda_{n,j}\eta_j\cdot x)$ over $j$. By
\eqref{eq:rec} and the uniform bound on the profiles,
\[
 |W_n|\le C_\rho{\bf1}_{\Omega_n}\sqrt{|R_n|+\delta_n}.
\]
The constant $C_\rho$ is uniform over the six families of
profiles and over the frequencies. Choose
$L\ge\max(1,C_\rho^2)$ and set
\[
 J_n=\int_{\T^3}\Phi\left(\frac{|R_n|}{L}\right)\dd x .
\]
By \eqref{eq:rec} and $C_\rho/\sqrt L\le1$,
\[
 \frac{|R_{n+1}|}{L}
 \le\frac{|S_{n+1}-S_n|}{L}+\sqrt{\frac{\delta_n}{L}}
        +{\bf1}_{\Omega_n}\sqrt{\frac{|R_n|}{L}} .
\]
The support restriction in the last term will give the contraction.

For each fixed $F_{n,j}$ the averaging identity \eqref{eq:average}
applies with the weight $\Phi(|R_n|/L)$. It gives
\[
 \lim_{\lambda\to\infty}\int_{\T^3}
 \Phi\left(\frac{|R_n|}{L}\right)
 {\bf1}_{\supp F_{n,j}}(\lambda\eta_j\cdot x)\dd x
 =|\supp F_{n,j}|J_n\le\rho J_n .
\]
If $J_n>0$, choose $\lambda_{n,j}$ large enough to make this
integral at most $2\rho J_n$. For $J_n=0$ it vanishes.
Summing over the six directions yields
\[
 \int_{\Omega_n}\Phi\left(\frac{|R_n|}{L}\right)\dd x
 \le12\rho J_n ,
\]
regardless of overlaps between the supports. Separating the term supported on $\Omega_n$ by
\eqref{eq:phi} and using $\Phi(\sqrt t)\le2\Phi(t)$, we obtain
\[
 J_{n+1}\le
 C_p\int_{\T^3}\Phi\left(\frac{|S_{n+1}-S_n|}{L}
                 +\sqrt{\frac{\delta_n}{L}}\right)\dd x
       +24C_p\rho J_n .
\]
A second application of \eqref{eq:phi}, together with
$L\ge1$ and $\Phi(\sqrt{\delta_n})\le2\cdot4^{-n}$, gives
\begin{equation}\label{eq:contraction}
 J_{n+1}\le\tfrac12 J_n+
 C\left(4^{-n}+\int_{\T^3}\Phi(|S_{n+1}-S_n|)\dd x\right).
\end{equation}

For a nonnegative function $d$ and $0<\alpha<1$, integration over the sets
$d\le\alpha$, $\alpha<d\le1$ and $d>1$ gives
\begin{equation}\label{eq:splitweight}
 \int_{\T^3}\Phi(d)\dd x
      \le\Phi(\alpha)+(1+\alpha^{-p})\|d\|_p^p .
\end{equation}
In case \textup{(a)}, apply \eqref{eq:splitweight} to
$|S_{n+1}-S_n|$ and let $n\to\infty$, then $\alpha\downarrow0$.
The integral in \eqref{eq:contraction} tends to zero. Iteration
gives
\begin{equation}\label{eq:geosum}
 J_n\le 2^{1-n}J_1+C\sum_{i=1}^{n-1}2^{i+1-n}
       \left(4^{-i}+\int_{\T^3}\Phi(|S_{i+1}-S_i|)\dd x\right).
\end{equation}
For each fixed $\ell$, the sum over $i<\ell$ tends to zero.
The remaining terms contribute at most $2C$ times the supremum
of the parenthesized quantity over $i\ge\ell$. This supremum
tends to zero as $\ell\to\infty$. Hence $J_n\to0$.

In case \textup{(b)}, take $\alpha=\exp(-4^n/2)$ in
\eqref{eq:splitweight}. Since $\|S_{n+1}-S_n\|_p\le2e^{-4^n}$,
\[
 \int_{\T^3}\Phi(|S_{n+1}-S_n|)\dd x
 \le \frac{1}{1+4^n/2}+2^{p+1}e^{-p4^n/2}
 \le C4^{-n}.
\]
Substituting in \eqref{eq:geosum} gives
$J_n\le 2^{1-n}J_1+C2^{-n}\sum_{i=1}^{n-1}2^{-i}\le C'2^{-n}$.

Finally, by \eqref{eq:phi}, \eqref{eq:decomp} and \eqref{eq:rec},
\begin{align*}
 \|R_n\|_p&\le L J_n^{1/p},\\
 \|a_{n,j}\|_{2p}^2&\le C(\|R_n\|_p+\delta_n),\\
 \|W_{n,j}\|_p&\le |H_j|\|F_{n,j}\|_\infty\|a_{n,j}\|_{2p}.
\end{align*}
Since $J_n\to0$ in \textup{(a)}, the three bounds give the desired convergence. In
\textup{(b)} the geometric decay of $J_n$ gives
\begin{gather*}
 \|R_n\|_p\le C2^{-n/p},\\
 \max_{1\le j\le 6}\big(\|a_{n,j}\|_{2p}+\|W_{n,j}\|_p\big)
       \le C2^{-n/(2p)}.
\end{gather*}
The constants may depend on $p$, $S_1$ and the uniform bound on the profiles, and
are independent of the admissible frequencies. Summing in $n$ proves
\eqref{eq:summable} for every $1\le p<\infty$.
\end{proof}

\section{Iteration of the oscillatory perturbations}\label{sec:iteration}

We prove Proposition~\ref{prop:construction} first for $\mu=0$. Let $U^0$ be the
solution of \eqref{eq:ns} with the smooth mean-zero datum $g$ in that proposition.
Starting from $U^0$, we construct smooth solutions $U^k$ on $[0,1]$ with
$U^k(0)\to u_0$. The perturbations must meet two requirements. Near $t=0$ their
size in space-time is controlled by the amplitudes in \eqref{eq:rec}. After a
short time each perturbation is small in a high Sobolev norm, so that the limiting
solution at $t=1$ stays within $\gamma$ of $U^0(1)$ in $H^4$.

\subsection{Choice of the frequencies}\label{subsec:frequencies}
Choose $\gamma_k>0$ with $\sum_{k\ge1}\gamma_k<\gamma$. Fix the support bound
$\rho$, the six families of profiles and the sequence $\delta_n$ from
Lemma~\ref{lem:gauge}. Suppose we have constructed the solutions through step
$6(n-1)$. The stress $W_{n-1}$ in \eqref{eq:rec} is then known, with $W_0=0$.
Applying \eqref{eq:geom} to $R_n=S_n-S_{n-1}-W_{n-1}$ fixes all six amplitudes
$a_{n,j}$ before any new frequency is chosen.

For $j=1,\ldots,6$ in succession, take
\[
 k=6(n-1)+j,\qquad m_k=k+4,\qquad
 K_k>\frac{4(m_k+2)}{\nu|\eta_j|^2}.
\]
Choose $F_{n,j}$ from the family associated with $\eta_j$ in
Lemma~\ref{lem:profiles}, as specified below for cases \textup{(A)} and
\textup{(B)} of Theorem~\ref{thm:main}. Apply Proposition~\ref{prop:step} to
$U^{k-1}$ with directions $\theta_j,\eta_j$, amplitude $a_{n,j}$ and profile
$F_{n,j}$. For every sufficiently large integer $\lambda_k=\lambda_{n,j}$ the
resulting smooth solution $U^k$ on $[0,1]$ satisfies
\begin{equation}\label{eq:initialk}
 U^k(0)=U^{k-1}(0)+\B\big(a_{n,j}^2T_j+W_{n,j}\big).
\end{equation}
Each $U^k$ has mean zero since the increments in \eqref{eq:initialk} have mean
zero and \eqref{eq:ns} preserves the mean.

Set $s_0=t_0=1$ and, for $k\ge1$, let
\[
 s_k=\lambda_k^{-2},\quad t_k=K_k s_k\log\lambda_k,\quad
 v_k=U^k-U^{k-1}.
\]
At $s_k$ we prescribe a lower bound on the energy. By $t_k$ the perturbation must
have decayed enough for the series of increments to converge away from zero. More
precisely, with $r_k=2-1/(k+1)$, we require
\begin{gather}
 0<s_k<t_k<\min\{t_{k-1}/2,s_{k-1}\},\qquad
 \|U^k(s_k)\|_2>k,\label{eq:peak}\\
 \|v_k\|_{C([t_k,1];H^{m_k})}<\gamma_k,\label{eq:tail}\\
 \begin{aligned}
 \|U^k\|_{L^2(0,t_k;L^{2p})}&\le C_0\|a_{n,j}\|_{2p}+\gamma_k,\\
 \|U^{k-1}\|_{L^2(0,t_k;L^{2p})}&<\gamma_k,
 \end{aligned}\label{eq:early}\\
 \|\partial_3^d v_k\|_{L^{r_k}(0,t_k;L^\infty)}<\gamma_k
 \qquad (0\le d\le k).\label{eq:earlyvert}
\end{gather}
The constant $C_0$ is independent of $k$ and of the profile index $N$ in
Lemma~\ref{lem:profiles}. Constants denoted by $C_k$ may depend on the chosen
profile and on the preceding steps, but are uniform in $\lambda_k$.

\smallskip\noindent\emph{Fixed profiles in case \textup{(A)}.}
Take $N=1$ in each of the six families. To prove the gradient and Lorentz bounds
in \eqref{eq:strongA}, we impose
\begin{equation}\label{eq:fixed}
 \begin{aligned}
 \|\nabla v_k\|_{L^1(0,t_k;L^{2p})}&\le C_1\|a_{n,j}\|_{2p}+2\gamma_k,\\
 \|v_k(t)\|_{2p}&\le C_1\|a_{n,j}\|_{2p}\lambda_k e^{-\nu|\eta_j|^2\lambda_k^2t}
                  +\frac{\gamma_k}{\sqrt{t_k}}
 \end{aligned}
\end{equation}
for $0<t<t_k$, with $C_1$ independent of $k$. For the gradient, \eqref{eq:cost} gives
\begin{align*}
 \|\nabla v_k\|_{L^1(0,t_k;L^{2p})}
 &\le C_1\|a_{n,j}\|_{2p}+C_k\frac{1+\log\lambda_k}{\lambda_k}\\
 &\quad + t_k\sup_{0\le t\le1}\|\nabla U^{k-1}(t)\|_{2p}.
\end{align*}
For fixed $k$ the last two terms tend to zero as $\lambda_k\to\infty$. For the
second estimate in \eqref{eq:fixed}, apply \eqref{eq:point} with $q=2p$. The six
fixed profiles satisfy $\|F_{1,\tau}'\|_\infty\le C e^{-\nu|\eta_j|^2\tau}$ by
Fourier expansion and \eqref{eq:normalize}. The remainder in \eqref{eq:point} and
$\sup_{0\le t\le1}\|U^{k-1}(t)\|_{2p}$ are bounded independently of $\lambda_k$.
Their sum is at most $\gamma_k/\sqrt{t_k}$ for all sufficiently large $\lambda_k$.

\smallskip\noindent\emph{Choice of the profile in case \textup{(B)}.}
The substitution $\tau=\lambda_k^2t$ leaves the measure $\dd t/t$ invariant.
Increasing $\lambda_k$ alone therefore gives no gain for the leading term in
\eqref{eq:pointD}. At each step we first choose the profile index $N$. We make the
same choice for very weak solutions under \eqref{eq:slow}. Let $\beta_k=2+1/k$.
For each $0\le d\le k$ we require
\begin{equation}\label{eq:variable}
 \sup_{0<t<t_k}D_{\partial_3^d U^k}(t)+
 \|D_{\partial_3^d U^k}\|_{L^{\beta_k}((0,t_k),\dd t/t)}<\gamma_k.
\end{equation}
With $B_N$ as in Lemma~\ref{lem:profiles} and $\tau=\lambda_k^2t$, estimate
\eqref{eq:pointD} for the $d$th vertical derivative reads
\begin{equation}\label{eq:profilemajorant}
 D_{\partial_3^d U^k}(t)
 \le C_{\theta_j,\eta_j}\|\partial_3^d a_{n,j}\|_\infty B_N(\tau)
       +C_k\lambda_k^{-1}(\sqrt\tau+\tau).
\end{equation}
By \eqref{eq:profilecost} and $\beta_k-2=1/k$,
\[
 \int_0^\infty B_N^{\beta_k}\,\frac{\dd\tau}{\tau}
 \le \|B_N\|_\infty^{\beta_k-2}
      \int_0^\infty B_N^2\,\frac{\dd\tau}{\tau}
 \le C N^{-1/(2k)}.
\]
Since the amplitudes have already been fixed, \eqref{eq:profilecost} and this
integral bound allow us to choose $N$ so that
\[
 C_{\theta_j,\eta_j}\max_{0\le d\le k}\|\partial_3^d a_{n,j}\|_\infty
 \big(\|B_N\|_\infty+\|B_N\|_{L^{\beta_k}(\dd\tau/\tau)}\big)
 <\gamma_k/2.
\]
For this $N$, the remainder in \eqref{eq:profilemajorant} contributes at most
\[
 C_k\lambda_k^{-1}\big(\sqrt{K_k\log\lambda_k}+K_k\log\lambda_k\big)
\]
to the left-hand side of \eqref{eq:variable}. Indeed, the rescaled time interval
is $0<\tau<K_k\log\lambda_k$. Increasing $\lambda_k$ now gives
\eqref{eq:variable}.

\smallskip\noindent\emph{Estimates common to both choices of profile.}
Once $R_n$, $F_{n,j}$ and $U^{k-1}$ are fixed, \eqref{eq:average} gives the
weighted support bound in the proof of Lemma~\ref{lem:gauge} for large
$\lambda_k$. The inequalities between successive times in \eqref{eq:peak} follow
from $t_k\to0$ and $t_k/s_k\to\infty$ as $\lambda_k\to\infty$ at fixed $k$. For
$F=F_{n,j}$ and $\sigma=1$, \eqref{eq:snapshot} gives
\[
 \lambda_k^{-2}\|U^k(s_k)\|_2^2
 \longrightarrow |\theta_j|^2\|a_{n,j}\|_2^2\left.\av{|F_\tau'|^2}\right|_{\tau=1}>0.
\]
Indeed $a_{n,j}>0$ by \eqref{eq:geom}, and \eqref{eq:normalize} implies that $F$
has a nonzero Fourier coefficient at some frequency other than zero. The heat
multiplier is strictly positive at that frequency. This proves the norm bound in
\eqref{eq:peak}. Estimate \eqref{eq:away} gives \eqref{eq:tail}.

For \eqref{eq:early}, we use \eqref{eq:point} with $q=2p$ and $\tau=\lambda_k^2t$.
By \eqref{eq:profilecost},
\begin{align*}
 \|U^k\|_{L^2(0,t_k;L^{2p})}
 &\le |\theta_j|\|a_{n,j}\|_{2p}
 \left(\int_0^\infty\|F_\tau'\|_\infty^2\dd\tau\right)^{1/2}
 + C_k\sqrt{t_k}\\
 &\le C_0\|a_{n,j}\|_{2p}+C_k\sqrt{t_k}.
\end{align*}
For the vertical derivatives, integrate \eqref{eq:pointvert} in time. For $0\le d\le k$,
\[
 \|\partial_3^d U^k\|_{L^{r_k}(0,t_k;L^\infty)}
 \le C_k\big(\lambda_k^{1-2/r_k}+t_k^{1/r_k}\big)
 \longrightarrow0,
\]
since $r_k<2$. Smoothness of $U^{k-1}$ makes its norms in $L^2(0,t_k;L^{2p})$ and
$L^{r_k}(0,t_k;W^{d,\infty})$ tend to zero as well. The triangle inequality for
$v_k$ gives \eqref{eq:earlyvert}. All requirements at step $k$ thus hold for every
sufficiently large integer $\lambda_k$.

\subsection{Convergence away from the initial time}\label{subsec:smoothlimit}

\begin{lemma}\label{lem:smooth}
There exists a solenoidal vector field $u$ on $(0,1]\times\T^3$ such that, for
every $0<d<1$ and all integers $a,\ell\ge0$,
\[
 \partial_t^a U^k\longrightarrow\partial_t^a u
       \quad\text{in } C([d,1];H^\ell).
\]
In particular, $u$ is a smooth mean-zero solution of \eqref{eq:ns} on $(0,1]$. Moreover,
\begin{equation}\label{eq:end}
 \|u(1)-U^0(1)\|_{H^4}<\gamma
\end{equation}
and $\|u(s_k)\|_2\to\infty$ as $k\to\infty$.
\end{lemma}
\begin{proof}
Fix $d$ and $\ell$. Since $t_k\to0$ by \eqref{eq:peak} and $m_k\to\infty$,
\eqref{eq:tail} gives, for $N>M$ sufficiently large,
\[
 \|U^N-U^M\|_{C([d,1];H^\ell)}
 \le\sum_{k=M+1}^N\gamma_k.
\]
The limit $u$ in each $C([d,1];H^\ell)$ is solenoidal and has mean zero. Summing
\eqref{eq:tail} at $t=1$ gives \eqref{eq:end} since $m_k\ge4$. For each $i>k$,
\eqref{eq:peak} gives $t_i\le t_{k+1}<s_k$. We may therefore use \eqref{eq:tail}
for every increment after step $k$ at time $s_k$, obtaining
\[
 \|u(s_k)\|_2\ge\|U^k(s_k)\|_2-\sum_{i>k}\gamma_i
 > k-\sum_{i>k}\gamma_i.
\]

To prove convergence of the time derivatives, differentiate the projected equation to obtain
\begin{equation}\label{eq:timeinduction}
 \partial_t^{a+1}U^k=
 \nu\Delta_h\partial_t^a U^k
 -\B\sum_{j=0}^a\binom{a}{j}
             \partial_t^jU^k\otimes\partial_t^{a-j}U^k.
\end{equation}
Suppose that the time derivatives through order $a$ converge in $C([d,1];H^\ell)$
for every $\ell$. The algebra property of $H^{\ell+2}(\T^3)$ gives convergence of
the right-hand side of \eqref{eq:timeinduction} in $C([d,1];H^\ell)$. Integrating
from $d$ to $t$ and passing to the limit identifies the limit as
$\partial_t^{a+1}u$. For $a=0$ the same argument gives the projected equation.
Sobolev embedding now gives smoothness of $u$ and of the pressure
$\pi=-\Delta^{-1}\dv\dv(u\otimes u)$.
\end{proof}

\subsubsection{Convergence of the initial values}\label{subsec:initialvalues}
At the end of the $n$th group of six perturbations, \eqref{eq:initialk} and the
cancellation in \eqref{eq:telescope} give
\begin{equation}\label{eq:endgroup}
 U^{6n}(0)=g+\B(S_n+W_n).
\end{equation}
Under \eqref{eq:approx}, the representation \eqref{eq:target}, the norm
\eqref{eq:space} and Lemma~\ref{lem:gauge}\,\textup{(b)} yield
\[
 \|U^{6n}(0)-u_0\|_{X_p}
 \le \|S_n-S\|_p+\|W_n\|_p\longrightarrow0.
\]
Under \eqref{eq:slow} we take $p=2$ in Lemma~\ref{lem:gauge}\,\textup{(a)}. Since
$s>1$ and $\B$ has order one,
\[
 \|U^{6n}(0)-u_0\|_{H^{-s}}
 \le C_s\big(\|S_n-S\|_{H^{1-s}}+\|W_n\|_2\big)\longrightarrow0.
\]
For the intermediate steps $k=6(n-1)+j$, summing \eqref{eq:initialk} over the
first $j$ directions gives
\[
 \|U^k(0)-U^{6(n-1)}(0)\|_{X_p}
 \le\sum_{i=1}^j\big(|T_i|\|a_{n,i}\|_{2p}^2+\|W_{n,i}\|_p\big).
\]
The sum tends to zero uniformly in $1\le j\le6$ by Lemma~\ref{lem:gauge}. Hence
$U^k(0)\to u_0$ in $X_p$ under \eqref{eq:approx}. Under \eqref{eq:slow}, the
embedding $X_2\hookrightarrow H^{-s}$ yields convergence in $H^{-s}$.

\subsection{Space-time estimates and vertical derivatives}
\begin{lemma}\label{lem:spacetime}
The solution in Lemma~\ref{lem:smooth} satisfies \eqref{eq:vertical} for $T=1$.
Under \eqref{eq:approx} we have
\begin{equation}\label{eq:series}
 \begin{gathered}
 \sum_{k\ge1}\|v_k\|_{L^2(0,1;L^{2p})}<\infty,\\
 U^k\otimes U^k\longrightarrow u\otimes u \quad\text{in }L^1(0,1;L^p).
 \end{gathered}
\end{equation}
In case \textup{(A)} we also have
\[
 \sum_{k\ge1}\|\nabla v_k\|_{L^1(0,1;L^{2p})}<\infty,\qquad
 u\in L^{2,1}(0,1;L^{2p}).
\]
In case \textup{(B)}, under either \eqref{eq:approx} or \eqref{eq:slow}, the
solution satisfies \eqref{eq:strongB} for $T=1$, and
$\partial_3^d u\in L^{2,r}(0,1;L^\infty)$ for every integer $d\ge0$ and every
$2<r<\infty$.
\end{lemma}
\begin{proof}
Fix $d\ge0$ and $1\le r<2$. For $k$ sufficiently large, $d\le k$ and $r\le r_k$.
By \eqref{eq:earlyvert}, \eqref{eq:tail} and
$H^{d+2}\hookrightarrow W^{d,\infty}$,
\begin{align*}
 \|\partial_3^d v_k\|_{L^r(0,1;L^\infty)}
 &\le t_k^{1/r-1/r_k}\gamma_k+C_d\gamma_k\\
 &\le (1+C_d)\gamma_k.
\end{align*}
The remaining terms and $U^0$ are smooth up to $t=0$. Summation gives
\eqref{eq:vertical}, since on each $[d_0,1]$ with $d_0>0$ Lemma~\ref{lem:smooth}
identifies the sum with $\partial_3^d u$.

Under \eqref{eq:approx}, split the time integral at $t_k$. Use \eqref{eq:early} on
$(0,t_k)$ and \eqref{eq:tail} together with $H^4\hookrightarrow W^{1,\infty}$ on
$[t_k,1]$. We obtain
\[
 \|v_k\|_{L^2(0,1;L^{2p})}
 \le C_0\|a_{n,j}\|_{2p}+C\gamma_k,\qquad k=6(n-1)+j.
\]
For case \textup{(A)}, \eqref{eq:fixed} and \eqref{eq:tail} give the same bound
for $\|\nabla v_k\|_{L^1(0,1;L^{2p})}$ with $C_1$ in place of $C_0$. The amplitude
bounds \eqref{eq:summable} and $\sum_k\gamma_k<\gamma$ give absolute convergence
in the indicated spaces. In particular $U^k\to u$ in $L^2(0,1;L^{2p})$. H\"older's
inequality gives the quadratic convergence in \eqref{eq:series} since
\begin{align*}
 &\|U^k\otimes U^k-u\otimes u\|_{L^1_tL^p_x}\\
 &\quad\le\big(\|U^k\|_{L^2_tL^{2p}_x}+\|u\|_{L^2_tL^{2p}_x}\big)
              \|U^k-u\|_{L^2_tL^{2p}_x}\longrightarrow0.
\end{align*}

\smallskip\noindent\emph{The Lorentz bound in case \textup{(A)}.}
By \eqref{eq:fixed} on $(0,t_k)$ and \eqref{eq:tail} on $[t_k,1]$,
\[
 \|v_k(t)\|_{2p}
 \le C_1\|a_{n,j}\|_{2p}\lambda_k e^{-\nu|\eta_j|^2\lambda_k^2t}
 +\frac{\gamma_k}{\sqrt{t_k}}\mathbf{1}_{(0,t_k)}(t)+C\gamma_k .
\]
The right-hand side is decreasing on $(0,1)$. Integrating it against
$t^{-1/2}\dd t$ gives at most $C(\|a_{n,j}\|_{2p}+\gamma_k)$. Indeed,
$\tau=\lambda_k^2t$ removes the frequency from the first integral, and the second
equals $2\gamma_k$. The sum of these decreasing bounds, plus
$\sup_t\|U^0(t)\|_{2p}$, majorizes the decreasing rearrangement of $\|u(t)\|_{2p}$
almost everywhere. Thus \eqref{eq:summable} yields $u\in L^{2,1}(0,1;L^{2p})$.

\smallskip\noindent\emph{Time-weighted bounds in case \textup{(B)}.}
On $[t_{k+1},t_k)$, \eqref{eq:variable} bounds $U^k$ and \eqref{eq:tail} bounds
every later increment. Fix $d\ge0$. For $k\ge\max\{d,1\}$ and $t_{k+1}\le t<t_k$,
the embedding $H^{d+3}\hookrightarrow W^{d+1,\infty}$ gives
\[
 D_{\partial_3^d u}(t)
 \le D_{\partial_3^d U^k}(t)+C_d(\sqrt t+t)\sum_{\ell>k}\gamma_\ell.
\]
The right-hand side tends to zero as $t\downarrow0$ by \eqref{eq:variable} and
$\sum_\ell\gamma_\ell<\infty$. Fix $2<r<\infty$. For all sufficiently large $k$,
$r\ge\beta_k$ and \eqref{eq:variable} yields
\[
 \int_{t_{k+1}}^{t_k}D_{\partial_3^d U^k}(t)^r\,\frac{\dd t}{t}
 \le \gamma_k^{r-\beta_k}
 \int_0^{t_k}D_{\partial_3^d U^k}(t)^{\beta_k}\,\frac{\dd t}{t}
 \le\gamma_k^r.
\]
Summing over $k\ge K$ and using $\sum_{\ell>k}\gamma_\ell\le\gamma$ for the
remaining increments, we obtain, for all large $K$,
\[
 \int_0^{t_K}D_{\partial_3^d u}(t)^r\,\frac{\dd t}{t}
 \le C_{d,r}\left(\sum_{k\ge K}\gamma_k^r+\gamma^r t_K^{r/2}\right).
\]
Smoothness on $[t_K,1]$ then gives \eqref{eq:strongB}.

For the Lorentz estimate let $(\|\partial_3^d u\|_\infty)^*$ denote the decreasing
rearrangement in time. Since $r>2$, the weight $t^{r/2-1}$ is increasing. Among
sets of fixed measure its integral is smallest on the initial interval of that
measure. Applying this fact to the superlevel sets of
$\|\partial_3^d u\|_\infty^r$ gives
\begin{align*}
 \int_0^1 t^{r/2-1}\big((\|\partial_3^d u\|_\infty)^*(t)\big)^r\dd t
 &\le \int_0^1 t^{r/2-1}\|\partial_3^d u(t)\|_\infty^r\dd t\\
 &\le\int_0^1 D_{\partial_3^d u}(t)^r\,\frac{\dd t}{t}.
\end{align*}
The final integral is finite by \eqref{eq:strongB}.
\end{proof}

\subsection{The initial trace}\label{subsec:limittrace}

To identify the initial trace of $u$, we must control $U^k(t)-U^k(0)$ near zero as
$k\to\infty$. We use the mild formulation \eqref{eq:mild} for continuity, and a
symmetric stress representation for absolute continuity in case \textup{(A)}. For
a solenoidal field $v$ define
\[
 S^\mu(v)_{ij}=b_j\partial_jv_i+b_i\partial_i v_j,
 \qquad (b_1,b_2,b_3)=(\nu,\nu,\mu),
\]
with no summation over $i,j$. Then $\B S^\mu(v)=L_\mu v$ since the second term
contributes $b_i\partial_i\dv v=0$ to the divergence. In particular, any smooth
solution of \eqref{eq:ns} satisfies
\begin{equation}\label{eq:variation}
 \begin{aligned}
 \partial_t v&=\B\big(S^0(v)-v\otimes v\big),\\
 \|\partial_t v\|_{X_p}&\le C_\nu\|\nabla_h v\|_p+\|v\|_{2p}^2 .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:time}
Under \eqref{eq:approx}, the solution in Lemma~\ref{lem:smooth} belongs to
$C([0,1];X_p)$ upon setting $u(0)=u_0$ and satisfies \eqref{eq:weak} on $[0,1)$.
In case \textup{(A)}, $u$ is absolutely continuous in $X_p$ and belongs to
$W^{1,1}(0,1;X_p)$.
\end{lemma}
\begin{proof}
Set $u(0)=u_0$. For fixed $t>0$, Lemma~\ref{lem:smooth} gives $U^\ell(t)\to u(t)$
in $X_p$. Indeed, $U^\ell(t)-u(t)$ has mean zero and the tensor
$\mathcal R(U^\ell(t)-u(t))$ from \eqref{eq:inverse} tends to zero in $L^p$ by
smooth convergence. Subtract \eqref{eq:mild} for $U^\ell$ from the same identity
for $U^k$ and use contractivity as in Remark~\ref{rem:mild}. Passing to the limit
$\ell\to\infty$ at fixed $t$ and taking the supremum in time gives
\begin{equation}\label{eq:uniformtrace}
 \begin{aligned}
 &\sup_{0\le t\le1}\|U^k(t)-u(t)\|_{X_p}\\
 &\quad\le \|U^k(0)-u_0\|_{X_p}\\
 &\qquad+\|U^k\otimes U^k-u\otimes u\|_{L^1(0,1;L^p)}
 \longrightarrow0.
 \end{aligned}
\end{equation}
The two terms on the right tend to zero by Section~\ref{subsec:initialvalues} and
\eqref{eq:series}, respectively. Thus $u\in C([0,1];X_p)$ and \eqref{eq:mild}
passes to the limit. In the weak formulation for $U^k$, the initial pairing
converges by \eqref{eq:uniformtrace}, and the linear and quadratic terms converge
by \eqref{eq:series}. Hence $u$ satisfies \eqref{eq:weak}, including at $p=1$.

In case \textup{(A)}, the absolute convergence of the gradient series in
Lemma~\ref{lem:spacetime} and \eqref{eq:series} yield
\[
 S^0(U^k)-U^k\otimes U^k
 \longrightarrow S^0(u)-u\otimes u
 \quad\text{in }L^1(0,1;L^p).
\]
Since $\B:L^p(\T^3;\Sym)\to X_p$ is bounded by \eqref{eq:space}, we may integrate
\eqref{eq:variation} for $U^k$ and pass to the limit in the Bochner integral. We
obtain
\[
 u(t)=u_0+\int_0^t\B\big(S^0(u)-u\otimes u\big)(r)\dd r
\]
and, for $0\le s\le t\le1$,
\[
 \|u(t)-u(s)\|_{X_p}\le
 \int_s^t\big(C_\nu\|\nabla_hu(r)\|_p+\|u(r)\|_{2p}^2\big)\dd r.
\]
The integral identity gives $u\in W^{1,1}(0,1;X_p)$ and the increment estimate
gives absolute continuity. At $p=1$ we used only the bound for $\B$ in the
quotient norm \eqref{eq:space}.
\end{proof}

\subsubsection{Very weak solutions}

\begin{lemma}\label{lem:verytime}
Under \eqref{eq:slow} with $s>1$, the solution in Lemma~\ref{lem:smooth} belongs
to $C([0,1];H^{-s})$ upon setting $u(0)=u_0$.
\end{lemma}
\begin{proof}
For $t\in[t_{k+1},t_k]$ we compare $u(t)$ with the single iterate $U^k(t)$. In
particular we need decay of the nonlinear term on $(0,t_k)$, with no summability
requirement in $k$. Taking $p=2$ in \eqref{eq:early} and
Lemma~\ref{lem:gauge}\,\textup{(a)} gives
\[
 \|U^k\otimes U^k\|_{L^1(0,t_k;L^2)}
 \le \big(C_0\|a_{n,j}\|_4+\gamma_k\big)^2\longrightarrow0.
\]
Since $X_2\hookrightarrow H^{-s}$ and $E_t$ is a contraction on $H^{-s}$, \eqref{eq:mild} gives
\begin{align*}
 &\sup_{0\le t\le t_k}\|U^k(t)-u_0\|_{H^{-s}}\\
 &\quad\le\|U^k(0)-u_0\|_{H^{-s}}
       +\sup_{0\le t\le t_k}\|(E_t-I)u_0\|_{H^{-s}}\\
 &\qquad+C_s\|U^k\otimes U^k\|_{L^1(0,t_k;L^2)}.
\end{align*}
The first term tends to zero by Section~\ref{subsec:initialvalues}, the second by
dominated convergence in Fourier variables and the third by the preceding
$L^1_tL^2_x$ estimate. For $t_{k+1}\le t\le t_k$, summing \eqref{eq:tail} over
$\ell>k$ yields
\begin{equation}\label{eq:alltimes}
 \begin{aligned}
 &\sup_{t_{k+1}\le t\le t_k}\|u(t)-u_0\|_{H^{-s}}\\
 &\quad\le C\sum_{\ell>k}\gamma_\ell+
               \sup_{0\le t\le t_k}\|U^k(t)-u_0\|_{H^{-s}}.
 \end{aligned}
\end{equation}
Since the right-hand side tends to zero and the intervals $[t_{k+1},t_k]$ cover
$(0,t_1]$, we conclude that $u(t)\to u_0$ in $H^{-s}$ as $t\downarrow0$.
\end{proof}

Lemmas~\ref{lem:smooth}, \ref{lem:spacetime}, \ref{lem:time}
and~\ref{lem:verytime} prove Proposition~\ref{prop:construction} for $\mu=0$.

\section{Estimates uniform in the vertical viscosity}\label{sec:uniform}

Fix $M>0$. To prove Proposition~\ref{prop:construction} we choose the same initial
velocity at each step of the iteration for all $\mu\in[0,M]$. The difference
quotients in $\mu$ then vanish at $t=0$. We estimate their growth on the time
scale $t\simeq\lambda^{-2}$, when the oscillatory velocity is of order $\lambda$.
Since the fast phase is horizontal, the vertical diffusion in the rescaled
equation has coefficient $\mu\lambda^{-2}$.

\subsection{Difference quotients for smooth solutions}\label{subsec:smoothmu}
In \eqref{eq:local} add $-\mu D_3^2 V$ to the left-hand side. The energy estimate
for $V-A$ in Lemma~\ref{lem:local} gains the dissipation
$\mu\|D_3(V-A)\|_{H^j}^2$, and the Galerkin approximations satisfy
$\|\mu D_3^2V_N\|_{H^{j-2}}\le C_L M\|V_N\|_{H^j}$
uniformly for $\mu\in[0,M]$. Thus Lemma~\ref{lem:local} gives a common lower bound
for the lifespan and a uniform constant in \eqref{eq:comparison}. The $H^4$
estimate in Lemma~\ref{lem:small} likewise holds with the same $\kappa_\nu$. For
the stability estimate \eqref{eq:stable} to hold uniformly about a family of
smooth solutions $U^\mu$ it suffices that
\[
 \sup_{0\le\mu\le M}\int_0^1\|U^\mu(t)\|_{H^{m+1}}\dd t<\infty .
\]
We prove a uniform $C_tH^{m+1}$ bound by comparison at two viscosities.

For any family $B^\mu$ write
\[
 [B]_{\mu,\rho}=\frac{B^\mu-B^\rho}{\mu-\rho},\qquad
 0\le\mu,\rho\le M,\quad \mu\ne\rho.
\]
Suppose $B^\mu$ solves \eqref{eq:local} with the additional term
$-\mu D_3^2 B^\mu$ on a common compact time interval, and $B^\mu(0)$ is Lipschitz
in $\mu$ in every $H^j$. Fix $\rho$. The residual of $B^\rho$ in the equation at
viscosity $\mu$ is $(\rho-\mu)D_3^2 B^\rho$. While $\|B^\mu-B^\rho\|_{H^j}\le1$,
\eqref{eq:comparison} and Gronwall's inequality give
$\|B^\mu-B^\rho\|_{H^j}\le C_{\rho,j}|\mu-\rho|$ for $j>d/2+1$. For $|\mu-\rho|$ sufficiently small the bound is strictly less than one, so continuity in time extends the estimate to the whole interval. Compactness of $[0,M]$ gives uniform bounds for $B^\mu$ in every $C_tH^j$.

The difference quotient $Y=[B]_{\mu,\rho}$ satisfies
\begin{equation}\label{eq:diff}
 \begin{aligned}
 &(\partial_\tau-\nu\Delta_{D,h}-\mu D_3^2)Y\\
 &\qquad+\PP_D\big[(B^\mu\cdot D)Y+(Y\cdot D)B^\rho\big]=D_3^2 B^\rho .
 \end{aligned}
\end{equation}
For $j>d/2+1$ the commutator bound in the proof of Lemma~\ref{lem:local} yields
\begin{equation}\label{eq:quotientenergy}
 \begin{aligned}
 \frac{\dd}{\dd\tau}\|Y\|_{H^j}
 &\le C_{j,L}\big(\|B^\mu\|_{H^{j+1}}+\|B^\rho\|_{H^{j+1}}\big)
          \|Y\|_{H^j}\\
 &\quad+\|D_3^2 B^\rho\|_{H^j}.
 \end{aligned}
\end{equation}
Gronwall's inequality and Sobolev inclusion give uniform bounds for $Y$ in
$C_tH^j$ for all integers $j\ge0$. Differentiating \eqref{eq:diff} in time gives
the corresponding bounds for every time derivative by induction. If all initial
data coincide, integrating the bound for $\partial_\tau Y$ from $\tau=0$ gives
\begin{equation}\label{eq:commonzero}
 \|[B]_{\mu,\rho}(\tau)\|_{H^j}\le C_j\tau .
\end{equation}

\subsection{A single horizontal oscillation at two viscosities}\label{subsec:muwave}
Let $U^\mu$ be smooth solutions of \eqref{eq:family} on $[0,1]$ with common
initial value. Choose the amplitude $a$, directions $\theta,\eta$ and profile $F$
in Proposition~\ref{prop:step} independently of $\mu$. Since $\eta_3=0$, the
additional term on the left of \eqref{eq:lift} is
\[
 -\mu D_3^2V^\mu=-\mu\eps^2\partial_3^2V^\mu .
\]
The one-dimensional heat equation for $F_\tau$ is therefore unchanged. Estimate
\eqref{eq:A} through order $J+2$ bounds the additional residual of $A_D$ in $H^J$
by $CM\eps^2 e^{-c\tau}$. The comparison argument for \eqref{eq:uniform} applies
with a constant independent of $\mu$. Averaging in $y$ gives
\[
 \begin{aligned}
 (\partial_\tau-\eps^2L_\mu)\bar V^\mu&=-\eps\B\av{V^\mu\otimes V^\mu},\\
 \bar V^\mu(0)&=\eps\big(U^\mu(0)+\B(a^2\theta\otimes\theta)\big).
 \end{aligned}
\]
To estimate the mean as in \eqref{eq:meanpath} we use
\[
 \|(E_b^\mu-I)f\|_{H^m}\le b\|L_\mu f\|_{H^m}
 \lesssim_{\nu,M} b\|f\|_{H^{m+2}} .
\]
The normalization \eqref{eq:impulse} is independent of $\mu$, so the mean stress
cancels the initial perturbation with the same error bound as in
\eqref{eq:meanpath}.

In the equation for $Z^\mu=V^\mu-\bar V^\mu$ the extra dissipation
$\mu\eps^2\|\partial_3Z^\mu\|_{H^r}^2$ may be dropped from the left of
\eqref{eq:zenergy}. The lower bound \eqref{eq:gap} involves only the horizontal
symbol. It follows that \eqref{eq:zdecay} and \eqref{eq:restrictcost} hold
uniformly in $\mu$. At $t_\lambda$ we apply \eqref{eq:stable} using the uniform
bound for $U^\mu$ from Section~\ref{subsec:smoothmu} to obtain \eqref{eq:away}.
The restriction and averaging arguments in Section~\ref{subsec:perturbation} use
only \eqref{eq:uniform} and bounds for the fixed profile to prove
\eqref{eq:point}--\eqref{eq:pointvert} and \eqref{eq:physicalenergy}. Thus
Proposition~\ref{prop:step} extends to \eqref{eq:family} with a common frequency
threshold, constants independent of $\mu$, and uniform convergence in
\eqref{eq:snapshot}.

For $0\le\alpha<1/2$ we estimate the difference quotient separately on
$(0,t_\lambda]$ and $[t_\lambda,1]$. For $\alpha=1/2$ we also identify its leading
term on $(0,t_\lambda]$.

\needspace{9\baselineskip}
\begin{lemma}\label{lem:difference}
Let $m\ge4$, $c=\nu|\eta|^2$ and $K>8(m+4)/c$. Apply Proposition~\ref{prop:step}
at order $m+2$ to the family $U^\mu$ of Section~\ref{subsec:muwave}. For
$v^\mu=u_\lambda^\mu-U^\mu$ and $0\le d\le m$ we have
\begin{align}
 \|\partial_3^d[v]_{\mu,\rho}(t)\|_\infty
 &\le C\lambda^{-1}\min(\lambda^2t,1),\quad 0<t\le t_\lambda,\label{eq:qearly}\\
 \|[v]_{\mu,\rho}\|_{C([t_\lambda,1];H^m)}
 &\le C\lambda^{-1}.\label{eq:qlate}
\end{align}
On the initial interval we also have, for $0\le d\le m$,
\begin{equation}\label{eq:qexpansion}
 \|\partial_3^d([u_\lambda]_{\mu,\rho}(t)
                 -t\partial_3^2 u_\lambda^\rho(t))\|_\infty
 \le Ct,\qquad 0<t\le t_\lambda .
\end{equation}
The constants are independent of $\mu,\rho$ and all sufficiently large $\lambda$.
\end{lemma}
\begin{proof}
Take $S=K\log\lambda$, $r=m+2$ and $J=2m+9$. Applying \eqref{eq:orders} with $m+2$
in place of $m$ gives \eqref{eq:uniform} at order $J$ and \eqref{eq:zdecay} at
order $r+2$, with $J-(r+2)=m+5$.

Let $Y=[V]_{\mu,\rho}$. The choice of a common initial velocity gives $Y(0)=0$,
and the forcing in \eqref{eq:diff} is $\eps^2\partial_3^2V^\rho$. Applying
\eqref{eq:quotientenergy} at order $J-2$ and using \eqref{eq:uniform} gives
\[
 \frac{\dd}{\dd\tau}\|Y\|_{H^{J-2}}
 \le C(e^{-c\tau}+\eps)\big(\|Y\|_{H^{J-2}}+\eps^2\big).
\]
The coefficient $e^{-c\tau}+\eps$ has bounded integral on $[0,S]$ since
$\eps S\le1$ for large $\lambda$. Gronwall's inequality yields
\begin{equation}\label{eq:qbound}
 \|Y(\tau)\|_{H^{J-2}}\le C\eps^2\min(\tau,1),
 \qquad 0\le\tau\le S .
\end{equation}
By \eqref{eq:physical}, $[u_\lambda]_{\mu,\rho}(t)=\lambda\tr Y(\lambda^2t)$.
Since $\eta_3=0$, $\partial_3$ commutes with $\tr$. Sobolev embedding on $\T^4$
and \eqref{eq:qbound} give
\[
 \|\partial_3^d\lambda\tr Y(\lambda^2t)\|_\infty
 \le C\lambda^{-1}\min(\lambda^2t,1).
\]
For the background, \eqref{eq:commonzero} with $D=\nabla$ yields
$\|\partial_3^d[U]_{\mu,\rho}(t)\|_\infty\le Ct$. On $(0,t_\lambda]$ we have
$t\le C\lambda^{-1}\min(\lambda^2t,1)$, since
$t_\lambda=K\lambda^{-2}\log\lambda$. Subtracting $[U]_{\mu,\rho}$ proves
\eqref{eq:qearly}.

\smallskip
\noindent\textit{The leading term at the endpoint.}
To obtain \eqref{eq:qexpansion}, subtract $\eps^2\tau\partial_3^2V^\rho$ from $Y$
in \eqref{eq:diff}. Denote by $\mathcal L_{\mu,\rho}$ the operator acting on $Y$
on the left of \eqref{eq:diff} with $B=V$. Differentiating the equation for
$V^\rho$ twice in $x_3$ gives
\begin{align*}
 \mathcal L_{\mu,\rho}(\partial_3^2 V^\rho)
 &= (\rho-\mu)\eps^2\partial_3^4 V^\rho\\
 &\quad+\PP_D\big[((V^\mu-V^\rho)\cdot D)\partial_3^2 V^\rho\big]\\
 &\quad -2\PP_D\big[(\partial_3 V^\rho\cdot D)\partial_3 V^\rho\big].
\end{align*}
Since the leading profile $A$ is independent of $\mu$ and $\eta\cdot A=0$,
\eqref{eq:uniform} gives
\[
 \|V^\mu-V^\rho\|_{H^J}
 +\|\eta\cdot\partial_3 V^\rho\|_{H^{J-1}}\le C\eps .
\]
In the quadratic term, write
$\partial_3V^\rho\cdot D=\eps\partial_3V^\rho\cdot\nabla_x+(\eta\cdot\partial_3V^\rho)\partial_y$.
The coefficient of $\partial_y$ is $O(\eps)$ in $H^{J-1}$ by the preceding bound.
Thus \eqref{eq:uniform}, $m+7\le J$ and the Sobolev product estimate give
\[
 \|\mathcal L_{\mu,\rho}(\partial_3^2 V^\rho)\|_{H^{m+3}}
 \le C\eps(e^{-c\tau}+\eps).
\]
The difference $Y-\eps^2\tau\partial_3^2 V^\rho$ vanishes at zero and satisfies
\[
 \mathcal L_{\mu,\rho}(Y-\eps^2\tau\partial_3^2 V^\rho)
 =-\eps^2\tau\mathcal L_{\mu,\rho}(\partial_3^2 V^\rho).
\]
The forcing has $H^{m+3}$ norm at most $C\eps^3$ because $\tau e^{-c\tau}$ is
bounded and $\eps S\le1$. In \eqref{eq:quotientenergy} the coefficient of the
unknown is uniformly integrable on $[0,S]$ by \eqref{eq:uniform}. Gronwall's
inequality yields
\[
 \|Y(\tau)-\eps^2\tau\partial_3^2 V^\rho(\tau)\|_{H^{m+3}}\le C\eps^3\tau.
\]
Apply $\lambda\tr$ and use $H^{m+3}(\T^4)\hookrightarrow W^{m,\infty}$ and
$\eta_3=0$. Since $\eps^2\tau=t$ and $\lambda\eps^3\tau=t$, \eqref{eq:physical}
gives \eqref{eq:qexpansion}.

\smallskip
\noindent\textit{The difference quotient at and after $t_\lambda$.}
Estimate \eqref{eq:qbound} controls the $y$-average of $Y$. For the oscillatory
part $W=Q_yY$, we also need decay up to $\tau=S$ to offset the factor $\lambda^m$
in \eqref{eq:diagonal}. Subtracting the two equations \eqref{eq:osc} with the
added vertical dissipation and dividing by $\mu-\rho$ gives
\begin{align*}
 &(\partial_\tau-\nu\Delta_{D,h}-\mu\eps^2\partial_3^2)W
 +Q_y\PP_D\big[(V^\mu\cdot D)W+(W\cdot D)\bar V^\mu\big]\\
 &\quad=\eps^2\partial_3^2 Z^\rho
 -Q_y\PP_D\big[(Y\cdot D)Z^\rho+(Z^\rho\cdot D)\bar Y\big] .
\end{align*}
Estimates \eqref{eq:qbound} and \eqref{eq:zdecay} bound the $H^r$ norm of the forcing by
\[
 C\big(\eps^2+\|Y\|_{H^{r+1}}\big)\|Z^\rho\|_{H^{r+2}}
 \le C\eps^2(e^{-c_1\tau}+\eps^{m+5}),\qquad c_1=c/4 .
\]
Apply \eqref{eq:gap} at orders $r$ and $J-2$. Since $(J-2)-r=m+5$ and
$\|W\|_{H^{J-2}}\le C\eps^2$ by \eqref{eq:qbound}, the error from the high
horizontal frequencies is at most $C\eps^{4+2(m+5)}$. The commutator estimate in
Lemma~\ref{lem:local} bounds the transport terms as in \eqref{eq:zenergy}.
Absorbing half of the damping term by Young's inequality gives
\begin{align*}
 \frac{\dd}{\dd\tau}\|W\|_{H^r}^2+c_1\|W\|_{H^r}^2
 &\le C(e^{-c\tau}+\eps)\|W\|_{H^r}^2\\
 &\quad+C\eps^4(e^{-2c_1\tau}+\eps^{2(m+5)}).
\end{align*}
As $W(0)=0$, Gronwall's inequality and
$\int_0^\tau e^{-c_1(\tau-s)}e^{-2c_1s}\dd s\le c_1^{-1}e^{-c_1\tau}$ give
\[
 \|W(\tau)\|_{H^r}\le C\eps^2(e^{-c_1\tau/2}+\eps^{m+5}).
\]
Restriction leaves $\bar Y$ unchanged. Using \eqref{eq:diagonal} for $W$ and
\eqref{eq:qbound} for $\bar Y$ at $S=K\log\lambda$, we obtain
\begin{align*}
 \|\lambda\tr Y(S)\|_{H^m}
 &\le \lambda\|\bar Y(S)\|_{H^m}+C\lambda^{m+1}\|W(S)\|_{H^r}\\
 &\le C\lambda\eps^2+C\lambda^{m+1}\eps^2
       (\lambda^{-c_1K/2}+\eps^{m+5})\le C\eps ,
\end{align*}
where $c_1 K/2>m+4$. Since $\|[U]_{\mu,\rho}(t_\lambda)\|_{H^m}\le Ct_\lambda$ by
\eqref{eq:commonzero}, subtracting the background quotient gives
$\|[v]_{\mu,\rho}(t_\lambda)\|_{H^m}\le C\eps$.

On $[t_\lambda,1]$ subtract the equations \eqref{eq:diff} for $u_\lambda$ and $U$
with $D=\nabla$. The transport terms for $[v]_{\mu,\rho}$ have coefficients
$u_\lambda^\mu,u_\lambda^\rho$, and the forcing is
\[
 \partial_3^2v^\rho-\PP\big[(v^\mu\cdot\nabla)[U]_{\mu,\rho}
                    +([U]_{\mu,\rho}\cdot\nabla)v^\rho\big] .
\]
By \eqref{eq:away} at order $m+2$ and the uniform bounds on $U$ and
$[U]_{\mu,\rho}$ from Section~\ref{subsec:smoothmu}, the coefficients are bounded
in $H^{m+2}$ and the forcing is $O(\eps)$ in $H^m$. Applying the energy estimate
\eqref{eq:quotientenergy} with this forcing and integrating from $t_\lambda$
proves \eqref{eq:qlate}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:construction}}\label{subsec:common}
We carry out the iteration of Section~\ref{sec:iteration} with a common frequency
$\lambda_k$ for all $\mu\in[0,M]$. We first fix the amplitude and profile at step
$k$. In addition to the lower bounds for $\lambda_k$ in
Section~\ref{subsec:frequencies}, we impose bounds for the viscosity difference
quotients and the horizontal dissipation. Each requirement holds for every
sufficiently large $\lambda_k$ once the preceding steps are fixed.

\smallskip
\noindent\textit{Common initial values.}
Take the same background datum $g$ and approximations $S_n$ in \eqref{eq:approx}
or \eqref{eq:slow} for every $\mu$. At step $k=6(n-1)+j$ the profiles and
frequencies chosen through step $k-1$ are independent of $\mu$. Thus
\eqref{eq:initialk} fixes a common value $U^{k-1,\mu}(0)$, and \eqref{eq:rec} and
\eqref{eq:geom} give a common amplitude $a_{n,j}$. In case \textup{(A)} take
$N=1$. In case \textup{(B)} choose $N$ as in the proof of \eqref{eq:variable}.

Apply Proposition~\ref{prop:step} at order $m_k+2$ with
$K_k>8(m_k+4)/(\nu|\eta_j|^2)$. Sections~\ref{subsec:smoothmu}
and~\ref{subsec:muwave} give \eqref{eq:peak}--\eqref{eq:earlyvert} and either
\eqref{eq:fixed} or \eqref{eq:variable} simultaneously for all $\mu$ once
$\lambda_k$ is sufficiently large.

\smallskip
\noindent\textit{Difference quotients below the endpoint.}
Write $v_k^\mu=U^{k,\mu}-U^{k-1,\mu}$. For $0\le d\le k$ and
$0\le\alpha\le 1/2-1/(2k)$, Lemma~\ref{lem:difference} gives
\begin{equation}\label{eq:qsubcritical}
 \begin{aligned}
 &\sup_{0<t\le1} t^{-\alpha}
  \|\partial_3^d[v_k]_{\mu,\rho}(t)\|_\infty
     +\|[v_k]_{\mu,\rho}(1)\|_{H^{m_k}}\\
 &\qquad \le C_k\lambda_k^{2\alpha-1}\le C_k\lambda_k^{-1/k}.
 \end{aligned}
\end{equation}
For $t\le t_k$ use \eqref{eq:qearly} with $\tau=\lambda_k^2t$ and
$\tau^{-\alpha}\min(\tau,1)\le1$. For $t\ge t_k$ use \eqref{eq:qlate},
$t_k\ge\lambda_k^{-2}$ and $H^{m_k}\hookrightarrow W^{k,\infty}$. Choose
$\lambda_k$ so that $C_k\lambda_k^{-1/k}<\gamma_k$.

\smallskip
\noindent\textit{The endpoint in case \textup{(B)}.}
For $\alpha=1/2$ the factor $\lambda_k^{2\alpha-1}$ equals one. We use
\eqref{eq:qexpansion} and the weighted estimate \eqref{eq:variable} with two
additional vertical derivatives. For $0\le d\le k-2$ set
\[
 h_{k,d}(t)=t^{-1/2}\sup_{\mu\ne\rho}
                   \|\partial_3^d[v_k]_{\mu,\rho}(t)\|_\infty ,
\]
where $\mu,\rho\in[0,M]$. Continuity in $\mu$ and $\rho$ off the diagonal allows
the supremum to be taken over a countable dense set of distinct pairs, so
$h_{k,d}$ is measurable. On $(0,t_k)$, apply \eqref{eq:qexpansion} to $U^{k,\mu}$
and \eqref{eq:commonzero} to $U^{k-1,\mu}$. By the definition \eqref{eq:weighted},
\[
 h_{k,d}(t)\le \sup_{\rho}D_{\partial_3^{d+2}U^{k,\rho}}(t)+C_k\sqrt t.
\]
For $d+2\le k$ the first term has norm at most $\gamma_k$ in both
$L^\infty(0,t_k)$ and $L^{\beta_k}((0,t_k),\dd t/t)$. Indeed, the right-hand side
of \eqref{eq:profilemajorant} bounds all $D_{\partial_3^{d+2}U^{k,\rho}}$ with the
same $C_k$. We may therefore take the supremum in $\rho$ before integrating in
\eqref{eq:variable}. The corresponding norms of $C_k\sqrt t$ are at most
$C'_k\sqrt{t_k}$.

On $[t_k,1]$, \eqref{eq:qlate} and Sobolev embedding give
$h_{k,d}(t)\le C_k\lambda_k^{-1}t^{-1/2}$. Taking the supremum and integrating the
$\beta_k$th power against $\dd t/t$ gives the following bound for each norm on
this interval
\[
 C_k'(\lambda_k\sqrt{t_k})^{-1}
   =C_k'(K_k\log\lambda_k)^{-1/2}.
\]
Since $t_k\to0$ and $\log\lambda_k\to\infty$ as $\lambda_k\to\infty$, we can
impose, for every $0\le d\le k-2$,
\begin{equation}\label{eq:qsum}
 \|h_{k,d}\|_{L^\infty(0,1)}
   +\|h_{k,d}\|_{L^{\beta_k}((0,1),\dd t/t)}\le 6\gamma_k .
\end{equation}

\smallskip
\noindent\textit{Horizontal dissipation.}
We require $2s_k<t_k$ and
\begin{equation}\label{eq:hdiss}
 \inf_{0\le\mu\le M}\int_{s_k}^{2s_k}
             \|\nabla_h U^{k,\mu}(t)\|_2^2\dd t>4 .
\end{equation}
Fix the profile $F$ chosen at step $k$. Applying \eqref{eq:snapshot} at
$\sigma=1,2$ gives, as $\lambda_k\to\infty$,
\begin{align*}
 &\lambda_k^{-2}\big(\|U^{k,\mu}(s_k)\|_2^2-\|U^{k,\mu}(2s_k)\|_2^2\big)\\
 &\qquad\longrightarrow |\theta_j|^2\|a_{n,j}\|_2^2
      \big(\av{|F_1'|^2}-\av{|F_2'|^2}\big)>0
\end{align*}
uniformly in $\mu$, where $F_\tau=e^{\nu|\eta_j|^2\tau\partial_y^2}F$. The limit
is positive by \eqref{eq:geom}, \eqref{eq:normalize} and strict decay of
$\|F_\tau'\|_2$. For the vertical dissipation \eqref{eq:pointvert} gives
\[
 \mu\int_{s_k}^{2s_k}\|\partial_3 U^{k,\mu}\|_2^2\dd t
 \le C_k M\int_1^2(e^{-\nu|\eta_j|^2\tau}+\lambda_k^{-1})^2\dd\tau
 \le C'_k .
\]
The energy equality on $[s_k,2s_k]$ expresses the drop in squared norm as twice
the sum of the horizontal and vertical dissipations. Since the drop grows like
$\lambda_k^2$ uniformly in $\mu$, we obtain \eqref{eq:hdiss} for large
$\lambda_k$.

\smallskip
\noindent\textit{Passage to the limit.}
As in Lemma~\ref{lem:smooth}, summing \eqref{eq:tail} yields convergence of
$U^{k,\mu}$ in $C([d,1];H^\ell)$ uniformly in $\mu$ for each $0<d<1$ and each
$\ell\ge0$. The induction in \eqref{eq:timeinduction} applies with $\nu\Delta_h$
replaced by $L_\mu$, uniformly bounded from $H^{\ell+2}$ to $H^\ell$. Each iterate
depends continuously on $\mu$ by Section~\ref{subsec:smoothmu}, so
$\mu\mapsto u^\mu$ is continuous into $C^\infty([d,1]\times\T^3)$. The bounds at
$s_k$ and at $1$ in the proof of Lemma~\ref{lem:smooth} are uniform by
\eqref{eq:peak} and \eqref{eq:tail}, proving \eqref{eq:terminal}.

Fix an integer $j\ge0$ and $0\le\alpha<1/2$. For all sufficiently large $k$,
$j\le k$ and $\alpha\le 1/2-1/(2k)$. Estimate \eqref{eq:qsubcritical} then bounds
the weighted supremum for the $k$th increment by $\gamma_k$. For each fixed $k$,
including $k=0$, we have
$\|\partial_3^j[U^k]_{\mu,\rho}(t)\|_\infty\le C_{k,j}t$
by \eqref{eq:commonzero}. Summation yields \eqref{eq:rate}. At $t=1$ the $H^{m_k}$
bounds in \eqref{eq:qsubcritical} are summable and $m_k\ge j$ for large $k$. The
finitely many lower iterates satisfy \eqref{eq:commonzero} in $H^j$, proving
\eqref{eq:endLip}.

In case (B) fix $r>2$. For all sufficiently large $k$ we have $j\le k-2$ and
$\beta_k\le r$. By \eqref{eq:qsum},
\[
 \int_0^1 h_{k,j}^r\,\frac{\dd t}{t}
 \le\|h_{k,j}\|_\infty^{r-\beta_k}
          \int_0^1 h_{k,j}^{\beta_k}\,\frac{\dd t}{t}
 \le (6\gamma_k)^r .
\]
By \eqref{eq:qsum} and the integral estimate, the sum of $h_{k,j}$ over these $k$
converges uniformly and in $L^r(\dd t/t)$, with both tail norms bounded by
$6\sum_{k\ge K}\gamma_k$ starting at index $K$. For fixed $K$ the difference
quotient of $U^{K-1,\mu}$ is $O(t)$ in $W^{j,\infty}$ by \eqref{eq:commonzero}.
Dividing by $\sqrt t$ gives an $O(\sqrt t)$ term, which tends to zero and belongs
to $L^r(\dd t/t)$. Letting $K\to\infty$ in the uniform tail bound proves
\eqref{eq:half}.

\smallskip
\noindent\textit{Continuity in $\mu$ up to the initial time.}
For each $j\ge0$ the series of vertical derivatives converges in
$L^r(0,1;L^\infty)$ for $1\le r<2$, uniformly in $\mu$, by \eqref{eq:earlyvert}
and \eqref{eq:tail}. The finite sums depend continuously on $\mu$ by
Section~\ref{subsec:smoothmu}.

Under \eqref{eq:approx}, the bounds in Lemma~\ref{lem:spacetime} give
\[
 \sum_k\sup_\mu\|v_k^\mu\|_{L^2(0,1;L^{2p})}
 \lesssim\sum_{n,j}\|a_{n,j}\|_{2p}+\sum_k\gamma_k<\infty .
\]
The product estimate in the proof of Lemma~\ref{lem:spacetime} therefore gives
uniform convergence in \eqref{eq:series}. Since the initial values are common,
\eqref{eq:uniformtrace} gives convergence in $C([0,1];X_p)$ uniformly in $\mu$. In
case \textup{(A)}, \eqref{eq:fixed} and \eqref{eq:tail} give summable bounds for
the gradients in $L^1_tL^{2p}_x$ and, by the decreasing majorant in
Lemma~\ref{lem:spacetime}, for $v_k^\mu$ in $L^{2,1}_tL^{2p}_x$. With the
symmetric tensor $S^\mu$ from Section~\ref{subsec:limittrace} we have
\begin{equation}\label{eq:viscstress}
 \partial_t u^\mu=\B\big(S^\mu(u^\mu)-u^\mu\otimes u^\mu\big).
\end{equation}
Applying \eqref{eq:viscstress} to the iterates and using the convergence of the
gradients and quadratic terms gives convergence of the time derivatives in
$L^1(0,1;X_p)$ uniformly in $\mu$. By Section~\ref{subsec:smoothmu} each iterate
depends continuously on $\mu$ in these norms. Uniform convergence yields the
continuity in Theorem~\ref{thm:family}\textup{(i)}.

For very weak solutions with $s=1$ we use case (B) with $p=2$. For $s>1$ and the
approximations \eqref{eq:slow}, the right-hand side of \eqref{eq:alltimes} tends
to zero uniformly in $\mu$. The only additional estimate needed in
Lemma~\ref{lem:verytime} is
\[
 \sup_{0\le\mu\le M}\sup_{0\le t\le t_k}
 \|(E_t^\mu-I)u_0\|_{H^{-s}}\longrightarrow0,
\]
which follows by approximation by trigonometric polynomials and contractivity on
$H^{-s}$. Thus $u^\mu(t)\to u_0$ in $H^{-s}$ uniformly for $\mu\in[0,M]$.
Combining this uniform trace with continuity in $\mu$ on each $[d,1]$, $d>0$,
proves Theorem~\ref{thm:family}\textup{(ii)} for $T=1$.

For both the weak solutions in case (B) and the very weak solutions, the estimates
on $[t_{k+1},t_k)$ in Lemma~\ref{lem:spacetime} give, for $d\ge0$ and $r>2$,
\[
 \lim_{k\to\infty}\sup_\mu\left(
 \sup_{0<t<t_k}D_{\partial_3^d u^\mu}(t)
 +\|D_{\partial_3^d u^\mu}\|_{L^r((0,t_k),\dd t/t)}\right)=0 .
\]
The triangle inequality on $(0,t_k)$ and continuity on $[t_k,1]$ give
\eqref{eq:weightcont}. This completes the proof of
Proposition~\ref{prop:construction}.\hfill$\square$

\section{Proofs of the main results}\label{sec:proofs}

\subsection{Proofs of Theorems~\ref{thm:very} and~\ref{thm:main}}\label{subsec:continuation}
Fix $M>0$. We continue the solutions in Proposition~\ref{prop:construction} past
$t=1$ with estimates uniform for $0\le\mu\le M$. This uniformity will be used in
Theorem~\ref{thm:family}.

Let $c=\widehat u_0(0)$. Choose a smooth solenoidal field $g$ of mean zero with
$\|g\|_{H^4}<\kappa_\nu/4$ and fix $0<\gamma<\kappa_\nu/4$. Apply
Proposition~\ref{prop:construction} to $u_0-c$ with background $U^{0,\mu}$ issued
from $g$. The resulting solution $v^\mu$ has mean zero. By \eqref{eq:terminal} and
the small-data estimate in Lemma~\ref{lem:small},
\[
 \|v^\mu(1)\|_{H^4}
 \le\|U^{0,\mu}(1)\|_{H^4}+\gamma
 \le\|g\|_{H^4}+\gamma<\kappa_\nu/2.
\]
Lemma~\ref{lem:small} therefore gives a global smooth continuation from
$v^\mu(1)$. The spatial derivatives of the two solutions agree at $t=1$. Applying
\eqref{eq:timeinduction} with $L_\mu$ in place of $\nu\Delta_h$ shows inductively
that all time derivatives agree there as well. Thus
$v^\mu\in C^\infty((0,\infty)\times\T^3)$.

\smallskip
\noindent\textit{Restoring the mean.}
By Galilean invariance,
\[
 u^\mu(t,x)=c+v^\mu(t,x-ct)
\]
solves \eqref{eq:family} for $t>0$. Translations are strongly continuous
isometries on $X_p$ by the stress representation \eqref{eq:space}, and on $H^{-s}$
by Fourier approximation. In the respective trace norms,
\[
 \|u^\mu(t)-u_0\|_Y
 \le\|v^\mu(t)-(u_0-c)\|_Y
       +\|u_0(\cdot-ct)-u_0\|_Y\longrightarrow0
\]
as $t\downarrow0$, with $Y=X_p$ in Proposition~\ref{prop:construction}\textup{(i)}
and $Y=H^{-s}$ in part \textup{(ii)}. The change of variables preserves
\eqref{eq:vertical} and \eqref{eq:strongB}. Indeed the constant $c$ adds at most
$\sqrt t\,|c|$ to $D_{u^\mu}$ and drops out of every derivative. Smoothness gives
the bounds on $[1,T]$. Taking $\mu=0$ in part \textup{(ii)} proves
Theorem~\ref{thm:very}.

\smallskip
\noindent\textit{The weak formulation at the initial time.}
For $u_0\in X_p$, Proposition~\ref{prop:construction}\textup{(i)} and
Lemma~\ref{lem:small} give $u^\mu\in L^2(0,T;L^{2p})$. Let $\varphi$ be a test
field as in Definition~\ref{def:weak}. Integrating \eqref{eq:family} on $[d,T]$
gives
\begin{align*}
 \ip{u^\mu(d)}{\varphi(d)}
 &+\int_d^T\!\!\int_{\T^3}u^\mu\cdot(\partial_t+L_\mu)\varphi\dd x\dd t\\
 &+\int_d^T\!\!\int_{\T^3}(u^\mu\otimes u^\mu):\nabla\varphi\dd x\dd t=0 .
\end{align*}
Continuity in $X_p$ gives $\ip{u^\mu(d)}{\varphi(d)}\to\ip{u_0}{\varphi(0)}$. The
space-time integrals converge by square integrability, so \eqref{eq:weak} holds
with $L_\mu$ in place of $\nu\Delta_h$.

In case \textup{(A)} we have $\nabla u^\mu\in L^1(0,T;L^{2p})$. Hence both tensors
in \eqref{eq:viscstress} are in $L^1(0,T;L^p)$. Integrating \eqref{eq:viscstress}
from $d$ to $t$ and letting $d\downarrow0$ gives $u^\mu\in W^{1,1}(0,T;X_p)$. The
Lorentz bound of Lemma~\ref{lem:spacetime} extends to $(0,T)$ since the mean and
the continuation on $[1,T]$ are bounded. This proves Theorem~\ref{thm:main} for
$\mu=0$ and the sufficiency in Theorem~\ref{thm:trace} for every $\mu\ge0$.

\subsection{Proof of Theorem~\ref{thm:trace}}\label{subsec:necess}
To prove necessity we estimate $u(b)-u(a)$ directly in $X_p$. The test field will
evolve by the heat equation from each endpoint towards the midpoint. We first
record a square function estimate for the dissipative derivatives
$G_\mu=(\sqrt\nu\,\partial_1,\sqrt\nu\,\partial_2,\sqrt\mu\,\partial_3)$.

\begin{lemma}\label{lem:square}
For $1<r\le2$, $f\in L^r(\T^3)$ and $T>0$,
\begin{equation}\label{eq:square}
 \|G_\mu E_t^\mu f\|_{L^2(0,T;L^r)}
 \le [r(r-1)]^{-1/2}\|f\|_r .
\end{equation}
\end{lemma}
\begin{proof}
By density we may assume that $f$ is smooth and real. For $v=E_t^\mu f$ and
$\delta>0$, differentiate $\int(v^2+\delta^2)^{r/2}$ in time. Integration by parts
and the inequality $\delta^2+(r-1)v^2\ge (r-1)(v^2+\delta^2)$ give
\[
 r(r-1)\int_0^T\!\!\int_{\T^3}(v^2+\delta^2)^{(r-2)/2}|G_\mu v|^2
 \le\int_{\T^3}(f^2+\delta^2)^{r/2} .
\]
By H\"older's inequality and contractivity on $L^r$,
\[
 \|G_\mu v\|_r^2\le
 (\|f\|_r+\delta)^{2-r}\int_{\T^3}
 (v^2+\delta^2)^{(r-2)/2}|G_\mu v|^2 .
\]
Integrating in time and letting $\delta\downarrow0$ proves \eqref{eq:square}.
\end{proof}

\begin{prop}[Time increments]\label{prop:trace}
Let $1\le p<\infty$ and $0\le\mu\le M$. Any distributional solution of
\eqref{eq:family} on $(0,T)$ in $L^2(0,T;L^{2p})$ has a unique representative in
$C([0,T];X_p)$. For $0\le a<b\le T$,
\begin{equation}\label{eq:increment}
 \begin{aligned}
 \|u(b)-u(a)\|_{X_p}
 &\lesssim_{\nu,M,p}\|u\|_{L^2(a,b;L^{2p})}
                     +\|u\|_{L^2(a,b;L^{2p})}^2 .
 \end{aligned}
\end{equation}
\end{prop}
\begin{proof}
By the $H^{-3}$ estimate in Remark~\ref{rem:mild}, $u$ has an absolutely
continuous $H^{-3}$ representative on $[0,T]$. We use its endpoint values in
integration by parts. Let $h=b-a$. For any smooth solenoidal field $\phi$ test the
equation on $[a,b]$ with
\[
 \psi(a+s)=E_{\min(s,h-s)}^\mu\phi,\qquad 0\le s\le h .
\]
Since $\psi(a)=\psi(b)=\phi$, the endpoint term is $\ip{u(b)-u(a)}{\phi}$. The
boundary terms from the two half intervals cancel at $s=h/2$, and
\[
 (\partial_s+L_\mu)\psi(a+s)=
 \begin{cases}
 2 L_\mu E_s^\mu\phi,&0<s<h/2,\\
 0,&h/2<s<h.
 \end{cases}
\]
By self-adjointness of $E_s^\mu$ and commutation with $\B$, we obtain the
following identity against solenoidal tests. Since both sides are solenoidal, it
holds in $\D'(\T^3)$,
\begin{equation}\label{eq:trace}
 \begin{aligned}
 u(b)-u(a)
 &=2\int_0^{h/2}L_\mu E_s^\mu u(a+s)\dd s\\
 &\quad-\B\int_0^h E_{\min(s,h-s)}^\mu(u\otimes u)(a+s)\dd s .
 \end{aligned}
\end{equation}
The quadratic term in \eqref{eq:trace} has $X_p$ norm at most
$\int_a^b\|u(t)\|_{2p}^2\dd t$, by \eqref{eq:space}, symmetry of $u\otimes u$ and
contractivity of $E_t^\mu$ on $L^p$. For the linear term take $r=(2p)'\in(1,2]$.
Since $L_\mu=G_\mu\cdot G_\mu$, applying \eqref{eq:square} to the components of
$G_\mu\varphi$ for any smooth vector field $\varphi$ gives
\[
 \|L_\mu E_s^\mu\varphi\|_{L^2(0,h/2;L^r)}
 \lesssim_r\|G_\mu\varphi\|_r
 \lesssim_{r,\nu,M}\|\nabla\varphi\|_r .
\]
By duality,
\[
 \left\|\int_0^{h/2}L_\mu E_s^\mu u(a+s)\dd s\right\|_{W^{-1,2p}}
 \lesssim_{\nu,M,p}\|u\|_{L^2(a,b;L^{2p})}.
\]
The linear term has zero mean and is solenoidal. The right inverse
\eqref{eq:inverse} yields a symmetric stress in $L^{2p}\subset L^p$. Together with
the quadratic bound this proves \eqref{eq:increment}, including the endpoint
$p=1$.

For almost every $t$ we have $u(t)\in L^{2p}\subset W^{-1,2p}$, so $u(t)\in X_p$
by \eqref{eq:inverse} applied to its mean-free part. Fix one such time as an
endpoint in \eqref{eq:trace}. Since the increment belongs to $X_p$, the same holds
for $u(t)$ at every $t\in[0,T]$. Estimate \eqref{eq:increment} and the absolute
continuity of the integral of $\|u\|_{2p}^2$ give continuity in $X_p$. Two
continuous representatives agreeing almost everywhere coincide. For a weak
solution, \eqref{eq:weak} with $L_\mu$ in place of $\nu\Delta_h$ identifies $u(0)$
with $u_0$.

Squaring \eqref{eq:increment} on each interval of a partition $0=t_0<\dots<t_N=T$
and summing gives
\[
 \sum_{i=1}^N\|u(t_i)-u(t_{i-1})\|_{X_p}^2
 \lesssim_{\nu,M,p}\|u\|_{L^2_tL^{2p}_x}^2+\|u\|_{L^2_tL^{2p}_x}^4 .
\]
This proves finite $2$-variation and completes the proof of Theorem~\ref{thm:trace}.
\end{proof}

\subsubsection{Optimality of the space and time exponents}\label{subsec:sharp}
Two shears give the sharp exponents. In the first, the singularity of the vertical
profile determines the largest admissible spatial exponent. In the second,
horizontal diffusion determines the variation in time.
\begin{cor}[Optimality of the spatial exponent]\label{cor:sharp}
For every $1\le p<\infty$ there is a datum in $X_p$ for which no local weak
solution belongs to $L^2(0,T;L^q)$ for any $q>2p$.
\end{cor}
\begin{proof}
Write $z=x_3$ and on $(-\pi,\pi]$ take
\[
 h(z)=\begin{cases}
 |z|^{-1/p}(\log(e/|z|))^{-2/p},&0<|z|<1/2,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The substitution $y=\log(e/|z|)$ gives $h\in L^p$ and $h\notin L^r$ for every
$r>p$. With $S_{13}=S_{31}=h$ and all other entries zero,
$u_0=e_1\partial_3h=\B S\in X_p$. Suppose a weak solution belongs to
$L^2(0,T;L^q)$ for some $q>2p$. Choose a finite $r$ with $p<r<q/2$. By
Proposition~\ref{prop:trace} at exponent $r$ and the zero mean of $u_0$, we have
$u_0=\B S$ for some $S\in L^r$. The Leray projection preserves the first component
on modes $(0,0,k_3)$. Horizontal averaging of this component therefore gives
\[
 \partial_3 h=\partial_3[S_{13}]_h
 \quad\text{in }\D'(\T).
\]
Thus $h-[S_{13}]_h$ is constant, which would imply $h\in L^r$. The argument also
covers $q=\infty$.
\end{proof}

\begin{example}[Sharp variation exponent]\label{ex:variation}
For every $1\le p<\infty$ there is a weak solution with infinite $r$-variation in
$X_p$ for all $1\le r<2$. Let
\[
 d_j=\frac{1}{\sqrt j\log(j+1)},\qquad
 u(t,x)=e_1\sum_{j\ge1}2^jd_j e^{-\nu4^jt}\sin(2^jx_2).
\]
This is a smooth solution for $t>0$ since the transport vanishes. Its
$L^2(0,\infty;L^\infty)$ norm squared is at most
\[
 \frac1\nu\sum_{i,j\ge1}\frac{2^{i+j}}{4^i+4^j}d_id_j
 \le \frac1\nu\sum_{i,j\ge1}2^{-|i-j|}d_id_j
 \le C_\nu\sum_j d_j^2<\infty ,
\]
by $2d_id_j\le d_i^2+d_j^2$. Termwise convergence against smooth tests gives the
trace $u_0=e_1\sum_{j\ge1}2^jd_j\sin(2^jx_2)$ in $\D'$.
Proposition~\ref{prop:trace} identifies $u_0$ with the value at zero of the
continuous representative. Integrating by parts as in
Section~\ref{subsec:continuation} gives \eqref{eq:weak}.

For $k\ne0$, \eqref{eq:space} implies $|\widehat f(k)|\le |k|\|f\|_{X_p}$. Taking
$k=2^je_2$ gives
\[
 \|u(2\cdot4^{-j})-u(4^{-j})\|_{X_p}
 \ge \tfrac12(e^{-\nu}-e^{-2\nu})d_j .
\]
The intervals $[4^{-j},2\cdot4^{-j}]$ are disjoint. Taking partitions containing
their endpoints for finitely many $j$ proves infinite $r$-variation for
$1\le r<2$, since $\sum_j d_j^r=\infty$. In particular, absolute continuity in
\eqref{eq:strongA} fails for some weak solutions in $L^2_tL^{2p}_x$.
\end{example}

For the vertical shear in Example~\ref{ex:shear}, the point mass in the trace also
precludes the endpoint time exponent in \eqref{eq:vertical}.

\needspace{8\baselineskip}
\begin{prop}[Two endpoint obstructions]\label{prop:obstructions}
For the datum of Example~\ref{ex:shear} and any $\mu\ge0$, no local weak solution
of \eqref{eq:family} belongs to $L^2(0,T;L^\infty_{x_3}L^2_{x_h})$. In particular
neither $u\in L^2(0,T;L^\infty)$ nor $\partial_3^j u\in L^2(0,T;L^2)$ for any
integer $j\ge1$ is possible. Thus the threshold $2$ in \eqref{eq:vertical} is
sharp for every $j\ge0$.
\end{prop}
\begin{proof}
Write $z=x_3$ and suppose $u\in L^2_tL^\infty_zL^2_{x_h}$. Then
$[u_1]_h\in L^2_tL^\infty_z$ and $[u_1u_3]_h\in L^1_tL^\infty_z$ by
Cauchy--Schwarz in $x_h$. Testing the first component of \eqref{eq:family} against
a smooth function $\phi(z)$ eliminates the pressure and horizontal diffusion. With
the trace in Example~\ref{ex:shear} we obtain
\[
 \begin{aligned}
 \ip{[u_1(t)]_h}{\phi}
 &=\phi(0)-\int_\T\phi\dd z\\
 &\quad+\int_0^t\!\!\int_\T
    \big(\mu [u_1]_h\phi''+[u_1u_3]_h\phi'\big)\dd z\dd s .
 \end{aligned}
\]
This identity holds at every time for the representative in
Proposition~\ref{prop:trace}. Choose $\chi\in C_c^\infty((-1,1))$ with
$\chi(0)=1$. For small $t>0$ take $\phi(z)=\chi(z/\sqrt t)$ on $(-\pi,\pi)$ and
extend periodically. The pairing differs from one by at most
\[
 C_{\chi,\mu}\big(\sqrt t+\|u\|_{L^2(0,t;L^\infty_zL^2_{x_h})}
                   +\|u\|_{L^2(0,t;L^\infty_zL^2_{x_h})}^2\big)=o(1),
\]
since $\|\phi''\|_1=O(t^{-1/2})$ and $\|\phi'\|_1=O(1)$. On the other hand,
\[
 \tfrac12\le|\ip{[u_1(t)]_h}{\phi}|
 \le C_\chi\sqrt t\,\|u(t)\|_{L^\infty_zL^2_{x_h}}
\]
for almost every sufficiently small $t$. Squaring and integrating gives a
contradiction. For $j\ge1$, the inclusion
$H^1(\T_z;L^2_{x_h})\hookrightarrow L^\infty_z L^2_{x_h}$ and $|k_3|\le |k_3|^j$
exclude $\partial_3^j u\in L^2_tL^2_x$. The case $j=0$ in \eqref{eq:vertical}
follows from $L^\infty\subset L^\infty_zL^2_{x_h}$.
\end{proof}

\subsubsection{Incompatibility of the two alternatives}
The hypotheses \eqref{eq:strongA} and \eqref{eq:strongB} concern two choices of
solution in Theorem~\ref{thm:main}. Imposing both on one solution restricts the
initial trace.

\begin{prop}[Incompatibility for general data]\label{prop:incompatible}
Let $1\le p<\infty$ and let $u$ be a weak solution of \eqref{eq:family} smooth for $t>0$. If
\[
 \nabla u\in L^1(0,T;L^{2p}),\qquad M=\sup_{0<t<T}\sqrt t\,\|u(t)\|_\infty<\infty ,
\]
then $u_0\in X_{2p}$. In particular no solution for the datum constructed in
Corollary~\ref{cor:sharp} satisfies both \eqref{eq:strongA} and
\eqref{eq:strongB}.
\end{prop}
\begin{proof}
After reducing $T$ we may assume smoothness up to $T$. The heat kernel of
$E_t^\mu$ is the periodized product of Gaussians with variances $2t(\nu,\nu,\mu)$,
with a point mass in the third variable when $\mu=0$. Its first absolute moment is
$O_{\nu,\mu}(\sqrt t)$, whence
\[
 \|(I-E_t^\mu)u(t)\|_{2p}
 \lesssim_{\nu,\mu}\sqrt t\,\|\nabla u(t)\|_{2p}
\]
For $0<t<T/2$, apply \eqref{eq:mild} on $[t,2t]$ to estimate $E_t^\mu u(t)$. Since
$\B(u\otimes u)=\PP[(u\cdot\nabla)u]$ and $\PP$ is bounded on $L^{2p}$, the
triangle inequality gives
\begin{align*}
 \|u(t)\|_{2p}&\le\|u(2t)\|_{2p}+C\sqrt t\,\|\nabla u(t)\|_{2p}\\
 &\quad+CM\int_t^{2t}s^{-1/2}\|\nabla u(s)\|_{2p}\dd s .
\end{align*}
Integrate against $t^{-1/2}$ over $(\delta,T/2)$. In the term containing $u(2t)$
the substitution $s=2t$ gives the factor $2^{-1/2}$. In the nonlinear term reverse
the order of integration and use $\int_{s/2}^s t^{-1/2}\dd t\le2\sqrt s$. Hence
\begin{align*}
 &(1-2^{-1/2})\int_\delta^T t^{-1/2}\|u(t)\|_{2p}\dd t\\
 &\qquad\le \int_{T/2}^T t^{-1/2}\|u(t)\|_{2p}\dd t
       +C(1+M)\|\nabla u\|_{L^1_tL^{2p}_x}.
\end{align*}
Letting $\delta\downarrow0$ and using the bound on $\sqrt t\,\|u(t)\|_\infty$, we obtain
$\int_0^T\|u\otimes u\|_{2p}\dd t\le M\int_0^T t^{-1/2}\|u(t)\|_{2p}\dd t<\infty$.
Since $\nabla u\in L^1_tL^{2p}_x$ also gives $S^\mu(u)\in L^1_tL^{2p}_x$,
integration of \eqref{eq:viscstress} down to the prescribed trace gives
\[
 u_0=u(T)+\B\int_0^T\big(u\otimes u-S^\mu(u)\big)\dd t\in X_{2p}.
\]
For the shear $e_1\partial_3 h$ in Corollary~\ref{cor:sharp}, membership in
$X_{2p}$ would imply $h\in L^{2p}$ by horizontal averaging, a contradiction.
\end{proof}

\begin{cor}\label{cor:both}
If a weak solution in Theorem~\ref{thm:main} satisfies both \eqref{eq:strongA} and
\eqref{eq:strongB}, then for every $0<T<\infty$, integer $j\ge0$ and
$1\le R<\infty$,
\[
 \partial_3^j u\in L^2(0,T;L^{2R}),\qquad
 \partial_3^j u_0\in X_R .
\]
In particular, $[u_0]_h\in C^\infty(\T)$.
\end{cor}
\begin{proof}
The Hardy--Littlewood rearrangement inequality and \eqref{eq:strongA} give
\[
 \int_0^T\sqrt t\,\|u(t)\|_{2p}\,\frac{\dd t}{t}
 \le\|u\|_{L^{2,1}_t L^{2p}_x}.
\]
For $j\ge1$ the one-dimensional Gagliardo--Nirenberg inequality in $x_3$, followed
by integration in $x_h$, gives
\[
 \|\partial_3^j u\|_{4p}^2
 \le C_{j,p}\|u\|_{2p}
       \big(\|\partial_3^{2j}u\|_\infty+\|u\|_\infty\big).
\]
Indeed, let $p_i=4jp/(2j-i)$ for $0\le i<2j$ and $p_{2j}=\infty$. For a smooth
periodic scalar function $f$, integration by parts and H\"older's inequality give
\[
 \|f^{(i)}\|_{p_i}^2
 \le (p_i-1)\|f^{(i-1)}\|_{p_{i-1}}\|f^{(i+1)}\|_{p_{i+1}},
 \qquad 1\le i<2j .
\]
Iteration gives $\|f^{(j)}\|_{4p}^2\le C_{j,p}\|f\|_{2p}\|f^{(2j)}\|_\infty$. For
$j=0$ we use $\|u\|_{4p}^2\le\|u\|_{2p}\|u\|_\infty$.

Interpolating between $L^{4p}$ and $L^\infty$ and using \eqref{eq:weighted}, we obtain for $b>2$
\[
 \sqrt t\,\|\partial_3^j u(t)\|_{2pb}
 \le C_{j,p}\big(\sqrt t\,\|u(t)\|_{2p}\big)^{1/b}
 \left(\sum_{i\in\{0,j,2j\}}D_{\partial_3^i u}(t)\right)^{1-1/b}.
\]
Square and integrate against $\dd t/t$. H\"older's inequality with exponents $b/2$
and $b/(b-2)$ reduces the first factor to the rearrangement bound and the second
to \eqref{eq:strongB} at exponent $2(b-1)/(b-2)>2$. Taking $pb\ge R$ gives
$\partial_3^j u\in L^2_tL^{2R}_x$.

By Leibniz' rule, $\partial_3^j(u\otimes u)\in L^1_tL^R_x$. Differentiate
\eqref{eq:trace} $j$ times in $x_3$, with $a=0$ and $b=t_*\in(0,T)$. Applying
\eqref{eq:square} by duality as in Proposition~\ref{prop:trace}, now to the
integral containing $\partial_3^j u$, puts the linear term in the solenoidal
subspace of $W^{-1,2R}$, hence in $X_{2R}\subset X_R$. The quadratic term is $\B$
applied to a symmetric $L^R$ tensor. Since $u(t_*)$ is smooth,
$\partial_3^j u_0\in X_R$. For $R=2$ it follows that every vertical derivative of
$[u_0]_h$ lies in $H^{-1}(\T)$, whence $[u_0]_h\in C^\infty(\T)$.
\end{proof}

For instance $u_0=e_1\operatorname{sgn}(\sin x_3)$ has a bounded periodic
primitive in $x_3$. The stress representation of Example~\ref{ex:shear} gives
$u_0\in X_R$ for every finite $R\ge1$. Its horizontal average has jumps, so
Corollary~\ref{cor:both} separates the two alternatives of Theorem~\ref{thm:main}
even for this bounded datum.

\subsection{Proofs of Corollary~\ref{cor:many} and Theorem~\ref{thm:family}}\label{subsec:multiplicity}
\noindent\textit{Continuity and rates.}
On $[0,1]$, Proposition~\ref{prop:construction} gives the asserted continuity and
\eqref{eq:rate} for the three families in Section~\ref{subsec:continuation}. It
gives \eqref{eq:weightcont} and \eqref{eq:half} for the weak solutions in case
\textup{(B)} and the very weak solutions.

For $T>1$, use \eqref{eq:endLip} as the initial bound at $t=1$ in the difference
quotient equation \eqref{eq:diff} with $D=\nabla$. The estimates of
Section~\ref{subsec:smoothmu} bound the difference quotients in $C([1,T];H^m)$ for
every $m$, uniformly in $\mu,\rho$. In particular $\omega_j$ is bounded on
$[1,T]$. The common Galilean translation preserves the spatial norms of the
differences at each time. For the time derivatives in case \textup{(A)}, apply
\eqref{eq:viscstress} to the translated solutions. Continuity of
$\mu\mapsto\partial_3^2u^\mu$ in $L^r_tL^\infty_x$ gives
$\mu\partial_3^2u^\mu\to0$ in $L^r(0,T;L^\infty)$ for $1\le r<2$.

\smallskip
\noindent\textit{Energy near the initial time.}
For $0<t<t'$ the energy equality reads
\begin{equation}\label{eq:positiveenergy}
 \begin{aligned}
 \|u^\mu(t)\|_2^2&=\|u^\mu(t')\|_2^2\\
 &\quad+2\int_t^{t'}\big(\nu\|\nabla_hu^\mu\|_2^2+
                  \mu\|\partial_3u^\mu\|_2^2\big)\dd r .
 \end{aligned}
\end{equation}
The lower bound along $s_k\downarrow0$ in \eqref{eq:terminal} persists after
restoring the mean, by orthogonality to constants. By \eqref{eq:positiveenergy},
$\|u^\mu(t)\|_2\ge\|u^\mu(s_k)\|_2$ for $0<t\le s_k$. Hence
$\|u^\mu(t)\|_2\to\infty$ uniformly in $\mu$ as $t\downarrow0$. For the weak
solutions, the same monotonicity gives
\[
 t\|u^\mu(t)\|_2^2\le\int_0^t\|u^\mu(r)\|_2^2\dd r\longrightarrow0
\]
by square integrability. For the very weak solutions the limit follows from
$t\|u^\mu(t)\|_2^2\le D_{u^\mu}(t)^2$ and \eqref{eq:strongB}.

In fact $\int_0^T\|\nabla_hu^\mu\|_2^2\dd t=\infty$ even when $\mu>0$. The
conditions $2s_{k+1}<t_{k+1}$ in Section~\ref{subsec:common} and $t_{k+1}<s_k$ in
\eqref{eq:peak} make the intervals $[s_k,2s_k]$ in \eqref{eq:hdiss} disjoint. For
$\ell>k$ we have $t_\ell<s_k$, so \eqref{eq:tail} gives
\[
 \sum_{\ell>k}\|\nabla_h v_\ell^\mu\|_{L^2(s_k,2s_k;L^2)}
 \le C\sum_{\ell>k}\gamma_\ell\longrightarrow0 .
\]
By \eqref{eq:hdiss} the $L^2$ norm of $\nabla_h U^{k,\mu}$ on
$[s_k,2s_k]\times\T^3$ exceeds two. Subtracting the tail gives a lower bound of
one for the corresponding norm of $\nabla_h u^\mu$ for large $k$. Summation over
$k$ proves divergence. For $\mu=0$ the solutions therefore lie outside the energy
class of Ye, Wei and Wang \cite[Definition 2.1, (2.17)]{YWW}.

\smallskip
\noindent\textit{Separation at time one.}
For $j\ge1$ take $g_j=\alpha2^{-j}e_1\sin x_3$, where $\alpha>0$ is small enough
that $\|g_j\|_{H^4}<\kappa_\nu/4$. The corresponding background is
$e^{-\mu t}g_j$. Apply Proposition~\ref{prop:construction} with $g=g_j$ and
$0<\gamma_j<e^{-M}\|g_j\|_{H^4}/8$. For $i<j$ we have
\[
 \|e^{-\mu}g_i-e^{-\mu}g_j\|_{H^4}
 \ge \tfrac12 e^{-M}\|g_i\|_{H^4}>\gamma_i+\gamma_j .
\]
By \eqref{eq:terminal} the two solutions differ at $t=1$ for every $\mu$. The
common Galilean transformation preserves distinctness. This proves
Theorem~\ref{thm:family} and, upon taking $\mu=0$, Corollary~\ref{cor:many}.

\subsubsection{Sharpness of the convergence rate}
The obstruction in Proposition~\ref{prop:obstructions} also limits the rate at
which two solutions with the same initial trace can approach one another as
$t\downarrow0$.

\needspace{10\baselineskip}
\begin{prop}[Sharpness of the viscosity estimates]\label{prop:rateobstruction}
Let $u$ and $v$ be weak solutions of \eqref{eq:ns} and \eqref{eq:family},
respectively, with the datum of Example~\ref{ex:shear} and with $\mu>0$ fixed in
the second equation. Suppose both solutions are smooth for $0<t<T$. Then
\begin{equation}\label{eq:ratefail}
 \int_0^{T'}\|v(t)-u(t)\|_\infty^2\,\frac{\dd t}{t^2}=\infty
 \qquad(0<T'<T).
\end{equation}
If in addition $u\in L^{2,1}(0,T;L^2)$, then
\[
 \limsup_{t\downarrow0}t^{-1/2}\|v(t)-u(t)\|_\infty=\infty .
\]
\end{prop}
\begin{proof}
For the difference quotient $z=(v-u)/\mu$ the quadratic stress is
$Q=z\otimes v+u\otimes z$. Subtracting the equations gives
\begin{equation}\label{eq:zdiff}
 \partial_tz-\nu\Delta_h z+\B Q=\partial_3^2v .
\end{equation}
If either conclusion fails, we shall deduce $\Lambda_3^{2/3}v\in L^2_{t,x}$ near
zero, where $\Lambda_3=|\partial_3|$. Since $2/3>1/2$, the one-dimensional Sobolev
embedding would then give $v\in L^2_tL^\infty_{x_3}L^2_{x_h}$, contrary to
Proposition~\ref{prop:obstructions}.

\smallskip
\noindent\textit{Estimates on dyadic time intervals.}

For $a=2^{-n}$ with $4a<\min(1,T)$, put $I_a=(a/2,4a)$ and set
\[
 E_a=\sqrt a\,(\|u(a/2)\|_2+\|v(a/2)\|_2),\qquad
 \eta_a=a^{-1}\|z\|_{L^2(I_a;L^\infty)}.
\]
The energy equality \eqref{eq:positiveenergy} for $u$ and $v$, with $\mu>0$ for $v$, gives
\begin{equation}\label{eq:dyadicenergy}
 \sup_{I_a}(\|u(t)\|_2+\|v(t)\|_2)
 +\|\nabla v\|_{L^2(I_a\times\T^3)}
 \le C a^{-1/2} E_a .
\end{equation}
Here and below the constants may depend on $\nu$ and $\mu$. By monotonicity,
$a\|u(a/2)\|_2^2\le4\int_{a/4}^{a/2}\|u(t)\|_2^2\dd t$, and likewise for $v$. Thus $(E_a)\in\ell^2$.

If the integral in \eqref{eq:ratefail} is finite for some $T'$, then
$(\eta_a)\in\ell^2$ since $t\simeq a$ on $I_a$ and the intervals have bounded
overlap.
Suppose instead that $u\in L^{2,1}_tL^2_x$ and $\|v(t)-u(t)\|_\infty=O(\sqrt t)$.
Then $(\eta_a)$ is bounded and $v\in L^{2,1}_tL^2_x$ near zero. In this case
$(E_a)\in\ell^1$, since
\[
 \sqrt a\,\|u(a/2)\|_2
 \lesssim\int_{a/4}^{a/2} t^{-1/2}\|u(t)\|_2\dd t
\]
with the same estimate for $v$. Indeed, each $L^2$ norm is nonincreasing in time
by \eqref{eq:positiveenergy}, so it coincides with its decreasing rearrangement on
every initial interval.

\smallskip
\noindent\textit{Choice of the vertical cutoff.}
Let $P_N$ project onto $1\le|k_3|\le N$ and set $R_N=\Lambda_3^{-2/3}P_N$, with
symbol zero at $k_3=0$. The identity
\[
 \ip{-\partial_3^2v}{R_N v}=\|\Lambda_3^{2/3}P_N v\|_2^2
\]
determines the multiplier for the low vertical frequencies.

For $|k_3|>N$, \eqref{eq:dyadicenergy} bounds the squared $L^2(I_a\times\T^3)$
norm of the corresponding part of $\Lambda_3^{2/3}v$ by $C a^{-1}N^{-2/3} E_a^2$.
For $1\le |k_3|\le N$, the pairing of $z$ with $R_N\partial_3^2v$ on $I_a$ is
bounded by $C a^{1/2}N^{1/3}\eta_a E_a$ by \eqref{eq:cutmult} below. We choose
$N=\lfloor a^{-3/2}\rfloor$ to keep both coefficients bounded.

The vertical convolution kernel of $R_N$ is bounded in $L^2(\T)$ uniformly in $N$
since $\sum_{n\ge1}n^{-4/3}<\infty$. Thus $R_N$ acts boundedly on $L^\infty$,
uniformly in $N$. Plancherel's identity also gives
\begin{equation}\label{eq:cutmult}
 \|\partial_3 R_N^2 f\|_2\le\|f\|_2,\qquad
 \|R_N\partial_3^2 f\|_2\le N^{1/3}\|\partial_3 f\|_2 .
\end{equation}
Choose $0\le\chi\le1$ in $C_c^\infty((1/2,4))$ with $\chi=1$ on $[1,2]$ and set
$\chi_a(t)=\chi(t/a)$. In the rest of this proof $L^2_{t,x}$ denotes
$L^2(I_a\times\T^3)$.
\smallskip
\noindent\textit{The two energy estimates.}
Testing \eqref{eq:zdiff} against $\chi_a^2R_N v$ produces a term involving
$\nabla_h R_N z$. To estimate it, first test against $\chi_a^2 R_N^2 z$. We obtain
\begin{align*}
  \nu\|\chi_a\nabla_hR_Nz\|_{L^2_{t,x}}^2
  &=\tfrac12\int_{I_a}(\chi_a^2)'\|R_N z\|_2^2\dd t\\
  &\quad+\int_{I_a}\chi_a^2\ip{Q}{\nabla R_N^2 z}\dd t\\
 &\quad-\int_{I_a}\chi_a^2\ip{\Lambda_3^{2/3}P_N v}{z}\dd t .
\end{align*}
By \eqref{eq:dyadicenergy} and \eqref{eq:cutmult},
\begin{align*}
 \|Q\|_{L^2_{t,x}}&\le C\sqrt a\,\eta_a E_a,\\
 \|\chi_a\nabla R_N^2 z\|_{L^2_{t,x}}
 &\le\|\chi_a\nabla_h R_N z\|_{L^2_{t,x}}+a\eta_a .
\end{align*}
Since $|(\chi_a^2)'|\le C/a$, the time cutoff contributes at most $Ca\eta_a^2$.
The pairing with $\Lambda_3^{2/3}P_N v$ is bounded by
$a\eta_a\|\chi_a\Lambda_3^{2/3}P_N v\|_{L^2_{t,x}}$. Using boundedness of $(E_a)$
and Young's inequality in the stress term, then dividing by $a$, gives
\begin{equation}\label{eq:Btest}
 a^{-1}\|\chi_a\nabla_hR_Nz\|_{L^2_{t,x}}^2
 \le C\big(\eta_a^2+\eta_a\|\chi_a\Lambda_3^{2/3}P_N v\|_{L^2_{t,x}}\big).
\end{equation}

Next test \eqref{eq:zdiff} with $\chi_a^2R_N v$. Integrating by parts in time and
using the equation for $v$, we obtain
\begin{align*}
  \|\chi_a\Lambda_3^{2/3}P_N v\|_{L^2_{t,x}}^2
  &=\int_{I_a}(\chi_a^2)'\ip{z}{R_N v}\dd t\\
  &\quad-2\nu\int_{I_a}\chi_a^2\ip{\nabla_h R_N z}{\nabla_h v}\dd t\\
 &\quad+\mu\int_{I_a}\chi_a^2\ip{z}{R_N\partial_3^2v}\dd t\\
 &\quad+\int_{I_a}\chi_a^2\ip{Q}{\nabla R_N v}\dd t\\
 &\quad-\int_{I_a}\chi_a^2\ip{R_N z}{(v\cdot\nabla)v}\dd t .
\end{align*}
Since $\|z\|_{L^2_{t,x}}\le a\eta_a$ and
$\|v\|_{L^2_{t,x}}\le C E_a$, the time cutoff contributes at most
$C\eta_a E_a$. By \eqref{eq:dyadicenergy}, the horizontal
diffusion term is bounded by
\[
 2\nu\|\chi_a\nabla_h R_N z\|_{L^2_{t,x}}
      \|\chi_a\nabla_h v\|_{L^2_{t,x}}
 \le C a^{-1/2} E_a\|\chi_a\nabla_h R_N z\|_{L^2_{t,x}} .
\]
For the vertical diffusion term, \eqref{eq:cutmult} gives the bound
\[
 C a\eta_a N^{1/3} a^{-1/2}E_a\le C\eta_a E_a .
\]
The stress term is bounded by $C\eta_a E_a^2$ by the estimate for $Q$ and
\eqref{eq:dyadicenergy}. The $L^\infty$ bound for $R_N$ controls the transport
term by
\[
 C\|z\|_{L^2(I_a;L^\infty)}
    \sup_{I_a}\|v(t)\|_2\,\|\nabla v\|_{L^2_{t,x}}
 \le C\eta_a E_a^2 .
\]
Since $(E_a)$ is bounded, \eqref{eq:Btest} yields
\[
 \|\chi_a\Lambda_3^{2/3}P_N v\|_{L^2_{t,x}}^2
 \le C E_a\big(\eta_a+\eta_a^{1/2}
          \|\chi_a\Lambda_3^{2/3}P_N v\|_{L^2_{t,x}}^{1/2}\big).
\]
Applying Young's inequality with exponents $4$ and $4/3$ to the second term gives
\[
 \|\chi_a\Lambda_3^{2/3}P_N v\|_{L^2_{t,x}}^2
 \le C\big(\eta_a E_a+\eta_a^{2/3}E_a^{4/3}\big).
\]
\smallskip
\noindent\textit{Summation in time.}
For $|k_3|>N$ the high-frequency estimate follows from
$|k_3|^{4/3}\le N^{-2/3}|k_3|^2$ and \eqref{eq:dyadicenergy}. Since
$N^{-2/3}\lesssim a$ and $\chi_a=1$ on $[a,2a]$, adding the two frequency ranges
yields
\[
 \int_a^{2a}\|\Lambda_3^{2/3}v(t)\|_2^2\dd t
 \le C\big(E_a^2+\eta_a E_a+\eta_a^{2/3}E_a^{4/3}\big).
\]
If $(E_a),(\eta_a)\in\ell^2$, the right-hand side is summable by H\"older's
inequality, with exponents $3$ and $3/2$ for the last product. If $(E_a)\in\ell^1$
and $(\eta_a)\in\ell^\infty$, summability follows from
$\ell^1\subset\ell^{4/3}\cap\ell^2$. Summing over all sufficiently small dyadic
$a$ gives $\Lambda_3^{2/3}v\in L^2$ in space-time near zero. Since
$v\in L^2((0,T)\times\T^3)$ and
\[
 L^2_{x_h}H^{2/3}_{x_3}\hookrightarrow
 L^2_{x_h}L^\infty_{x_3}\hookrightarrow L^\infty_{x_3}L^2_{x_h},
\]
we obtain $v\in L^2_tL^\infty_{x_3}L^2_{x_h}$ on an initial interval,
contradicting Proposition~\ref{prop:obstructions}.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:mixed} and~\ref{thm:triebel}}\label{sec:spaces}
By Theorem~\ref{thm:trace}, it suffices to determine when the solenoidal subspaces
of the Besov and Triebel--Lizorkin spaces embed into $X_p$. In the mixed Besov
case, the horizontal axis, the vertical axis and the diagonal in the plane of
dyadic indices $(j,k)$ give the three conditions in \eqref{eq:region}.

\subsubsection{Sufficiency in Theorem~\ref{thm:mixed}}
Let $f$ be a divergence-free element of $B^{a,b}_{r,q,\mathrm{mix}}$ or
$B^\sigma_{r,q}$. We set the symbol of $\mathcal R$ in \eqref{eq:inverse} equal to
zero at the origin. Since
\[
 f=\widehat f(0)+\B\mathcal R f,
\]
it suffices to show that $\mathcal R f\in L^p$ under \eqref{eq:region} in the
mixed case and \eqref{eq:isoB} in the isotropic case.

On the block $\Delta_{jk}$, the gain from $\mathcal R$ is determined by the larger
of the horizontal and vertical frequencies. For $m=\max(j,k)$,
\begin{equation}\label{eq:block}
 \|\mathcal R\Delta_{jk} f\|_r\le C2^{-m}\|\Delta_{jk} f\|_r,
 \qquad 1\le r\le\infty.
\end{equation}
Indeed, for $m>0$ the Fourier support of $\Delta_{jk}f$ lies in an annulus
$|\xi|\simeq 2^m$. We multiply the symbol of $2^m\mathcal R$ by a smooth cutoff
equal to one on this annulus and supported in a slightly larger one. By
homogeneity the kernel is the periodization of a dilation of a fixed Schwartz
function, so its $L^1$ norm is uniformly bounded. For $m=0$ only finitely many
frequencies occur. The same estimate holds for $\Delta_j f$ with $m=j$.

We first estimate finite sums of $\mathcal R\Delta_{jk} f$. We treat $r\ge p$ and
$r<p$ separately, since the two ranges give different summability exponents in
\eqref{eq:shift}.

\smallskip\noindent\emph{Summation for $r\ge p$.}
When $p\le r\le2$, we have
\begin{equation}\label{eq:synlow}
 \Big\|\sum_{j,k}\mathcal R\Delta_{jk} f\Big\|_r\le C_r
 \Big(\sum_{j,k}\|\mathcal R\Delta_{jk} f\|_r^r\Big)^{1/r}.
\end{equation}
To prove \eqref{eq:synlow}, choose smooth dyadic cutoffs $\Psi_j^h$ and $\Psi_k^v$
equal to one on the supports of the multipliers of $\Delta_j^h$ and $\Delta_k^v$,
respectively. The operator
\[
 (g_{jk})\longmapsto\sum_{j,k}\Psi_j^h\Psi_k^v g_{jk}
\]
maps $\ell^1(L^1)$ to $L^1$ by the uniform kernel bounds and $\ell^2(L^2)$ to
$L^2$ by Parseval's identity and bounded overlap of the supports. Interpolate and
take $g_{jk}=\mathcal R\Delta_{jk} f$ to obtain \eqref{eq:synlow}.

When $r\ge2$, set $t=\max(2,p)\le r$. We claim that
\begin{equation}\label{eq:synhigh}
 \Big\|\sum_{j,k}\mathcal R\Delta_{jk} f\Big\|_t
 \le C_t\Big(\sum_{j,k}\|\mathcal R\Delta_{jk} f\|_t^2\Big)^{1/2}.
\end{equation}
By duality it suffices to estimate the cutoffs in $L^s$ for $s=t'\in(1,2]$. For
$y=x_h$ or $y=x_3$, we first prove
\[
 \sum_{j\ge0}\|\Psi_j^y\phi\|_s^2\le C_s\|\phi\|_s^2,
\]
where $\Psi_j^y$ denotes the corresponding horizontal or vertical cutoff. For
$j\ge1$ and $2^{-2j}\le v\le 2^{1-2j}$ we have
\[
 \|\Psi_j^y\phi\|_s
 \le C2^{-j}\|\nabla_y e^{v\Delta_y}\phi\|_s .
\]
Indeed, to recover $\Psi_j^y\phi$ from $2^{-j}\nabla_y e^{v\Delta_y}\phi$ we use
the multiplier with rescaled symbol
\[
 -i\xi|\xi|^{-2}\Psi^y(\xi)e^{v2^{2j}|\xi|^2},
\]
where $\Psi^y$ is the fixed annular cutoff. Its kernel has uniformly bounded $L^1$
norm since $1\le v2^{2j}\le2$. Squaring the estimate for $\|\Psi_j^y\phi\|_s$,
averaging over $[2^{-2j},2^{1-2j}]$ and summing over these disjoint intervals
gives
\[
 \sum_{j\ge1}\|\Psi_j^y\phi\|_s^2
 \le C\int_0^1\|\nabla_y e^{v\Delta_y}\phi\|_s^2\dd v
 \le C_s\|\phi\|_s^2 .
\]
The final bound is \eqref{eq:square} for the heat operator in the $y$ variables
alone. The proof of Lemma~\ref{lem:square} applies with $L_\mu$ replaced by
$\Delta_y$ and $G_\mu$ by $\nabla_y$. The zeroth cutoff is bounded on $L^s$ by
convolution. Applying the square function bound first in $x_h$ and then in $x_3$
gives
\[
 \sum_{j,k}\|\Psi_j^h\Psi_k^v\phi\|_s^2\le C_s\|\phi\|_s^2.
\]
Since the cutoffs are real, even and equal to one on the respective supports,
\[
 \ip{\mathcal R\Delta_{jk} f}{\phi}
 =\ip{\mathcal R\Delta_{jk} f}{\Psi_j^h\Psi_k^v\phi}.
\]
Cauchy--Schwarz in $(j,k)$ and duality now give \eqref{eq:synhigh}. The proofs of
\eqref{eq:synlow} and \eqref{eq:synhigh} apply to the isotropic blocks
$\mathcal R\Delta_j f$ with a single family of cutoffs.

\smallskip\noindent\emph{Summation for $r<p$.}
Here $\delta=1/r-1/p>0$. We estimate the horizontal and vertical sums successively
by the following vector-valued inequality. Let $(g_i)_{i\ge0}$ be a finitely
supported sequence of functions on $\T^d$ with values in a Banach space $Y$ and
Fourier support in $|\xi|\le C2^i$. Then
\begin{equation}\label{eq:banach}
 \Big\|\sum_i g_i\Big\|_{L^p(Y)}
 \le C\Big(\sum_i(2^{di\delta}\|g_i\|_{L^r(Y)})^p\Big)^{1/p}.
\end{equation}
Let $F^*$ be the decreasing rearrangement of $x\mapsto\|\sum_i g_i(x)\|_Y$. For
$2^{-d(n+1)}<v\le2^{-dn}$, use Bernstein's inequality for $i\le n$ and Chebyshev's
inequality for the sum over $i>n$. This gives
\begin{align*}
 v^{1/p}F^*(v)
 &\le v^{1/p}\sum_{i\le n}\|g_i\|_{L^\infty(Y)}
     +v^{-\delta}\sum_{i>n}\|g_i\|_{L^r(Y)}\\
  &\le C\sum_{i\le n}2^{-d(n-i)/p}\,2^{di\delta}\|g_i\|_{L^r(Y)}\\
  &\quad+C\sum_{i>n}2^{-d(i-n)\delta}\,2^{di\delta}\|g_i\|_{L^r(Y)}.
\end{align*}
The vector-valued Bernstein inequality follows by convolution with a smooth
frequency cutoff. Integrate the $p$th power against $\dd v/v$ on $(0,1)$. Each
interval in $v$ has logarithmic length $d\log2$, and both geometric kernels are
summable. Young's inequality for sequences proves \eqref{eq:banach}.

For fixed $x_h$ apply \eqref{eq:banach} in $x_3$ with $d=1$ to
$(\sum_j \mathcal R\Delta_{jk}f(x_h,\cdot))_k$. Integration in $x_h$ gives
\[
 \Big\|\sum_{j,k}\mathcal R\Delta_{jk}f\Big\|_p^p
 \le C\sum_k2^{pk\delta}
 \Big\|\sum_j\mathcal R\Delta_{jk}f\Big\|_{L^p_{x_h}(L^r_{x_3})}^p.
\]
Applying \eqref{eq:banach} in $x_h$ with $d=2$ and $Y=L^r_{x_3}$ now gives
\begin{equation}\label{eq:synmix}
 \Big\|\sum_{j,k}\mathcal R\Delta_{jk}f\Big\|_p\le
 C\Big(\sum_{j,k}(2^{(2j+k)\delta}\|\mathcal R\Delta_{jk}f\|_r)^p\Big)^{1/p}.
\end{equation}

\smallskip\noindent\emph{The three conditions on the indices.}
For $r\ge p$, the left-hand sides of \eqref{eq:synlow} and \eqref{eq:synhigh}
control the $L^p$ norm since $\T^3$ has unit measure. For $r<p$ we use the factor
$2^{(2j+k)\delta}$ in
\eqref{eq:synmix}. Recall from \eqref{eq:shift} that $\delta=(1/r-1/p)_+$.
Combining the resulting estimates with \eqref{eq:block}, we obtain
\begin{align*}
 &\Big\|\sum_{j,k}\mathcal R\Delta_{jk}f\Big\|_p\\
 &\qquad\le C\big\|(2^{-\max(j,k)-(a-2\delta)j-(b-\delta)k}
      \,2^{aj+bk}\|\Delta_{jk}f\|_r)_{j,k}\big\|_{\ell^{q_*}} .
\end{align*}
To determine when the first weight is bounded, write
\[
 \begin{aligned}
 &\max(j,k)+(a-2\delta)j+(b-\delta)k\\
 &\quad=
 \begin{cases}
 (1+a-2\delta)(j-k)+(1+a+b-3\delta)k,& j\ge k,\\
 (1+b-\delta)(k-j)+(1+a+b-3\delta)j,& k\ge j .
 \end{cases}
 \end{aligned}
\]
The coefficients of $j-k$ and $k-j$ give the first two conditions in
\eqref{eq:region}. The coefficient on the diagonal gives the third.

Under \eqref{eq:region} the weight $2^{-\max(j,k)-(a-2\delta)j-(b-\delta)k}$ is
bounded. If the three inequalities are strict, it belongs to $\ell^{q_*}$, so
boundedness of $(2^{aj+bk}\|\Delta_{jk}f\|_r)_{j,k}$ suffices. If equality holds
in any one of them, we use $\ell^q\subseteq\ell^{q_*}$ for $q\le q_*$. Since
$q_*<\infty$, applying the same bound to the tails proves convergence to
$\mathcal R f$ in $L^p$.

For isotropic blocks, use \eqref{eq:block} with $m=j$ and the one-index versions
of \eqref{eq:synlow} and \eqref{eq:synhigh} if $r\ge p$, or \eqref{eq:banach} with
$d=3$ if $r<p$. The weight is now $2^{-j(1+\sigma-3\delta)}$. It decays
geometrically for $\sigma>-1+3\delta$. At equality the embedding
$\ell^q\subseteq\ell^{q_*}$ gives the bound for $q\le q_*$. This proves
sufficiency under \eqref{eq:isoB}.

\subsubsection{Necessity in Theorem~\ref{thm:mixed}}
For $r\ge p$ we use Fourier series supported on a line. For $r<p$ we concentrate
the data on disjoint cubes to recover the shifts by $\delta$ in \eqref{eq:region}.

\smallskip\noindent\emph{Fourier series on a line for $r\ge p$.}
Here $\delta=0$. To test the three inequalities in \eqref{eq:region}, we take, respectively,
\[
 f(x)=e_1g'(d\cdot x),\qquad d=e_2,\ e_3,\ e_2+e_3,
\]
where $g$ is a distribution on $\T$. Since $d\cdot e_1=0$, the distribution $f$ is
divergence-free and has mean zero. We claim that $f\in X_1$ implies
$g\in L^1(\T)$.

To prove the claim, write $f=\B S$ with $S\in L^1$. In each case $d$ is primitive,
so a unimodular integer change of variables on $\T^3$ gives $z=d\cdot x$ as the
first coordinate. Integrating $(Sd)_1$ in the two remaining coordinates gives a
function $H\in L^1(\T)$ with $\widehat H(n)=(\widehat S(nd)d)_1$. Taking the first
component of the Fourier transform of $f=\B S$ at $nd$ and using $P(nd)e_1=e_1$,
we obtain
\[
 in\widehat g(n)=in\widehat H(n),\qquad n\ne0.
\]
Thus $g-H$ is constant and $g\in L^1(\T)$.

For $d=e_2$ only blocks with $k=0$ occur, and for $d=e_3$ only blocks with $j=0$
occur. For $d=e_2+e_3$ the nonzero blocks satisfy $|j-k|\le C$. On each line
$\Z d$ the restricted multipliers are one-dimensional cutoffs with uniformly
bounded $L^1$ kernels and bounded overlap with the one-dimensional dyadic
partition. Consequently
\[
 \|e_1g'(d\cdot x)\|_{B^{a,b}_{r,q,\mathrm{mix}}}
 \le C\|g'\|_{B^\beta_{r,q}(\T)},
\]
where $\beta=a,b,a+b$, respectively. For the isotropic norm $B^\sigma_{r,q}$ the
same bound holds with $d=e_2$ and $\beta=\sigma$.

Since $X_p\subseteq X_1$, it remains to construct $g\notin L^1(\T)$ with
$g'\in B^\beta_{r,q}(\T)$ when $\beta<-1$ or when $\beta=-1$ and $q>\min(r,2)$.

If $\beta<-1$, take $g(z)=\sum_{i\ge1}\cos(8^iz)$ in distributions. Each dyadic
block contains a bounded number of these frequencies, so
$2^{\beta j}\|\Delta_j g'\|_r\le C2^{(\beta+1)j}$. Since the Fourier coefficients
of $g$ do not tend to zero, the Riemann--Lebesgue lemma excludes $g\in L^1$.

If $\beta=-1$ and $q>2$, let
\[
 g(z)=\sum_{i\ge1}i^{-1/2}\cos(8^iz).
\]
Each block contains a bounded number of frequencies. Since
$(i^{-1/2})_{i\ge1}\in\ell^q$, we obtain
$(2^{-j}\|\Delta_jg'\|_\infty)_j\in\ell^q$. In particular
$g'\in B^{-1}_{r,q}(\T)$. The same uniform block estimate gives
$e_1g'(x_2)\in F^{-1}_{r,q}(\T^3)$ for every $r$, including $r=\infty$, by the
definitions in Section~\ref{sec:necessity}.

Let $P_N$ denote the $N$th partial sum of this lacunary series. In a vanishing sum
of four signed powers of eight the largest power cancels with a term of the
opposite sign, since three strictly smaller powers cannot balance it. The other
two terms then cancel as well. Expanding $\int_\T P_N^4$ gives
$\|P_N\|_4\le C\|P_N\|_2$. Interpolation yields
\[
 \|P_N\|_1\ge c\|P_N\|_2
 =c\left(\frac12\sum_{i=1}^N i^{-1}\right)^{1/2}
 \longrightarrow\infty .
\]
Applying a smooth frequency cutoff equal to one on $|\xi|\le8^N$ and zero on
$|\xi|\ge2\cdot8^N$ to $g$ gives $P_N$. The kernels of these dilated cutoffs are
uniformly bounded in $L^1$, so the divergence of $\|P_N\|_1$ rules out $g\in L^1$.

For $\beta=-1$ and $r<2$ it remains to exclude $r<q\le2$. We localize the
oscillations on disjoint intervals. Choose $r<s<q$ and then $\omega>1$
sufficiently close to one that
\[
 1/s+\omega(1-1/r)<1.
\]
Take disjoint intervals $(z_i,z_i+\ell_i)$ in $\T$ with $\ell_i=c_0i^{-\omega}$,
where $c_0>0$ is sufficiently small. Let $\chi\in C_c^\infty((0,1))$ be equal to
one on the middle third of $(0,1)$. Set
\begin{align*}
 H_i(z)&=\ell_i^{-1/r}\chi\big((z-z_i)/\ell_i\big)\cos(8^iz),\\
 g&=\sum_{i\ge1}i^{-1/s}8^{-i}H_i'.
\end{align*}
The series converges in distributions since $\|H_i\|_r\le C$. On the middle third
of the $i$th interval only the $i$th summand contributes, and there
$g(z)=-i^{-1/s}\ell_i^{-1/r}\sin(8^iz)$. Since $8^i\ell_i\to\infty$, the integral
of $|g|$ over this third is at least $c i^{-1/s}\ell_i^{1-1/r}$ for large $i$.
These lower bounds have divergent sum by the choice of $\omega$, so $g\notin L^1$.

Since $\ell_i^{-1}\le C8^i$, we have $\|H_i''\|_r\le C8^{2i}$. Estimating the
second derivative either on the convolution kernel of $\Delta_j$ or on $H_i$ gives
\[
 2^{-j}\|\Delta_j(8^{-i}H_i'')\|_r
 \le C\min(2^j8^{-i},8^i2^{-j})=C2^{-|j-3i|}.
\]
As $(i^{-1/s})_i\in\ell^q$, Young's inequality gives $g'\in B^{-1}_{r,q}(\T)$.
This proves necessity for $r\ge p$.

\smallskip\noindent\emph{Concentration on disjoint cubes for $r<p$.}
Since $1\le r<p$ we have $p>1$. The shifts $2\delta$, $\delta$ and $3\delta$ in
\eqref{eq:region} arise from concentration in two, one and three variables. Take,
respectively,
\[
 (y,d,\beta)=(x_h,2,a),\quad (x_3,1,b),\quad (x,3,a+b),
\]
where $d$ is the dimension of $y$. For \eqref{eq:isoB} we take
$(y,d,\beta)=(x,3,\sigma)$. In each case the inequality in question reads
$1+\beta-d\delta\ge0$.

Choose a nonzero smooth divergence-free field $v(y)$ supported in $(0,1)^d$,
extended constantly in the remaining variables. For $d=1$ take $v=e_1\psi(x_3)$
and for $d=2,3$ take $v=(\partial_2\psi,-\partial_1\psi,0)$ with a suitable
$\psi\in C_c^\infty((0,1)^d)$. In the product case let
\[
 w=\prod_\gamma(-\Delta_\gamma)^L v,
\]
where the product runs over the groups of variables present in $y$, with
$\Delta_h$ the horizontal Laplacian and $\Delta_v=\partial_3^2$. In the isotropic
case let $w=(-\Delta)^L v$. We choose the integer $L$ so that $2L>|a|+|b|+2$ in
the product case and $2L>|\sigma|+2$ in the isotropic case. Then $w$ is nonzero,
divergence-free and has mean zero.

For all sufficiently large $i$, choose pairwise disjoint cubes $y_i+2^{-i}(0,1)^d$
in $\T^d$. Regard $v,w$ as compactly supported functions on $\R^d$. On each cube
set
\begin{align*}
 f_i(x)&=2^{i(1+d/p)}w(2^i(y-y_i)),\\
 \phi_i(x)&=2^{i(d/p'-1)}w(2^i(y-y_i)).
\end{align*}
Extend both functions by zero outside the cube in $\T^d$ and keep them constant in
the remaining variables. Define $f=\sum_i c_i f_i$, where
\[
 c_i=\begin{cases}
 1,&1+\beta-d\delta<0,\\
 i^{-1/p},&1+\beta-d\delta=0\ \text{ and }\ q>p .
 \end{cases}
\]
Since $w$ has mean zero, subtracting the value of a test function $\phi$ at $y_i$
for each fixed choice of the remaining variables gives
\[
 |\ip{f_i}{\phi}|\le C2^{-id/p'}\|\nabla\phi\|_\infty,
\]
so the series converges in distributions. By scaling, $\ip{f_i}{\phi_i}$ is a
positive constant independent of $i$, and so is $\|\nabla\phi_i\|_{p'}$. If
$f=\B S$ with $S\in L^p$, testing against $\sum_i b_i\phi_i$ for any finitely
supported sequence $(b_i)$ gives
\[
 \Big|\sum_i b_ic_i\Big|
 \le C\|S\|_p\Big\|\sum_i b_i\nabla\phi_i\Big\|_{p'}
 \le C\|S\|_p\|(b_i)\|_{\ell^{p'}}.
\]
Here we used $\PP\phi_i=\phi_i$ and the disjointness of the supports. By duality
this would give $(c_i)\in\ell^p$, contrary to the choice of $c_i$. Thus
$f\notin X_p$.

We verify the Besov norm condition. If $f_i$ is constant in one group of
variables, only the zeroth block in that group contributes. Write $j_h=j$ and
$j_v=k$. For the mixed blocks we have
\[
 \|\Delta_{jk} f_i\|_r
 \le C2^{i(1-d\delta)}\prod_\gamma 2^{-2L|j_\gamma-i|},
\]
where the product is over the same groups as in the definition of $w$. The first
factor on the right is the $L^r$ scaling of $f_i$. When $j_\gamma\le i$, we move
$(-\Delta_\gamma)^L$ onto the convolution kernel and obtain a factor
$2^{-2Li}2^{2Lj_\gamma}$. When $j_\gamma>i$, we divide the annular symbol by
$|\xi_\gamma|^{2L}$ and differentiate the rescaled field, obtaining a factor
$2^{-2Lj_\gamma}2^{2Li}$. These operations commute in the two groups of variables.

Multiply by $2^{aj+bk}$ and sum over $i$. The bound for
$2^{aj+bk}\|\Delta_{jk}f\|_r$ is a convolution on $\Z^2$ of an exponentially
decaying sequence with
\[
 \big(|c_i|2^{i(1+\beta-d\delta)}\big)_i
\]
placed on $(i,0)$, $(0,i)$ or $(i,i)$, respectively. Indeed, in each active group
of variables the decay absorbs the corresponding factor $2^{a(j-i)}$ or
$2^{b(k-i)}$ since $2L>|a|+|b|$. The sequence belongs to $\ell^q$ by exponential
decay if $1+\beta-d\delta<0$ and by $q>p$ in the equality case. Young's inequality
gives $f\in B^{a,b}_{r,q,\mathrm{mix}}$. For the isotropic blocks the same
argument gives
\[
 2^{\sigma j}\|\Delta_j f\|_r
 \le C\sum_i2^{-(2L-|\sigma|)|j-i|}
 |c_i|2^{i(1+\sigma-3\delta)},
\]
and hence $f\in B^\sigma_{r,q}$. This completes the proof of
Theorem~\ref{thm:mixed}.\hfill$\square$

\subsubsection{Proof of Theorem~\ref{thm:triebel}}
For $\sigma\ne-1+3\delta$, Theorem~\ref{thm:mixed} applies through the embeddings
\[
 B^\sigma_{r,1}\subseteq F^\sigma_{r,q}\subseteq B^\sigma_{r,\infty}.
\]
For finite $r$, both embeddings follow directly from the definitions in
Section~\ref{sec:necessity}, as does the first for $r=\infty$. Write
$h_j=2^{\sigma j}\Delta_j f$. For the second embedding with $r=\infty$ use
Bernstein's inequality
\[
 \|\nabla h_j\|_\infty\le C2^j\|h_j\|_\infty .
\]
On a ball of radius $c2^{-j}$ centered at a maximum of $|h_j|$ we have
$|h_j|\ge\|h_j\|_\infty/2$. Taking the cube of side $2\pi\,2^{-j}$ with this
center in the definition of $F^\sigma_{\infty,q}$ gives
\[
 \sup_j\|h_j\|_\infty\le C\|f\|_{F^\sigma_{\infty,q}} .
\]
Thus for $\sigma>-1+3\delta$ we use the embedding into $B^\sigma_{r,\infty}$ and
\eqref{eq:isoB}. For $\sigma<-1+3\delta$ the counterexamples in $B^\sigma_{r,1}$
also belong to $F^\sigma_{r,q}$.

\smallskip\noindent\emph{The critical case $r\ge p$.}
Here $\sigma=-1$. For $q>2$, the lacunary series
$g(z)=\sum_{i\ge1}i^{-1/2}\cos(8^iz)$ in the proof of Theorem~\ref{thm:mixed}
gives $e_1g'(x_2)\in F^{-1}_{r,q}\setminus X_1$. For $q\le2$, we have
\[
 F^{-1}_{r,q}\subseteq F^{-1}_{r,2}.
\]
For $r<\infty$ use $\ell^q\subseteq\ell^2$ pointwise. For $r=\infty$ and $q<2$,
normalize $\|f\|_{F^{-1}_{\infty,q}}=1$. By the preceding Bernstein estimate
$|h_j|\le C$, so $|h_j|^2\le C^{2-q}|h_j|^q$. Summing over $j\ge\ell$ and
averaging over cubes of side $2\pi\,2^{-\ell}$ gives the embedding.

For $1<r<\infty$ the Littlewood--Paley theorem gives $F^{-1}_{r,2}=W^{-1,r}$.
Every divergence-free element of this space belongs to $X_r\subseteq X_p$ by
\eqref{eq:inverse}. If $r=1$, then $p=1$. For divergence-free $f\in F^{-1}_{1,2}$,
subtract the mean and use the lifting estimate and endpoint embedding in
\cite[Section 6.4, (6.2)]{CH} to obtain
\[
 \mathcal R(f-\widehat f(0))\in F^0_{1,2}\hookrightarrow L^1.
\]
Thus $f\in X_1$ by \eqref{eq:inverse}.

To reduce $r=\infty$ to a finite exponent, we estimate the partial sums of
$|h_j|^2$. Normalize $\|f\|_{F^{-1}_{\infty,2}}=1$ and write
\[
 H_N=\sum_{j=0}^N|h_j|^2.
\]
The partial sums $H_N$ are bounded in $\mathrm{BMO}(\T^3)$ uniformly in $N$.
Indeed, fix a cube of side $2\pi\,2^{-\ell}$. For $j<\ell$, the uniform bound on
$h_j$ and Bernstein's inequality give $\|\nabla |h_j|^2\|_\infty\le C2^j$. Thus
the oscillation of the sum over $j<\ell$, $j\le N$, is bounded by
\[
 C2^{-\ell}\sum_{j<\ell}2^j\le C.
\]
The sum over $\ell\le j\le N$ is nonnegative and has average at most one on the
cube, by the definition of $F^{-1}_{\infty,2}$. Hence its mean oscillation is at
most two. An arbitrary cube lies in one of the preceding cubes of at most eight
times its volume, since all translates are allowed. This gives the uniform
$\mathrm{BMO}$ bound. Taking $\ell=0$ bounds the mean of $H_N$ by one. The
John--Nirenberg inequality \cite{JN} gives
\[
 \|H_N\|_{L^t}\le C_t,\qquad 1<t<\infty.
\]
Monotone convergence gives $f\in F^{-1}_{2t,2}$. Choosing $2t\ge p$ reduces the
proof to the case $1<r<\infty$.

\smallskip\noindent\emph{The critical case $r<p$.}
At $\sigma=-1+3\delta$ it suffices to consider $q=\infty$, since $r$ is finite.
Choose $r<t<p$, set $H=\sup_j |h_j|$, and normalize $\|H\|_r=1$. Since
$\|h_j\|_r\le1$, Bernstein's inequality gives
\[
 |h_j(x)|\le\min\{H(x),C2^{3j/r}\}.
\]
For $2^{3j/r}\le H(x)$ use the Bernstein bound to estimate
$2^{-3j(t/r-1)}|h_j(x)|^t$ by $C2^{3j}$. For $2^{3j/r}>H(x)$ use $2^{-3j(t/r-1)}H(x)^t$. Both geometric sums are bounded by $C H(x)^r$. Integrating gives
\[
 \sum_j 2^{-3j(t/r-1)}\|h_j\|_t^t
 \le C\int_{\T^3}H^r\dd x=C .
\]
Since $\sigma-3(1/r-1/t)=-1+3(1/t-1/p)$ and $\ell^t\subseteq\ell^p$, we conclude that
\[
 f\in B^{-1+3(1/t-1/p)}_{t,p}.
\]
The assertion follows from \eqref{eq:isoB} with $t$ in place of $r$.\hfill$\square$

\subsection{Proof of Proposition~\ref{prop:little}}
If $u^\mu(t)\to u_0$ in $Y$ and $u^\mu(t)$ is smooth for $t>0$, then
$u_0\in\overline{C^\infty}^{\,Y}$. For the converse take $u_0$ in this closure. We
approximate the velocity in $Y$ and control each increment of the stress in $L^P$,
where $1<P<\infty$ is chosen so that $1+3/P<s$. With this choice
\[
 X_P\hookrightarrow B^{-s}_{\infty,1}\hookrightarrow Y.
\]
Indeed, the symbol of $2^{-j}\B$ localized to the $j$th annulus has a uniformly
bounded $L^1$ kernel, by the argument for \eqref{eq:block}. Bernstein's inequality
then gives
\[
 \|\Delta_j\B G\|_\infty\le C2^{j(1+3/P)}\|G\|_P,
\]
also for the zeroth block by finite dimensionality. Multiplying by $2^{-sj}$ and
summing in $j$ gives the first embedding by \eqref{eq:space}. The second follows
from the definitions.

Convolution with a probability measure is contractive on $Y$ by Minkowski's
inequality. For $F^{-s}_{\infty,q}$ this uses the supremum over all translates of
each cube in Section~\ref{sec:necessity}. Translations act continuously on
$\overline{C^\infty}^{\,Y}$ by density. On the same subspace we have
\[
 \lim_{t\downarrow0}\sup_{0\le\mu\le M}\|(E_t^\mu-I)u_0\|_Y=0.
\]
Indeed, for smooth $f$ we have $\|(E_t^\mu-I)f\|_Y\le t\|L_\mu f\|_Y$, with
$\|L_\mu f\|_Y$ uniformly bounded for $0\le\mu\le M$. Approximate $u_0$ by such
$f$ in $Y$ and use contractivity of $E_t^\mu$.

Assume first that $u_0$ has mean zero. Fix a background datum $g$ as in
Proposition~\ref{prop:construction}. By continuity of translations, the
mollifications $f_\ell$ of $u_0$ converge in $Y$ to $u_0$. Define
\[
 S^{(0)}=0,\qquad S^{(\ell)}=\mathcal R(f_\ell-g),\quad \ell\ge1 .
\]
As in the construction of \eqref{eq:slow}, subdivide the segment from
$S^{(\ell-1)}$ to $S^{(\ell)}$ into finitely many steps of $L^P$ length at most
$2^{-\ell}$. The resulting sequence $S_n$ satisfies
\[
 \|S_n-S_{n-1}\|_P\to0,\qquad g+\B S_n\to u_0\quad\text{in }Y,
\]
since \eqref{eq:inverse} gives $g+\B S^{(\ell)}=f_\ell$ for $\ell\ge1$ and the
norm of the error on a segment is bounded by the larger endpoint error.

Run the iteration in Section~\ref{subsec:common} with exponent $P$ and the
profiles in case \textup{(B)}. By \eqref{eq:endgroup}, the embedding
$X_P\hookrightarrow Y$ and Lemma~\ref{lem:gauge}\,\textup{(a)},
\[
 \|U^{6n,\mu}(0)-u_0\|_Y
 \le\|g+\B S_n-u_0\|_Y+C\|W_n\|_P\longrightarrow0.
\]
For $k=6(n-1)+j$, $1\le j\le6$, use \eqref{eq:initialk} and $X_P\hookrightarrow Y$ to obtain
\[
 \|U^{k,\mu}(0)-U^{k-1,\mu}(0)\|_Y
 \le C\big(\|a_{n,j}\|_{2P}^2+\|W_{n,j}\|_P\big)\longrightarrow0.
\]
Each group has six increments, so the full sequence $U^{k,\mu}(0)$ converges to
$u_0$ in $Y$ uniformly in $\mu$.

To identify the trace of the limit, fix $t_{k+1}\le t\le t_k$. Estimate
$u^\mu(t)-U^{k,\mu}(t)$ by \eqref{eq:tail} and apply the mild formulation
\eqref{eq:mild} to $U^{k,\mu}$. Using \eqref{eq:early}, we get
\begin{align*}
 \|u^\mu(t)-u_0\|_Y
 &\le C\sum_{\ell>k}\gamma_\ell+\|U^{k,\mu}(0)-u_0\|_Y\\
 &\quad+\|(E_t^\mu-I)u_0\|_Y
       +C\big(C_0\|a_{n,j}\|_{2P}+\gamma_k\big)^2 .
\end{align*}
Here $H^4\hookrightarrow Y$ controls the tail. For the nonlinear integral, the
$X_P$ estimate in Remark~\ref{rem:mild} and $X_P\hookrightarrow Y$ give the last
term, which tends to zero by Lemma~\ref{lem:gauge}\,\textup{(a)}. The other terms
tend to zero uniformly in $\mu$ by summability of $(\gamma_\ell)$, convergence of
$U^{k,\mu}(0)$ and uniform continuity at zero of the heat evolutions of $u_0$.
Thus $u^\mu(t)\to u_0$ in $Y$ uniformly for $\mu\in[0,M]$.

The proof of Lemma~\ref{lem:spacetime} gives \eqref{eq:vertical} from
\eqref{eq:tail} and \eqref{eq:earlyvert}, and \eqref{eq:strongB} from
\eqref{eq:tail} and \eqref{eq:variable}. These estimates hold with exponent $P$
independently of the initial topology. The uniform tail bound in
\eqref{eq:strongB} and the difference quotient estimates \eqref{eq:qsubcritical}
and \eqref{eq:qsum} yield \eqref{eq:rate}--\eqref{eq:half}.

By \eqref{eq:terminal} and strong continuity of translations on
$\overline{C^\infty}^{\,Y}$, we can continue the solutions and restore the mean as
in Section~\ref{subsec:continuation}. Uniform convergence to $u_0$ at zero and
continuity in $\mu$ on each $[d,T]$, $0<d<T$, give continuity into $C([0,T];Y)$.
The shear flows in Section~\ref{subsec:multiplicity} separate infinitely many
families at $t=1$.\hfill$\square$

\end{document}